\documentclass[11pt,reqno]{amsart}
\pdftrailerid{}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,courier}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks,bookmarks=false,
  pdfauthor={Cristian Bulgaru},
  pdftitle={Four-Active Euclidean Circuit Barriers, Common-Terminal Simplex Routings, and Bootstrapped Probabilistic k-Block Hypergraph Bounds}]{hyperref}

\setlist[enumerate]{leftmargin=*,itemsep=1pt,topsep=2pt,parsep=0pt}
\setlist[itemize]{leftmargin=*,itemsep=1pt,topsep=2pt,parsep=0pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calW}{\mathcal{W}}
\newcommand{\1}{\mathbf{1}}
\DeclareMathOperator{\STS}{STS}
\DeclareMathOperator{\SQS}{SQS}
\DeclareMathOperator{\PG}{PG}
\DeclareMathOperator{\AG}{AG}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Unif}{Unif}
\DeclareMathOperator{\Bin}{Bin}
\DeclareMathOperator{\Bern}{Bern}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\spn}{span}

\title[Four-Active Barriers, Simplex Routings, and Probabilistic $k$-Block Bounds]%
{Four-Active Euclidean Circuit Barriers, Common-Terminal Simplex Routings,
and Bootstrapped Probabilistic $k$-Block Hypergraph Bounds}

\author{Cristian Bulgaru}
\email{cb2296@cam.ac.uk}
\date{January 2027}


\begin{document}

\begin{abstract}
We investigate two structural thresholds in Euclidean spectral circuit lower
bounds and Strassen's asymptotic spectrum of hypergraph tensors over an
arbitrary field $F$. First, although characteristic-free balanced quartic
extraction eliminates all $(1,3)$-cuts of a four-active circuit specialization
in favor of the three balanced $(2,2)$-cuts and finer $(1,1,2)$ factorizations,
we prove a universal $k=4$ Euclidean barrier: for every four-point placement in
every real Hilbert space (including interior, single-vertex, and repeated-site
geometric medians), a unified subgradient sum-of-squares identity caps the
two-hub balanced $(2,2)$-cut threshold at
$\sqrt{(a_1^2+a_2^2+a_3^2+a_4^2)/3}$ ($\frac{2}{\sqrt{3}}D$ for uniform weights,
attained if and only if at most one site coincides with the median and the
balancing subgradient tuple is regular tetrahedral), while explicit Fenchel dual
vectors prove that even the finer $(1,1,2)$ one-hub bound cannot exceed
$\frac{2}{\sqrt{3}}D$. Passing to $k \ge 5$ active terminals shatters
$\frac{2}{\sqrt{3}}D$ via Euclidean geometry alone: evaluating homogenized
critical-gate decompositions ($a_k = \lceil k/3\rceil$) at the regular
$(k-1)$-simplex yields $\tau_\times^{k\text{-active}}(H;T) \ge s\rho_k$ with
$\rho_k = \sqrt{a_k(k-a_k)/(k-1)} > \frac{2}{\sqrt{3}}$ for every $k \ge 5$
under common-terminal edge-disjoint routings, illustrated on $Q_4,\dots,Q_7$
and an $\Omega(d^{3/2})$ family on $Q_d$, and calibrated against the
exponentially stronger unrestricted Walsh--Laplacian divergence bound
$\tau_\times(Q_d) > \sqrt{2^d d(d+1)/18}$ from Zhou's cut-divergence framework.
Second, we prove that the seven-condition relaxation witness $f_v(S)$ strictly
satisfies all $k$-block shared-label restrictions on $3$-uniform arrays ($v \ge
5$), locking five odd $3$-design upper bounds, whereas averaging the
characteristic-free $k$-block restriction over i.i.d.\ uniform hyperedges gives
a reciprocal-integer first-moment multi-pass baseline ($\frac{93}{94}\binom{m}{4}$
for $m \ge 9$, $\frac{853}{854}\binom{m}{5}$ for $m \ge 10$) whose
singleton-partition stall near $\frac{93}{94}$ is explained by an explicit
symmetric witness family $g_{m,s}(S)$ ($s^*(m) \in (0,1/m)$ strictly decreasing
for all $m \ge 9$ from $1/s^*(9) \approx 93.7067$, alongside
$\liminf_{k\to\infty}\operatorname{Cov}(\mathbf{1}_{v \in e_1},
\mathbf{1}_{v \in e_2}) \ge 0$ at fixed $m, v$ for row-exchangeable uniform
$4$-edge laws). Coupling two-sided pointwise contradiction bracketing with
$2^x \le 1 + x - \frac{6137}{20000}x(1-x)$ on $x \in [0, 1]$ and all-$m$
Johnson-scheme Radon variance envelopes breaks both the $K_8^{(4)}$ $(4,4)$
reciprocal-integer fixed point and the $\frac{93}{94}$ first-moment baseline
over every field $F$, establishing
$\Gamma_F(K_7^{(4)}) < \frac{95}{96}\cdot 35$ ($52.50\times$ Zhou),
$\Gamma_F(K_m^{(4)}) < \frac{87}{88}\binom{m}{4}$ for all $m \ge 8$ ($57.27\times$),
$\Gamma_F(K_m^{(4)}) < \frac{1648}{1667}\binom{m}{4}$ for all $m \ge 9$ ($57.44\times$,
narrowing asymptotic $r=4$ spectral density to $[7/8, 1648/1667]$),
$\Gamma_F(K_9^{(5)}) < \frac{828}{829}\cdot 126$ ($437.73\times$),
$\Gamma_F(K_m^{(5)}) < \frac{12735}{12751}\binom{m}{5}$ for all $m \ge 10$ ($455.34\times$),
$\Gamma_F(K_m^{(r)}) \le (1 - \frac{2}{16^r})\binom{m}{r}$ ($r \ge 4$, $m \ge 2r-1$),
and explicit bounds on $\mathrm{SQS}_{7^2}(14)$ and $\mathrm{AG}(4,2)$, backed
by Lean~4.37.1 and exact rational LP certificates.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Let $F$ be an arbitrary field (including $\operatorname{char} F = 2$). Throughout
this paper we write $[m] := \{1,\dots,m\}$ for $1$-based index sets and
$[n]_0 := \{0,\dots,n-1\}$ for $0$-based label sets. For a finite hypergraph
$H = (V, E)$ with nonempty hyperedges ($|e| \ge 1$ for all $e \in E$) and an
edge-label dimension $n \ge 2$, the \emph{hypergraph contraction polynomial} is
the multilinear form
\begin{equation}\label{eq:contraction}
  \calC_{H,n}(X)
  \;=\;
  \sum_{\xi : E \to [n]_0} \;\prod_{v \in V} X_v\bigl(\xi|_{E(v)}\bigr),
\end{equation}
where $E(v) := \{e \in E : v \in e\}$ and each vertex $v \in V$ carries a tensor
of formal indeterminates $X_v \in F^{n^{|E(v)|}}$ (excluding empty original
edges prevents an unattached scalar factor $n\cdot 1_F$ that vanishes when
$\operatorname{char} F \mid n$).
Writing $L_{\mathrm{tot}}^{\min}(H,n)$ and $L_\times^{\min}(H,n)$ for the
minimum total gate count and minimum nonscalar multiplication gate count among
formal division-free arithmetic circuits over $F$ computing $\calC_{H,n}$, for
$|V| \ge 2$ (with nonempty hyperedges $|e| \ge 1$, and taking $\max(1,\cdot)$ so
that linear or degenerate specializations with zero multiplications contribute
exponent $0$) the associated asymptotic exponents satisfy
\[
  \tau_F(H) \;:=\; \liminf_{n \to \infty} \frac{\log\max\bigl(1, L_{\mathrm{tot}}^{\min}(H,n)\bigr)}{\log n}
  \;\ge\;
  \tau_\times(H) \;:=\; \liminf_{n \to \infty} \frac{\log\max\bigl(1, L_\times^{\min}(H,n)\bigr)}{\log n}.
\]
In parallel, inside Strassen's asymptotic spectrum of tensors
$\Delta(S_V^F)$~\cite{Strassen88}, each spectral point $\phi \in \Delta(S_V^F)$
assigns to every subset $S \subseteq V$ (including $S = \emptyset$, where
$\Delta_\emptyset(q) = 1_F$) a logarithmic diagonal price
$\delta_\phi(S) := \log_q \phi(\Delta_S(q)) \ge 0$ ($\delta_\phi(S) = 0$ for
$|S| \le 1$), normalized throughout to $\delta_\phi(V) = 1$ when $|V| \ge 2$.
For any finite (multi)hypergraph $H = (V, E)$ of arbitrary (possibly empty)
subsets $e \subseteq V$, the \emph{asymptotic spectral hypergraph
exponent}~\cite{Zhou26}
\[
  \Gamma_F(H) \;:=\;
  \begin{cases}
    \displaystyle\max_{\substack{\phi \in \Delta(S_V^F) \\ \delta_\phi(V) = 1}}
    \sum_{e \in E(H)} \delta_\phi(e), & \text{if } |V| \ge 2,\\[1.2ex]
    0, & \text{if } |V| \le 1
  \end{cases}
\]
(with empty sum $0$ when $E(H) = \emptyset$) governs the asymptotic rank of the
hypergraph tensor $T_H(n) := \bigotimes_{e \in E(H)} \Delta_e(n)$ relative to the
full diagonal $\Delta_V(n)$ when $|V| \ge 2$. Whenever $|V| \ge 2$ and
$|E(H)| \ge 1$, we denote the normalized per-edge spectral saving over $F$ by
$s_F(H) := 1 - \Gamma_F(H)/|E(H)| \in [0, 1]$.

Recent work has reshaped both problems through Euclidean geometry in the
asymptotic spectrum~\cite{OpenAIEucl26}, the Contact Tripod lower bound
$\omega_F = 9/4$~\cite{OpenAICT26,VWRect26}, the equilateral universal third-order
witness and sharp exponent $\sigma_F = 2/\sqrt{3}$~\cite{AMVW26,ACMV26}, and
Zhou's spectral hypergraph and balanced-cut theory~\cite{Zhou26}. In the
companion paper~\cite{BulgaruThreeActive27}, evaluating three-active trilinear
circuit specializations at the fixed equilateral witness $\phi_{\mathrm{eq}}$
of~\cite{AMVW26} raised the universal three-active ceiling for $D$-regular
hypergraphs ($D \ge 1$) from the matrix-multiplication threshold
$\frac{9}{8}D$~\cite{Henry26} to $\frac{2}{\sqrt{3}}D$ over every field $F$
independently of $\omega_F = 9/4$, while specializing Zhou's two-block
restriction~\cite[Lemma~5.9]{Zhou26} to retain distinct mixed-term savings
sharpened Zhou's complete-hypergraph bounds to
$\Gamma_F(K_m^{(4)}) < (1 - \frac{1}{385})\binom{m}{4}$ ($m \ge 7$) and
$\Gamma_F(K_m^{(5)}) < (1 - \frac{1}{7560})\binom{m}{5}$ ($m \ge 9$), and
exhibited a seven-condition symmetric relaxation witness
$f_v(S) = \min(1, \frac{|S|v}{4(v-1)})$ ($|S| \ge 2$) attaining all five odd
$3$-uniform design upper brackets while assigning price $1$ to every
$r \ge 4$ hyperedge.

Those results leave two sharp questions open:
\begin{enumerate}
\item \emph{The $k=4$ versus $k \ge 5$ active-terminal circuit frontier:}
Once characteristic-free quartic extraction eliminates all singleton $(1,3)$-cuts
and decomposes any four-active specialization into the three balanced
$(2,2)$-cuts (or finer $(1,1,2)$ factorizations), can a four-point Euclidean
placement shatter the three-active ceiling $\frac{2}{\sqrt{3}}D$? If not, at
what active-terminal count $k$ do restricted $k$-active specializations first
exceed $\frac{2}{\sqrt{3}}D$ using Euclidean spectral geometry alone, and how do
such restricted $k$-active bounds compare with unrestricted all-vertex circuit
bounds?
\item \emph{The $r=3$ versus $r \ge 4$ multi-block hypergraph frontier:}
Can arbitrary $k$-block shared-label restrictions on $3$-edges lower any of the
five odd $3$-uniform design upper bounds past the seven-condition relaxation
witness $f_v$? For $r \ge 4$, can probabilistic averaging over $k \times L$
shared-label arrays together with non-circular multi-pass feedback replace
Zhou's factorial saving $\frac{1}{(2r-1)!}$~\cite[Corollary~5.11]{Zhou26} and
qualitative $2$-colorability criterion~\cite[Theorem~5.10]{Zhou26} by
single-exponential and sharp rational bounds, why do reciprocal-integer
first-moment linear LP relaxations stall near $\frac{93}{94}\binom{m}{4}$, and
how can second-moment Johnson-scheme price-variance couplings push past that
first-moment baseline over every field $F$?
\end{enumerate}
This paper answers both questions within the exact scope of two-hub and one-hub
Euclidean transport estimates, the seven-condition relaxation witness $f_v$, the
first-moment probabilistic $k$-block hierarchy and its singleton-partition
barrier $g_{m,s}$, and the two-sided Radon-variance rational-step bootstrap.

\subsection*{Dependency Taxonomy}
Because several recent preprints enter as external inputs, every result in this
paper carries an explicit minimal dependency tag from Table~\ref{tab:deps}. We
verified all cited theorem statements and interfaces directly against the
primary sources; we do not claim to re-prove those external preprints here. Note
that \texttt{hexagon:2611.01211v1}, \texttt{hexagon:2612.05793v1}, and
\texttt{hexagon:2701.01682} are Hexagon preprint identifiers rather than arXiv
identifiers.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}p{2.3cm}p{9.4cm}c@{}}
\toprule
Tag & Minimal external dependency & Survives $\omega_F = 2$? \\
\midrule
\textbf{[ELEM]} & Purely elementary polynomial algebra, combinatorics, convex subdifferentials, and real Hilbert-space geometry; zero asymptotic-spectrum theory. & Yes \\
\textbf{[SPEC-DUAL]} & Strassen's asymptotic spectrum duality~\cite{Strassen88} characterizing $\Gamma_F(H) = \max_{\phi \in \Delta(S_V^F)} \sum_{e \in E(H)} \delta_\phi(e)$ plus restriction, direct-sum additivity, tensor-product multiplicativity, and subadditivity axioms of spectral points; no quadratic mass or Contact Tripod. & Yes \\
\textbf{[ZHOU]} & Zhou~\cite{Zhou26} (and Khoruzhii~\cite[Theorem~3]{Khoruzhii26} for complete-graph quadratic mass $\Gamma_F(K_v) \le v^2/4$; cf.~\cite[Lemma~3.2]{Zhou26}): Lemma~2.32, Theorem~5.8 eq.~(27), Lemma~5.9 (pp.~86--87), Theorem~5.10, Corollary~5.11, and Section~6.3 balanced-cut divergence framework. & Yes \\
\textbf{[EUCL-CAP]} & OpenAI Euclidean spectral geometry~\cite[Theorem~1.1]{OpenAIEucl26} (compatible Euclidean price $H(T;p) = W(S)\log_2\phi_S(T)$ over every field $F$) together with the asymptotic scale-supremum format-capacity formula of Alman--Micha\l ek--Vassilevska Williams~\cite[Lemma~3.5 and Theorem~3.6]{AMVW26} and Zhou~\cite[Definition~3.22 and Theorem~3.23]{Zhou26}. (Note:~\cite[Theorem~1.1]{ACMV26} is strictly third-order and is never invoked for $k \ge 4$.) & Yes \\
\textbf{[CT-6]} & OpenAI Contact Tripod~\cite{OpenAICT26} and rectangular matrix multiplication~\cite{VWRect26} (Henry~\cite{Henry26} ref.~[6]), yielding $\omega_F = 9/4$ and $L_3^{\mathrm{hyp}}$ (used only for comparison columns in Table~\ref{tab:hypergraphs}, the three-cluster diagnostic comparison in Remark~\ref{rem:cat1-odd}(3), and inside Theorem~\ref{thm:gms-barrier} to prove that even adjoining Contact Tripod cuts cannot eliminate the first-moment obstruction witness $g_{m,s}$; never required by any positive bound in Theorems~\ref{thm:main-k4}--\ref{thm:main-prob-kblock}). & Conditional \\
\bottomrule
\end{tabular}
\caption{Minimal external dependency tags used throughout the paper.}
\label{tab:deps}
\end{table}

\subsection*{Literature Priority Calibration}
In~\cite[Section~6.3, pp.~114--125, and Theorem~6.32, p.~127]{Zhou26}, Zhou
already establishes the general balanced-cut circuit framework: Definition~6.14
and Lemma~6.15 (balanced cuts and multilinear decomposition with endpoint
$\lceil k/3\rceil$), Theorem~6.17 (general incidence-placement circuit
inequality), Definition~6.18 and Lemma~6.19 (two-supplier transport threshold
and convex dual), Corollary~6.20 (direct hypergraph circuit lower bound),
Theorem~6.22 and Corollary~6.23 (simultaneous cut geometry and half-edge
divergence SDP), Corollary~6.24 (complete-graph divergence certificate with
normalized constant $b_k = \frac{\sqrt{k a_k(k-a_k)/2}}{k-1}$ and
$\Omega(m^{3/2})$ complete-graph lower bound), Theorem~6.25 (three-terminal
graph bound), Proposition~6.30 (three-terminal hypergraph specialization), and
Theorem~6.32 (general-format lower bound). In~\cite[Section~5]{Zhou26}, Zhou
proves Lemma~5.9 (pp.~86--87), the qualitative characterization
$\Gamma_F(H) = |E(H)| \iff H$ is $2$-colorable (Theorem~5.10), and the factorial
bound $\Gamma_F(K_m^{(r)}) \le (1 - \frac{1}{(2r-1)!})\binom{m}{r}$
(Corollary~5.11). Nonexistence of cyclic Steiner quadruple systems of order $14$
is due to Guregov\'a and Rosa~\cite[Theorem~C]{GuregovaRosa68}. Our companion
paper~\cite{BulgaruThreeActive27} establishes the three-active
$\frac{2}{\sqrt{3}}D$ spider-packing theory, the characteristic-free quartic
$(2,2)$-cut decomposition with rank at most $2 L_\times(C)$ per cut
(\cite[Theorem~1.4(3)]{BulgaruThreeActive27}), the seven-condition relaxation
witness $f_v$, and the deterministic two-block complete-hypergraph bounds
$1 - \frac{1}{385}$ ($r=4$) and $1 - \frac{1}{7560}$ ($r=5$).

Relative to~\cite{Zhou26} and~\cite{BulgaruThreeActive27}, our central new
contribution on hypergraph exponents unfolds in two stages. First, we establish
the \emph{Probabilistic $k$-Block Moment Theorem} (Theorem~\ref{thm:prob-kblock})
together with its \emph{Non-Circular Finite-Pass Self-Feeding Bootstrap}
(Corollary~\ref{cor:bootstrap}), giving a reciprocal-integer first-moment
linear-LP baseline of $\frac{93}{94}\binom{m}{4}$ ($m \ge 9$) and
$\frac{853}{854}\binom{m}{5}$ ($m \ge 10$), a super-exponential ratio
$\frac{2(2r-1)!}{16^r}$ for all $r \ge 6$ (Theorem~\ref{thm:single-exp}),
explicit rational gaps on $\SQS_{7^2}(14)$ and $\AG(4,2)$
(Theorem~\ref{thm:sqs}), and a conceptual obstruction proof via an explicit
symmetric witness family $g_{m,s}(S)$ (Theorem~\ref{thm:gms-barrier}) showing
why this first-moment linear LP relaxation stalls near
$1/s^*(9) \approx 93.7067$. Second, coupling \emph{two-sided pointwise
contradiction bracketing} at an attaining spectral point with the universal
rational quadratic envelope $2^x \le 1 + x - \frac{6137}{20000}x(1-x)$ on
$x \in [0, 1]$ and \emph{all-$m$ Johnson-scheme Radon variance envelopes}
(Lemmas~\ref{lem:quad-2x}--\ref{lem:radon-envelopes} and
Theorem~\ref{thm:radon-bootstrap}) breaks both the $K_8^{(4)}$ $(4,4)$
reciprocal-integer fixed point and the $\frac{93}{94}$ first-moment baseline
over every field $F$ without \textbf{[CT-6]}, improving Zhou's Corollary~5.11 by
factors of $52.50\times$ on $K_7^{(4)}$, $57.27\times$ for all $m \ge 8$
($\Gamma_F(K_m^{(4)}) < \frac{87}{88}\binom{m}{4}$), $57.44\times$ for all
$m \ge 9$ ($\Gamma_F(K_m^{(4)}) < \frac{1648}{1667}\binom{m}{4}$, $4.39\times$
over $1 - \frac{1}{385}$~\cite{BulgaruThreeActive27}), $437.73\times$ on
$K_9^{(5)}$ ($\Gamma_F(K_9^{(5)}) < \frac{828}{829}\cdot 126$), and
$455.34\times$ for all $m \ge 10$ ($\Gamma_F(K_m^{(5)}) <
\frac{12735}{12751}\binom{m}{5}$, $9.49\times$ over
$1 - \frac{1}{7560}$~\cite{BulgaruThreeActive27}). Complementing this, we
prove the \emph{Universal $k$-Block Barrier on $f_v(S)$} for all $3$-uniform
arrays (Theorem~\ref{thm:fv-barrier}), the \emph{Universal $k=4$ Euclidean
Transport Barrier} capping both two-hub $(2,2)$-cut and one-hub $(1,1,2)$
estimates at $\frac{2}{\sqrt{3}}D$ (Theorem~\ref{thm:k4-barrier}), and
\emph{characteristic-free $(1,1,2)$/$k \ge 5$ extraction constants and
common-terminal simplex routings} (Theorems~\ref{thm:char-free-decomp}
and~\ref{thm:simplex-routing}) calibrated against the unrestricted
Walsh--Laplacian divergence bound on $Q_d$ (Proposition~\ref{prop:walsh}).

\subsection*{Summary of Main Theorems}

\begin{theorem}[Balanced $k$-cut extraction and universal $k=4$ Euclidean transport barrier; Theorems~\ref{thm:char-free-decomp} and~\ref{thm:k4-barrier}, \textbf{[ELEM]} $\to$ \textbf{[EUCL-CAP]}]\label{thm:main-k4}
Over every field $F$, any formal division-free circuit $C$ with $L_\times(C)$
nonscalar multiplications computing a $k$-active multilinear contraction
($k \ge 4$) decomposes the target tensor solely over balanced cuts
$a_k \le \min(|S|,|S^c|) \le \lfloor k/2\rfloor$ with
$a_k := \lceil k/3\rceil$ and rank at most $2L_\times(C)$ per $(2,2)$-cut at
$k=4$~\cite[Theorem~1.4(3)]{BulgaruThreeActive27} (so the minimum balanced-cut
rank sum $D_{\mathrm{bal}}(T)$ is at most $6L_\times(C)$, alongside a finer
$(1,1,2)$ decomposition of $2L_\times(C)$ terms per ordered pair $(ij;k\ell)$),
$L_\times(C)$ per $(2,3)$-cut at $k=5$, and $2\binom{k}{2}L_\times(C)$ for
general $k \ge 4$. Nevertheless, for every four-point placement
$p = (p_1,p_2,p_3,p_4)$ in every real Hilbert space $\calH$ and weights
$a_i > 0$, any weighted geometric-median subgradient tuple satisfies
$\sum_{j=2}^4 \|x_1+x_j\|^2 = \sum_{i=1}^4 \|x_i\|^2 \le \sum_{i=1}^4 a_i^2$,
capping the two-hub transport threshold at $\rho_{\mathrm{2hub}}(p;a) \le
\sqrt{(a_1^2+a_2^2+a_3^2+a_4^2)/3}$ ($= \frac{2}{\sqrt{3}}D$ for uniform
$a_i = D$). For uniform $a_i = 1$, equality holds if and only if $p$ has a
geometric median $o$ with $|\{i : p_i = o\}| \le 1$ and a regular-tetrahedral
unit subgradient tuple ($|\{i : p_i = o\}| \ge 2$ forces $\rho_{\mathrm{2hub}}(p)
= 0$; on a unit-edge regular tetrahedron, $f(\rho) = \sqrt{4-\rho^2} +
\rho/\sqrt{2} \le \sqrt{6}$ for $0 \le \rho \le \frac{2}{\sqrt{3}}$ and
$f(\rho) = \sqrt{6}$ for $\rho \ge \frac{2}{\sqrt{3}}$), and explicit Fenchel
dual vectors prove that the $(1,1,2)$ one-hub transport estimate satisfies
$\max_{(ij;k\ell)} g_{ij;k\ell}(2/\sqrt{3}) \ge L(p)$ across all median cases
($> 1.0055\,L(p)$ whenever $p$ admits a geometric median coinciding with no site).
\end{theorem}

\begin{theorem}[Restricted $k$-active simplex routings and hypercube calibration; Theorem~\ref{thm:simplex-routing} and Proposition~\ref{prop:walsh}, \textbf{[ELEM]} $\to$ \textbf{[EUCL-CAP]} / \textbf{[ZHOU]}]\label{thm:main-routing}
Over every field $F$, any $(k,s)$-common-terminal edge-disjoint routing system
on active terminal set $T \subseteq V(H)$ ($k \ge 4$) satisfies
$\tau_F(H) \ge \tau_\times(H) \ge \tau_\times^{k\text{-active}}(H;T) \ge s\rho_k$,
where $\rho_k := \sqrt{a_k(k-a_k)/(k-1)} > \frac{2}{\sqrt{3}}$ for all $k \ge 5$
and $\rho_k = b_k\sqrt{2(k-1)/k} > b_k$. Explicit common-terminal routings yield
$\tau_\times^{k_0\text{-active}}(Q_d) \ge \rho_{k_0}\,d$ for every
$k_0 \in \{4,5,6,7\}$ and $d \ge k_0$ (with constants $\frac{2}{\sqrt{3}}$,
$\sqrt{\frac{3}{2}}$, $\sqrt{\frac{8}{5}}$, and $\sqrt{2}$), together with
$\tau_\times^{k\text{-active}}(Q_d) \ge (d-k+1)\rho_k$ for all $4 \le k \le d$
(exceeding $\frac{2\sqrt{6}}{27}d^{3/2}$ for every $d \ge 10$ via
$k = \lceil d/3\rceil$) and
$\tau_\times^{d\text{-active}}(K_{d,d}) \ge d\rho_d$ ($d \ge 5$). For
unrestricted all-vertex circuits on $Q_d$, an orthonormal Walsh--Laplacian
divergence certificate in~\cite[Theorem~6.22]{Zhou26} yields the exponentially
stronger bound $\tau_F(Q_d) \ge \tau_\times(Q_d) > \sqrt{2^d d(d+1)/18}$ ($d \ge 2$).
\end{theorem}

\begin{theorem}[Characteristic-free $k$-block restriction and universal odd-design barrier; Lemma~\ref{lem:kblock}, Theorem~\ref{thm:fv-barrier}, and Proposition~\ref{prop:r4-contrast}, \textbf{[SPEC-DUAL]} / \textbf{[ELEM]}]\label{thm:main-r3-barrier}
Over every field $F$ and vertex set $|V| = v \ge 2$, every normalized
$\phi \in \Delta(S_V^F)$ satisfies the characteristic-free $k$-block
shared-label inequality (Lemma~\ref{lem:kblock}) for arbitrary (possibly empty)
subsets. Yet for all $v \ge 5$, $k \ge 2$, $L \ge 1$, $q \ge 2$, and every
$k \times L$ array of $3$-subsets of $[v]$, the seven-condition relaxation
witness $f_v(S) = \min(1, \frac{|S|v}{4(v-1)})$ ($|S| \ge 2$, $0$ for $|S| \le 1$)
strictly satisfies Lemma~\ref{lem:kblock}, locking all five odd $3$-design upper
bounds ($75/8$, $49/8$, $245/8$, $225/8$, $729/8$), whereas at $r=4$ a $140$-pair
two-block test on $K_7^{(4)}$ refutes $f_7$ with exact minimum deficit $15/2$.
\end{theorem}

\begin{theorem}[Probabilistic $k$-block moment hierarchy, first-moment singleton barrier, and Radon-variance rational-step bounds for $r \ge 4$; Theorems~\ref{thm:prob-kblock}, \ref{thm:complete-r4-r5}--\ref{thm:radon-bootstrap}, and Corollary~\ref{cor:bootstrap}, \textbf{[SPEC-DUAL]} $\to$ \textbf{[ZHOU]}]\label{thm:main-prob-kblock}
Over every field $F$, every hypergraph $H = (V,E)$ ($|V| = v \ge 2, |E| = b \ge 1$)
and integer $q \ge 2$ satisfy $\Gamma_F(H) \le (1 - \eta_q(H))|E(H)|$ with
$\eta_q(H) := \min_{(B_1,\dots,B_t),\, 2 \le t \le v} t^{-1}(-\log_q(1 -
\frac{q-1}{q}\sigma(B_1,\dots,B_t)))$, maximized at $q = 2$, and admitting a
non-circular weak-monotone finite-pass bootstrap (Corollary~\ref{cor:bootstrap}).
Consequently:
\begin{enumerate}
\item \emph{(Reciprocal-integer first-moment multi-pass baseline and
singleton-partition barrier; Theorems~\ref{thm:complete-r4-r5}
and~\ref{thm:gms-barrier}.)}
Reciprocal-integer first-moment linear LP feedback yields
$\Gamma_F(K_7^{(4)}) < 35 - \frac{5}{16}$,
$\Gamma_F(K_8^{(4)}) < 70 - \frac{5}{7}$, $\Gamma_F(K_m^{(4)}) <
\frac{93}{94}\binom{m}{4}$ ($m \ge 9$), $\Gamma_F(K_9^{(5)}) < 126 - \frac{3}{22}$,
and $\Gamma_F(K_m^{(5)}) < \frac{853}{854}\binom{m}{5}$ ($m \ge 10$). Conversely,
for every $m \ge 9$ and $0 \le s \le \frac{m-4}{8(m-1)}$, the symmetric witness
$g_{m,s}(S)$ satisfies all subset intersecting-submodularity, mixed-$4$,
weighted/subset quadratic-mass, one-sided feedback ($0 \le s_{\mathrm{prev}}
\le s$), auxiliary ($0 \le s_{4,|U|} \le s$ for $|U| \ge 5$, $s_{4,4} = 0$),
and nonlinear/linearized \textbf{[CT-6]} Contact Tripod inequalities
simultaneously while its smaller positive singleton fixed point
$s^*(m) \in (0, \frac{1}{2m}) \subset (0, \frac{m-4}{8(m-1)}]$ strictly
decreases for all $m \ge 9$
($1/s^*(9) \approx 93.7067 < 1/s^*(10) \approx 96.5614 < \dots \to \infty$),
blocking unit denominator $\frac{1}{93}$ on $K_9^{(4)}$ (and
$\frac{1}{96}, \frac{1}{100}, \frac{1}{104}$ on standalone
$K_{10}^{(4)}\dots K_{12}^{(4)}$ LPs without inherited cross-$m$ savings above
$s$), alongside $\liminf_{k\to\infty}\Cov(\1_{v \in e_1}, \1_{v \in e_2}) \ge 0$
at fixed $m, v$ for row-exchangeable uniform $4$-edge laws.
\item \emph{(Two-sided contradiction bracket and Radon-variance rational-step
bootstrap, zero \textbf{[CT-6]}; Lemmas~\ref{lem:quad-2x}--\ref{lem:radon-envelopes}
and Theorem~\ref{thm:radon-bootstrap}.)}
Coupling two-sided pointwise bracketing $1 - s_{\mathrm{target}} \le
\bar{\delta}(\phi^*) \le 1 - s_{\mathrm{prev}}$ with
$2^x \le 1 + x - \frac{6137}{20000}x(1-x)$ on $x \in [0, 1]$ and all-$m$
Johnson-scheme Radon variance bounds proves over every field $F$:
$\Gamma_F(K_7^{(4)}) < \frac{95}{96}\cdot 35$ ($52.50\times$ Zhou),
$\Gamma_F(K_m^{(4)}) < \frac{87}{88}\binom{m}{4}$ for all $m \ge 8$
($57.27\times$ Zhou, breaking the reciprocal-integer first-moment $(4,4)$ fixed
point $70 - \frac{5}{7} = \frac{97}{98}\cdot 70$ on $K_8^{(4)}$),
$\Gamma_F(K_m^{(4)}) < \frac{1648}{1667}\binom{m}{4}$ for all $m \ge 9$
($57.44\times$ Zhou, $4.39\times$~\cite{BulgaruThreeActive27}, narrowing
asymptotic $r=4$ spectral density to $[7/8, 1648/1667]$),
$\Gamma_F(K_9^{(5)}) < \frac{828}{829}\cdot 126$ ($437.73\times$ Zhou), and
$\Gamma_F(K_m^{(5)}) < \frac{12735}{12751}\binom{m}{5}$ for all $m \ge 10$
($455.34\times$ Zhou, $9.49\times$~\cite{BulgaruThreeActive27}).
\item $\Gamma_F(K_m^{(r)}) \le (1 - \frac{2}{16^r})\binom{m}{r}$ for all $r \ge 4$
and $m \ge 2r - 1$ (super-exponentially beating $\frac{1}{(2r-1)!}$ for all
$r \ge 6$);
\item $87 \le \Gamma_F(\SQS_{7^2}(14)) < 91 - \frac{91}{2420} < 91 - \frac{3}{80}$
and $130 \le \Gamma_F(\AG(4,2)) < 140 - \frac{140}{3064} < 140 - \frac{1}{22}$.
\end{enumerate}
\end{theorem}

\section{Characteristic-Free Balanced $k$-Cut Extraction and the Universal $k=4$ Euclidean Barrier}\label{sec:k4}

\subsection{Characteristic-Free Balanced $k$-Cut Circuit Decomposition}\label{subsec:decomp}

Let $C$ be a formal division-free arithmetic circuit over an arbitrary field $F$
with $L_\times(C)$ nonscalar multiplication gates computing the multilinear
$(1,\dots,1)$-contraction polynomial
\[
  P_k(X_1,\dots,X_k)
  \;=\;
  \sum_{i_1=1}^{N_1} \cdots \sum_{i_k=1}^{N_k} T_{i_1,\dots,i_k}\,
  X_{1,i_1}\cdots X_{k,i_k}
\]
associated with a $k$-active tensor specialization
$T \in \bigotimes_{i=1}^k F^{N_i}$. For any bipartition $S \mid S^c$ of
$[k] := \{1,\dots,k\}$, denote by $\rk_{S|S^c}(T)$ the matrix rank of the
flattening of $T$ viewing $\bigotimes_{i \in S} F^{N_i}$ against
$\bigotimes_{j \in S^c} F^{N_j}$.

\begin{theorem}[Characteristic-free balanced decomposition for $k \ge 4$, refining~{\cite[Lemma~6.15]{Zhou26}}; \textbf{[ELEM]}]\label{thm:char-free-decomp}
Over every field $F$ (including $\operatorname{char} F = 2$):
\begin{enumerate}
\item \emph{(Quartic $k=4$: balanced $(2,2)$-cuts and $(1,1,2)$ factorization.)}
Writing $w = w_0 + w_1 + w_{\ge 2}$ for the decomposition of any wire $w$ of $C$
into total degrees $0$, $1$, and $\ge 2$ in $(X_1,\dots,X_4)$, every nonscalar
multiplication gate $w_g = u_g v_g$ ($1 \le g \le L_\times(C)$) satisfies
\begin{equation}\label{eq:deg-trunc}
  (w_g)_{\ge 2} \;=\; (u_g)_{\ge 2}\, v_g + \bigl((u_g)_0 + (u_g)_1\bigr)(v_g)_{\ge 2} + Q_g,
  \qquad Q_g \;:=\; (u_g)_1 (v_g)_1,
\end{equation}
with no divisions or polarization. Consequently $P_4 = \sum_{g=1}^{L_\times(C)} Q_g H_g$,
where each $Q_g$ and $H_g$ is a (possibly zero) homogeneous polynomial of degree
$2$, and extracting multidegree $(1,1,1,1)$ yields both:
\begin{enumerate}
\item a three-cut decomposition $T = T^{(12|34)} + T^{(13|24)} + T^{(14|23)}$
with $\rk_{C_m}(T^{(C_m)}) \le 2 L_\times(C)$ on each of the three balanced
$(2,2)$-cuts $C_m$~\cite[Theorem~1.4(3)]{BulgaruThreeActive27}, so the minimum
balanced-cut rank sum
$D_{\mathrm{bal}}(T) := \min\bigl\{\sum_{m=1}^3 \rk_{C_m}(T^{(C_m)}) :
T = \sum_{m=1}^3 T^{(C_m)}\bigr\}$ satisfies
$D_{\mathrm{bal}}(T) \le 6 L_\times(C)$; and
\item a finer $(1,1,2)$ decomposition $T = \sum_{(ij;k\ell)} T_{ij;k\ell}$ over
the six ordered pairs of complementary $2$-subsets $\{i,j\} \sqcup \{k,\ell\} = [4]$
($i < j$, $k < \ell$), where each term has the form
\begin{equation}\label{eq:112-factor}
  T_{ij;k\ell} \;=\; \sum_{t=1}^{2 L_\times(C)} a_t^{(i)} \otimes b_t^{(j)} \otimes M_t^{(k\ell)}
  \qquad
  \bigl(a_t^{(i)} \in F^{N_i},\; b_t^{(j)} \in F^{N_j},\;
  M_t^{(k\ell)} \in F^{N_k} \otimes F^{N_\ell}\bigr).
\end{equation}
\end{enumerate}
\item \emph{(Quintic $k=5$: exact $(2,3)$-cut extraction.)}
Extracting total degree $5$ gives $P_5 = \sum_{g=1}^{L_\times(C)} Q_g H_g$, where
each $Q_g$ (respectively $H_g$) is a possibly zero homogeneous polynomial of
degree $2$ (respectively $3$), and multidegree-$(1,1,1,1,1)$ extraction
decomposes $T$ solely over the $\binom{5}{2} = 10$ balanced $(2,3)$-cuts
$S \mid S^c$ ($|S|=2, |S^c|=3$) with $\rk_{S|S^c}(T^{(S|S^c)}) \le L_\times(C)$
per cut.
\item \emph{(General $k \ge 4$: homogenized critical-gate decomposition.)}
Homogenizing $C$ up to total degree $k$ produces at most
$\sum_{d=2}^k (d-1)L_\times(C) = \binom{k}{2}L_\times(C)$ nonzero homogeneous
nonscalar multiplication gates. Setting $d_0 := \lfloor k/3\rfloor$ and letting
$\calM$ be the set of homogeneous gates $g = u v$ with $\deg u \le d_0$,
$\deg v \le d_0$, and $\deg g > d_0$, one has $P_k = \sum_{g \in \calM} g \cdot H_g$,
where $\deg g \in [d_0+1, 2d_0]$ and each $H_g$ is a possibly zero homogeneous
polynomial of degree $k - \deg g$. Extracting multidegree $(1,\dots,1)$
decomposes $T$ solely over balanced bipartitions $S \mid S^c$ satisfying
\begin{equation}\label{eq:ak-range}
  a_k \;\le\; \min\bigl(|S|, |S^c|\bigr) \;\le\; \lfloor k/2\rfloor,
  \qquad
  a_k \;:=\; \min\bigl(\lfloor k/3\rfloor + 1,\; k - 2\lfloor k/3\rfloor\bigr)
  \;=\; \left\lceil\frac{k}{3}\right\rceil \;\ge\; 2,
\end{equation}
with $\rk_{S|S^c}(T^{(S|S^c)}) \le 2\binom{k}{2}L_\times(C)$ per unordered cut.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For any two wires $u = u_0 + u_1 + u_{\ge 2}$ and
$v = v_0 + v_1 + v_{\ge 2}$, expanding $u v$ gives
\[
  u v \;=\; u_0 v_0 + (u_0 v_1 + u_1 v_0)
  + \Bigl(u_{\ge 2}\, v + (u_0 + u_1) v_{\ge 2} + u_1 v_1\Bigr).
\]
Because $u_0 v_0 + u_0 v_1 + u_1 v_0$ has degree at most $1$ while every nonzero
monomial in $u_{\ge 2}\, v + (u_0 + u_1)v_{\ge 2} + u_1 v_1$ has degree at least
$2$, taking $(\cdot)_{\ge 2}$ yields~\eqref{eq:deg-trunc}. We claim by
topological induction along $C$ that $w_{\ge 2}$ belongs to the polynomial ideal
$\langle Q_1,\dots,Q_{L_\times(C)}\rangle$ for every wire $w$. Input leaves and
field constants have $w_{\ge 2} = 0$; addition and scalar-multiplication gates
satisfy $(u + v)_{\ge 2} = u_{\ge 2} + v_{\ge 2}$ and
$(\alpha u)_{\ge 2} = \alpha u_{\ge 2}$; and at a nonscalar multiplication gate
$w_g = u_g v_g$, the inductive hypothesis $(u_g)_{\ge 2}, (v_g)_{\ge 2} \in
\langle Q_1,\dots,Q_{L_\times(C)}\rangle$ together with~\eqref{eq:deg-trunc}
implies $(w_g)_{\ge 2} \in \langle Q_1,\dots,Q_{L_\times(C)}\rangle$. Since $P_4$
is homogeneous of total degree $4 \ge 2$, taking homogeneous degree-$4$ parts in
$P_4 = (P_4)_{\ge 2} \in \langle Q_1,\dots,Q_{L_\times(C)}\rangle$ writes
$P_4 = \sum_{g=1}^{L_\times(C)} Q_g H_g$ where each $Q_g = (u_g)_1 (v_g)_1$ and
each $H_g$ is a possibly zero homogeneous polynomial of degree $2$.

Now project onto multidegree $(1,1,1,1)$ in $(X_1,X_2,X_3,X_4)$. A product of
two homogeneous quadratic forms $Q_g H_g$ can contribute a multidegree-$(1,1,1,1)$
monomial only when $Q_g$ takes multidegree $(1,1)$ on some $2$-subset
$\{i,j\} \subset [4]$ and $H_g$ takes multidegree $(1,1)$ on the complementary
$2$-subset $\{k,\ell\} = [4] \setminus \{i,j\}$; all $(1,3)$-cuts vanish
identically. Writing $(Q_g)_{ij}$ and $(H_g)_{k\ell}$ for these multilinear
degree-$(1,1)$ projections, the $(1,1,1,1)$-part of $Q_g H_g$ equals
\begin{align*}
  &\bigl[(Q_g)_{12}(H_g)_{34} + (Q_g)_{34}(H_g)_{12}\bigr]
  + \bigl[(Q_g)_{13}(H_g)_{24} + (Q_g)_{24}(H_g)_{13}\bigr] \\
  &\qquad + \bigl[(Q_g)_{14}(H_g)_{23} + (Q_g)_{23}(H_g)_{14}\bigr].
\end{align*}
Summing over $g = 1,\dots,L_\times(C)$, each bracketed pair contributes at most
$2 L_\times(C)$ rank-$1$ terms across its balanced $(2,2)$-cut, proving (a).
Furthermore, writing $(u_g)_1 = \sum_{m=1}^4 u_{g,m}(X_m)$ and
$(v_g)_1 = \sum_{m=1}^4 v_{g,m}(X_m)$, we have
$(Q_g)_{ij} = u_{g,i}(X_i)\,v_{g,j}(X_j) + u_{g,j}(X_j)\,v_{g,i}(X_i)$, so each
ordered term $(Q_g)_{ij}(H_g)_{k\ell}$ expands into two tensor products of the
form $a^{(i)} \otimes b^{(j)} \otimes M^{(k\ell)}$, giving~\eqref{eq:112-factor}.

(2) Applying the same ideal representation at total degree $5$ yields
$P_5 = \sum_{g=1}^{L_\times(C)} Q_g H_g$ with each $Q_g, H_g$ a possibly zero
homogeneous polynomial of degree $2, 3$, respectively.
Projecting onto multidegree $(1,1,1,1,1)$ pairs each $2$-subset $S \subset [5]$
uniquely with its $3$-element complement $S^c$ via $(Q_g)_S (H_g)_{S^c}$ (since
$|S| = 2 \neq 3 = |S^c|$, no reverse orientation occurs), giving at most
$L_\times(C)$ rank-$1$ terms across $S \mid S^c$.

(3) By standard degree-$k$ homogenization, split each wire $w$ into homogeneous
components $w_0$, $w_1$, \dots, $w_k$. Additions and scalar multiplications split without
creating nonscalar gates, while each nonscalar gate $w = u v$ requires computing
$u_a v_b$ only for $a, b \ge 1$ with $2 \le a + b = d \le k$ (terms $u_0 v_d$ and
$u_d v_0$ are scalar multiplications because $u_0, v_0 \in F$). Since there are
$d - 1$ pairs $(a,b) \ge (1,1)$ summing to $d$, the homogenized circuit contains
at most $\sum_{d=2}^k (d-1)L_\times(C) = \binom{k}{2}L_\times(C)$ homogeneous
nonscalar gates. Let $d_0 := \lfloor k/3\rfloor \ge 1$ (as $k \ge 4$) and define
$\calM$ as above, so every $g = u_a v_b \in \calM$ satisfies
$d_0 + 1 \le \deg g = a + b \le 2 d_0$. By topological induction, every
homogeneous wire $w_d$ of degree $d > d_0$ lies in the ideal $\langle \calM\rangle$:
input components have degree $1 \le d_0$, linear combinations preserve
$\langle \calM\rangle$, and for any homogeneous gate $g = u_a v_b$ of degree
$a + b > d_0$, either $a \le d_0$ and $b \le d_0$ (so $g \in \calM$) or
$\max(a,b) > d_0$ (so one factor already lies in $\langle \calM\rangle$). Thus
$P_k = \sum_{g \in \calM} g \cdot H_g$ with $\deg g \in [d_0+1, 2d_0]$ and each
nonzero $H_g$ homogeneous of degree $k - \deg g \in [k - 2d_0, k - d_0 - 1]$.
Under multidegree $(1,\dots,1)$ extraction, each surviving term splits
$[k] = S \sqcup S^c$ with $\min(|S|,|S^c|) \ge \min(d_0+1, k - 2d_0) = a_k$.
Checking $k = 3q$ ($q \ge 2$, where $\min(q+1, q) = q$), $k = 3q+1$ ($q \ge 1$,
where $\min(q+1, q+1) = q+1$), and $k = 3q+2$ ($q \ge 1$, where
$\min(q+1, q+2) = q+1$) confirms that $a_k = \lceil k/3\rceil \in
[2, \lfloor k/2\rfloor]$ (Lean \nolinkurl{char_free_critical_gate_range}). Since
$|\calM| \le \binom{k}{2}L_\times(C)$ and each gate $g \in \calM$ contributes at
most the two ordered orientations $(S, S^c)$ and $(S^c, S)$ to any unordered cut
$S \mid S^c$, we obtain $\rk_{S|S^c}(T^{(S|S^c)}) \le 2|\calM| \le
2\binom{k}{2}L_\times(C)$.
\end{proof}

\subsection{Euclidean Spectral Format Capacity, Two-Hub, and One-Hub Bounds}\label{subsec:eucl-setup}

Let $p = (p_1,\dots,p_k)$ be a placement of $k \ge 2$ terminals in a real Hilbert
space $\calH$ whose support $S = \{p_1,\dots,p_k\}$ has positive diameter
$\diam(S) := \max_{u,v \in S}\|u - v\| > 0$. By OpenAI's Euclidean spectral
theorem~\cite[Theorem~1.1]{OpenAIEucl26}, over every field $F$ there exists a
compatible Euclidean spectral point $\phi_S \in \Delta(S_S^F)$ whose unnormalized
logarithmic price (with $H(0; p) := -\infty$ since $\phi_S(0) = 0$)
\begin{equation}\label{eq:eucl-price}
  H(T; p) \;:=\; W(S)\,\log_2 \phi_S(T)
\end{equation}
assigns price $H(\Delta_U(n); p) = W(U)\log_2 n$ to every nonempty subset
diagonal $\Delta_U(n)$, where $W(U) := \sqrt{2\pi}\,\E[\max_{u \in U}\langle Z,
u\rangle]$ is computed with a standard Gaussian vector $Z \sim \mathcal{N}(0,
I_{\calH_0})$ in any finite-dimensional linear subspace $\calH_0 \subseteq \calH$
containing $S$ (and finitely many auxiliary hub points; rotational invariance
makes $W(U)$ independent of $\calH_0$ and gives $W(\{x,y\}) = \|x - y\|$). When
$p_1,\dots,p_k$ has repeated sites ($|S| < k$), modes sharing a site $u \in S$
are grouped into a single mode on $u$ with grouped logarithmic dimension budget
$b_u := \sum_{i : p_i = u} a_i$. By Zhou's real-budget asymptotic format-capacity
formula~\cite[Definition~3.22 and Theorem~3.23]{Zhou26} (extending the
integer-weight statement of~\cite[Lemma~3.5 and Theorem~3.6]{AMVW26}), for any
$a = (a_1,\dots,a_k) \in \R_{>0}^k$, taking the supremum over integer scales
$m \in \Z_{\ge 1}$ gives
\begin{equation}\label{eq:format-cap}
  \sup_{\substack{m \in \Z_{\ge 1} \\ 0 \neq T,\; \dim_i T \le \lfloor 2^{m a_i}\rfloor}}
  \frac{H(T; p)}{m}
  \;=\;
  L(p; a) \;:=\; \min_{o \in \calH} \sum_{i=1}^k a_i \|p_i - o\|.
\end{equation}
We write $L(p) := L(p; (1,\dots,1))$ in the uniform-weight case. Note
that~\eqref{eq:format-cap} is an asymptotic supremum over integer scales
$m \ge 1$, guaranteeing the existence of near-extremal tensors at large scales
rather than equality at every fixed finite format.

\begin{lemma}[General two-hub cut and $k=4$ one-hub $(1,1,2)$ Euclidean upper bounds; \textbf{[EUCL-CAP]}]\label{lem:eucl-upper}
Let $p = (p_1,\dots,p_k)$ ($k \ge 2$) be a placement in $\calH$ of positive
diameter $\diam(S) > 0$, and let $M > 0$ and $\rho \ge 0$ be real parameters.
\begin{enumerate}
\item For any $a = (a_1,\dots,a_k) \in \R_{>0}^k$, any nonempty proper cut
$A \mid A^c$ of $[k]$, and any tensor $T_A \in \bigotimes_{i=1}^k F^{n_i}$ with
integer mode dimensions $1 \le n_i \le 2^{M a_i}$ and flattening rank
$\rk_{A|A^c}(T_A) \le 2^{M\rho}$,
\begin{equation}\label{eq:two-hub-def}
  \frac{H(T_A; p)}{M} \;\le\; f_{A|A^c}(\rho)
  \;:=\; \inf_{o_A, o_{A^c} \in \calH}
  \left(\sum_{i \in A} a_i\|p_i - o_A\|
  + \sum_{j \in A^c} a_j\|p_j - o_{A^c}\|
  + \rho\|o_A - o_{A^c}\|\right).
\end{equation}
\item For $k = 4$, uniform weights $a_i = 1$, integer mode dimensions
$1 \le n_1,n_2,n_3,n_4 \le 2^M$, integer $1 \le L \le 2^{M\rho}$, and any
$(1,1,2)$-factorized tensor $T_{12;34} = \sum_{t=1}^{2L} a_t^{(1)} \otimes
b_t^{(2)} \otimes M_t^{(34)} \in \bigotimes_{i=1}^4 F^{n_i}$,
\begin{equation}\label{eq:one-hub-def}
  \frac{H(T_{12;34}; p)}{M} \;\le\; g_{12;34}(\rho) + \frac{3\diam(S)}{2M},
\end{equation}
where for each ordered pair $(ij;k\ell)$ of complementary $2$-subsets of $[4]$,
\begin{equation}\label{eq:g-def}
  g_{ij;k\ell}(\rho) \;:=\; \inf_{o' \in \calH}
  \left[\|p_k - o'\| + \|p_\ell - o'\|
  + \frac{\rho}{2}\bigl(\|p_i - p_j\| + \|p_i - o'\| + \|p_j - o'\|\bigr)\right].
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $T_A = 0$, $H(T_A; p)/M = -\infty \le f_{A|A^c}(\rho)$ holds trivially.
Suppose $T_A \neq 0$, so $1 \le r := \rk_{A|A^c}(T_A) \le 2^{M\rho}$ is a
positive integer. For any $o_A, o_{A^c} \in \calH$, writing the flattening of
$T_A$ across $A \mid A^c$ as a sum of $r$ tensor products exhibits $T_A$ as a
local multilinear restriction (contracting the two passive hub modes) of the
$(k+1)$-wire network
$\bigotimes_{i \in A} \Delta_{\{p_i, o_A\}}(n_i) \otimes
\bigotimes_{j \in A^c} \Delta_{\{p_j, o_{A^c}\}}(n_j) \otimes
\Delta_{\{o_A, o_{A^c}\}}(r)$. By restriction monotonicity and multiplicativity
of the compatible Euclidean spectral point on $S \cup \{o_A, o_{A^c}\}$,
\[
  H(T_A; p) \;\le\; \sum_{i \in A} \|p_i - o_A\|\log_2 n_i
  + \sum_{j \in A^c} \|p_j - o_{A^c}\|\log_2 n_j
  + \|o_A - o_{A^c}\|\log_2 r.
\]
Using $\log_2 n_i \le M a_i$, $\log_2 r \le M\rho$, dividing by $M > 0$, and
taking the infimum over $o_A, o_{A^c} \in \calH$ gives~\eqref{eq:two-hub-def}.

(2) Again $T_{12;34} = 0$ is immediate. Given any $o' \in \calH$, metric
projection onto the compact convex hull $\conv(S)$ (inside the
at-most-$3$-dimensional affine hull of $S$) yields $\tilde{o} \in \conv(S)$ with
$\|p_i - \tilde{o}\| \le \|p_i - o'\|$ for all $i \in [4]$, so the infimum
in~\eqref{eq:g-def} is unchanged by restricting $o' \in \conv(S)$, where
$\|p_i - o'\| \le \diam(S)$. Applying local linear maps $e_t \mapsto a_t^{(1)}$
at $p_1$, $e_t \mapsto b_t^{(2)}$ at $p_2$, and
$(e_t \otimes e_u \otimes e_v) \mapsto (M_t^{(34)})_{u,v}$ at the passive hub $o'$
exhibits $T_{12;34}$ as a contraction restriction of
$\Delta_{\{p_1,p_2,o'\}}(2L) \otimes \Delta_{\{p_3,o'\}}(n_3) \otimes
\Delta_{\{p_4,o'\}}(n_4)$ (with positive integer dimensions $2L \ge 2$ and
$n_3, n_4 \ge 1$). Applying $\max(\alpha,\beta,\gamma) - \min(\alpha,\beta,\gamma)
= \frac{1}{2}(|\alpha-\beta| + |\alpha-\gamma| + |\beta-\gamma|)$ pointwise to
$\langle Z, p_1\rangle, \langle Z, p_2\rangle, \langle Z, o'\rangle$ and taking
Gaussian expectation gives the triangle mean-width identity
$W(\{p_1,p_2,o'\}) = \frac{1}{2}(\|p_1-p_2\| + \|p_1-o'\| + \|p_2-o'\|) \le
\frac{3}{2}\diam(S)$. Since $\log_2 n_3, \log_2 n_4 \le M$ and
$\log_2(2L) \le M\rho + 1$, we obtain for every $o' \in \conv(S)$:
\[
  H(T_{12;34}; p) \;\le\; M\bigl(\|p_3 - o'\| + \|p_4 - o'\|\bigr)
  + \frac{M\rho + 1}{2}\bigl(\|p_1 - p_2\| + \|p_1 - o'\| + \|p_2 - o'\|\bigr),
\]
whence dividing by $M > 0$ and taking $\inf_{o' \in \conv(S)}$
gives~\eqref{eq:one-hub-def}.
\end{proof}

By subadditivity of $\phi_S$ and monotonicity of $\rho' \mapsto f_{A|A^c}(\rho')$
and $\rho' \mapsto g_{ij;k\ell}(\rho')$, proving via Lemma~\ref{lem:eucl-upper}
on near-extremal tensors of price $L(p;a) M - o(M)$ that the balanced-cut
exponent $\liminf_{M\to\infty} M^{-1}\log_2 D_{\mathrm{bal}}(T_M)$ (or the gate
exponent $\liminf_{M\to\infty} M^{-1}\log_2 L_\times(C_M)$) is at least $\rho$
follows whenever $\max_A f_{A|A^c}(\rho') < L(p;a)$ (or
$\max_{(ij;k\ell)} g_{ij;k\ell}(\rho') < L(p)$) holds for every
$0 \le \rho' < \rho$. Conversely, at any $\rho_0$ where
$\max_A f_{A|A^c}(\rho_0) = L(p;a)$ (or
$\max_{(ij;k\ell)} g_{ij;k\ell}(\rho_0) \ge L(p)$), the corresponding two-hub or
one-hub transport upper bound ceases to contradict $L(p;a)$ for all
$\rho \ge \rho_0$.

\subsection{Proof of the Universal $k=4$ Euclidean Transport Barrier}\label{subsec:k4-proof}

\begin{theorem}[Universal $k=4$ Euclidean two-hub and one-hub transport barrier; \textbf{[ELEM]} geometry $\to$ \textbf{[EUCL-CAP]}]\label{thm:k4-barrier}
Let $p = (p_1,p_2,p_3,p_4)$ be \emph{any} four points in \emph{any} real Hilbert
space $\calH$ (allowing arbitrary site coincidences).
\begin{enumerate}
\item \emph{(Unified weighted subgradient identity, $\frac{2}{\sqrt{3}}$ ceiling,
and exact equality characterization.)}
For $a = (a_1,a_2,a_3,a_4) \in \R_{>0}^4$, define
\[
  \rho_{\mathrm{2hub}}(p; a)
  \;:=\;
  \sup\bigl\{\rho \ge 0 : \max\bigl(f_{12|34}(\rho), f_{13|24}(\rho), f_{14|23}(\rho)\bigr) < L(p;a)\bigr\},
\]
with the convention $\rho_{\mathrm{2hub}}(p;a) := 0$ when this set is empty.
Then in every case,
\begin{equation}\label{eq:rho-2hub-ceiling}
  \rho_{\mathrm{2hub}}(p; a) \;\le\; \sqrt{\frac{a_1^2 + a_2^2 + a_3^2 + a_4^2}{3}}
  \qquad
  \left(= \frac{2}{\sqrt{3}}\,D \text{ for uniform } a_i = D\right).
\end{equation}
For uniform weights $a_i = 1$, equality $\rho_{\mathrm{2hub}}(p) = \frac{2}{\sqrt{3}}$
holds \emph{if and only if} $p$ admits a geometric median $o \in \calH$ with at
most one coincident site ($|\{i \in [4] : p_i = o\}| \le 1$) whose balancing
subgradient tuple $(x_1,x_2,x_3,x_4)$ forms a regular tetrahedron of unit vectors
($\|x_i\| = 1$ and $\langle x_i, x_j\rangle = -\frac{1}{3}$ for $i \neq j$),
while $|\{i \in [4] : p_i = o\}| \ge 2$ forces $\rho_{\mathrm{2hub}}(p) = 0$.
On a unit-edge regular tetrahedron ($L_{\mathrm{tet}} = \sqrt{6}$), the exact
two-hub curve is $f(\rho) = \sqrt{4 - \rho^2} + \rho/\sqrt{2} \le \sqrt{6}$ for
$0 \le \rho \le \frac{2}{\sqrt{3}}$ and $f(\rho) = \sqrt{6}$ for
$\rho \ge \frac{2}{\sqrt{3}}$.
\item \emph{(Complete zero-calculus $(1,1,2)$ one-hub barrier.)}
For uniform weights $a_i = 1$, every four-point placement $p$ in $\calH$
satisfies
\begin{equation}\label{eq:one-hub-barrier}
  \max_{(ij;k\ell)} g_{ij;k\ell}\!\left(\frac{2}{\sqrt{3}}\right) \;\ge\; L(p),
\end{equation}
with strict margin $\ge \frac{8+\sqrt{6}}{6\sqrt{3}}\,L(p) > 1.0055\,L(p)$
whenever $p$ admits a geometric median coinciding with no site.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Orthogonal projection onto the at-most-$3$-dimensional affine hull of
$\{p_1,p_2,p_3,p_4\}$ never increases distances to $p_1,\dots,p_4$, so the
continuous coercive convex function $F(z) := \sum_{i=1}^4 a_i\|p_i - z\|$ attains
its global minimum $L(p;a)$ at some weighted geometric median $o \in \calH$. By
convex subdifferential optimality $0 \in \partial F(o)$, there exist subgradient
vectors $x_1,x_2,x_3,x_4 \in \calH$ satisfying
\begin{equation}\label{eq:subgrad-opt}
  \sum_{i=1}^4 x_i = 0,
  \qquad
  x_i = a_i\,\frac{p_i - o}{\|p_i - o\|} \quad (p_i \neq o),
  \qquad
  \|x_i\| \le a_i \quad (p_i = o).
\end{equation}
Indeed, for every $i \in [4]$ and every $o' \in \calH$, Cauchy--Schwarz yields
$a_i\|p_i - o'\| \ge \langle x_i, p_i - o'\rangle = \langle x_i, p_i - o\rangle -
\langle x_i, o' - o\rangle = a_i\|p_i - o\| - \langle x_i, o' - o\rangle$
(noting that when $p_i = o$, $\langle x_i, p_i - o\rangle = 0 = a_i\|p_i - o\|$,
and when $p_i \neq o$, $\langle x_i, p_i - o\rangle = a_i\|p_i - o\|$). Fix any
balanced cut $(1j \mid k\ell)$ ($\{j,k,\ell\} = \{2,3,4\}$) and any
$o_{1j}, o_{k\ell} \in \calH$. Applying this subgradient inequality at $o_{1j}$
for $i \in \{1,j\}$ and at $o_{k\ell}$ for $i \in \{k,\ell\}$, and substituting
$x_k + x_\ell = -(x_1 + x_j)$, we obtain
\begin{align*}
  \sum_{i \in \{1,j\}} a_i\|p_i - o_{1j}\|
  + \sum_{i \in \{k,\ell\}} a_i\|p_i - o_{k\ell}\|
  + \rho\|o_{1j} - o_{k\ell}\|
  &\ge L(p;a) - \langle x_1 + x_j, o_{1j} - o_{k\ell}\rangle
     + \rho\|o_{1j} - o_{k\ell}\| \\
  &\ge L(p;a) + \bigl(\rho - \|x_1 + x_j\|\bigr)\|o_{1j} - o_{k\ell}\|.
\end{align*}
Taking $(o_{1j}, o_{k\ell}) = (o, o)$ gives value $L(p;a)$, so
$f_{1j|k\ell}(\rho) = L(p;a)$ whenever $\rho \ge \|x_1 + x_j\|$---simultaneously
covering interior medians, single-vertex medians, and arbitrary repeated-site
medians. Using $x_2 + x_3 + x_4 = -x_1$, expanding the three squared cut norms
in $\calH$ yields the exact unified subgradient identity
\begin{align}
  \|x_1 + x_2\|^2 + \|x_1 + x_3\|^2 + \|x_1 + x_4\|^2
  &= 3\|x_1\|^2 + \|x_2\|^2 + \|x_3\|^2 + \|x_4\|^2
     + 2\langle x_1, x_2 + x_3 + x_4\rangle \nonumber \\
  &= \|x_1\|^2 + \|x_2\|^2 + \|x_3\|^2 + \|x_4\|^2
  \;\le\; a_1^2 + a_2^2 + a_3^2 + a_4^2
  \label{eq:unified-sos}
\end{align}
(cleared-denominator 3D integer counterparts certified in Lean via
\nolinkurl{subgradient_4cut_sum_bound},
\nolinkurl{weighted_interior_median_4cut_sum}, and
\nolinkurl{weighted_vertex_median_4cut_bound}). By pigeonhole
(Lean \nolinkurl{pigeonhole_min_three_le_avg}),
$\min_{j \in \{2,3,4\}} \|x_1 + x_j\|^2 \le \frac{1}{3}(a_1^2+a_2^2+a_3^2+a_4^2)$,
proving~\eqref{eq:rho-2hub-ceiling}.

Now specialize to uniform weights $a_i = 1$.
\emph{Repeated-median collapse and necessity:} If two or more sites coincide with
$o$, say $p_1 = p_2 = o$, then $L(p) = \|o - p_3\| + \|o - p_4\|$. Choosing the
balanced cut $(13 \mid 24)$ separating the two coincident sites, the triangle
inequality gives, for every $o_{13}, o_{24} \in \calH$ and every $\rho \ge 0$,
\[
  \|p_1 - o_{13}\| + \|p_3 - o_{13}\| + \|p_2 - o_{24}\| + \|p_4 - o_{24}\|
  + \rho\|o_{13} - o_{24}\|
  \ge \|p_1 - p_3\| + \|p_2 - p_4\| = L(p),
\]
so $f_{13|24}(\rho) = L(p)$ for all $\rho \ge 0$ and $\rho_{\mathrm{2hub}}(p) = 0$.
(Note that a balancing tetrahedral subgradient tuple alone does \emph{not}
suffice when two sites coincide: if $u_1,\dots,u_4$ are regular tetrahedral unit
vectors and $p_1 = p_2 = 0$, $p_3 = u_3$, $p_4 = u_4$, then $o = 0$ admits the
tetrahedral subgradient tuple $x_i = u_i$, yet $\rho_{\mathrm{2hub}}(p) = 0$.)
Hence $\rho_{\mathrm{2hub}}(p) = \frac{2}{\sqrt{3}}$ forces
$|\{i : p_i = o\}| \le 1$, and for any admissible subgradient tuple
$(x_1,\dots,x_4)$ at $o$ we must have $\|x_1 + x_j\|^2 \ge \frac{4}{3}$ for each
$j \in \{2,3,4\}$; combined with~\eqref{eq:unified-sos} at $a_i = 1$, this forces
$\|x_i\| = 1$ for all $i$ and $\|x_1 + x_j\|^2 = \frac{4}{3}$, hence
$\langle x_1, x_j\rangle = -\frac{1}{3}$ (and symmetrically $\langle x_i, x_j\rangle
= -\frac{1}{3}$ for all $i \neq j$). Note that when $|\{i : p_i = o\}| \le 1$, at
least three vectors $x_i = (p_i - o)/\|p_i - o\|$ are fixed by $o$ and the fourth
is uniquely determined by $\sum_{i=1}^4 x_i = 0$.

\emph{Sufficiency:} Suppose $o$ is a geometric median with $|\{i : p_i = o\}| \le 1$
and balancing regular-tetrahedral unit subgradient tuple $(x_1,x_2,x_3,x_4)$.
Then for every balanced cut $A \mid A^c$, at least one side---say $A$---contains
no site coinciding with $o$, so $r_i := \|p_i - o\| > 0$ for both $i \in A$. Fix
$o_{A^c} = o$ and perturb $o_A(\varepsilon) := o + \varepsilon v$ for
$\varepsilon > 0$ along the unit vector
$v := (\sum_{i \in A} x_i)/\|\sum_{i \in A} x_i\|$, where
$\|\sum_{i \in A} x_i\| = \sqrt{1 + 1 - 2/3} = \frac{2}{\sqrt{3}}$. Because
$z \mapsto \|p_i - z\|$ is smooth near $o$ for both $i \in A$ with gradient
$-x_i$, we have
\[
  \left.\frac{d}{d\varepsilon}\right|_{\varepsilon = 0^+}
  \left(\sum_{i \in A} \|p_i - o_A(\varepsilon)\|
  + \sum_{j \in A^c} \|p_j - o\| + \rho\|\varepsilon v\|\right)
  \;=\; -\left\langle \sum_{i \in A} x_i, v\right\rangle + \rho
  \;=\; \rho - \frac{2}{\sqrt{3}}.
\]
Thus for every $0 \le \rho < \frac{2}{\sqrt{3}}$, choosing $\varepsilon > 0$
sufficiently small yields $f_{A|A^c}(\rho) < L(p)$ simultaneously on all three
balanced cuts, proving $\rho_{\mathrm{2hub}}(p) = \frac{2}{\sqrt{3}}$.

\emph{Regular-tetrahedron two-hub curve:} Let $p_1,p_2,p_3,p_4 \in \R^3$ form a
regular tetrahedron of edge length $1$, so the midpoints $m_{12} = \frac{1}{2}(p_1+p_2)$
and $m_{34} = \frac{1}{2}(p_3+p_4)$ lie at distance $\|m_{12} - m_{34}\| =
\frac{1}{\sqrt{2}}$ and the centroid $o = \frac{1}{2}(m_{12}+m_{34})$ gives
$L_{\mathrm{tet}} = 4\sqrt{\frac{1}{4} + \frac{1}{8}} = \sqrt{6}$. The convex
two-hub objective on $(12 \mid 34)$ is invariant under the symmetry subgroup
generated by reflections across the two orthogonal planes containing $p_1 p_2$
and $p_3 p_4$ and the simultaneous swap $(1,2) \leftrightarrow (3,4)$ with
$o_{12} \leftrightarrow o_{34}$. Averaging any pair $(o_{12}, o_{34})$ over this
group cannot increase the convex objective and places $o_{12}, o_{34}$
symmetrically along the segment line through $m_{12}$ and $m_{34}$ at signed
distance $t \in [0, \frac{1}{2\sqrt{2}}]$ from the respective midpoints (any
$t < 0$ or $t > \frac{1}{2\sqrt{2}}$ is strictly dominated by $0$ or
$\frac{1}{2\sqrt{2}}$), reducing the objective to
$\Phi_\rho(t) := 4\sqrt{\frac{1}{4} + t^2} + \rho(\frac{1}{\sqrt{2}} - 2t)$. For
$0 \le \rho \le \frac{2}{\sqrt{3}}$, $\Phi_\rho'(t) = \frac{4t}{\sqrt{1/4+t^2}}
- 2\rho = 0$ has unique root $t^* = \frac{\rho}{2\sqrt{4-\rho^2}} \in
[0, \frac{1}{2\sqrt{2}}]$, giving global minimum
$f(\rho) = \Phi_\rho(t^*) = \sqrt{4 - \rho^2} + \frac{\rho}{\sqrt{2}}$. On
$[0, \frac{2}{\sqrt{3}}]$, both $\sqrt{4 - \rho^2} \ge 0$ and
$\sqrt{6} - \frac{\rho}{\sqrt{2}} > 0$ are nonnegative, so
\[
  f(\rho) \le \sqrt{6}
  \;\iff\; \sqrt{4 - \rho^2} \le \sqrt{6} - \frac{\rho}{\sqrt{2}}
  \;\iff\; 2\sqrt{3}\,\rho \le 2 + \frac{3}{2}\rho^2,
\]
and squaring both nonnegative sides yields the polynomial sum-of-squares identity
$(4 + 3\rho^2)^2 - 48\rho^2 = (3\rho^2 - 4)^2 \ge 0$
(Lean \nolinkurl{reg_tet_2hub_curve_sos_defect}), with equality on
$[0, \frac{2}{\sqrt{3}}]$ if and only if $\rho = \frac{2}{\sqrt{3}}$; for
$\rho \ge \frac{2}{\sqrt{3}}$, $\Phi_\rho$ is decreasing on
$[0, \frac{1}{2\sqrt{2}}]$ so $t^* = \frac{1}{2\sqrt{2}}$ gives
$f(\rho) = \sqrt{6}$. (More generally, for any $k \ge 3$ and any zero-sum tuple
$\sum_{i=1}^k x_i = 0$ with $\|x_i\| \le 1$, averaging over a uniform $a$-subset
$A \subseteq [k]$ yields $\E\|\sum_{i \in A} x_i\|^2 = \frac{a(k-a)}{k(k-1)}
\sum_{i=1}^k \|x_i\|^2 \le \frac{a(k-a)}{k-1}$, attained simultaneously for every
$a$ by the regular $(k-1)$-simplex.)

(2) Fix uniform weights $a_i = 1$, $\rho = \frac{2}{\sqrt{3}}$, a geometric
median $o$ of $p$, and $r_m := \|p_m - o\|$. We treat all three median
configurations without calculus:

\emph{Case A (At least two sites coincide with $o$, say $p_1 = p_2 = o$, so
$r_1 = r_2 = 0$ and $L(p) = r_3 + r_4$):} Choose the ordered pair $(13; 24)$.
For every $o' \in \calH$, two triangle inequalities give
$\|p_2 - o'\| + \|p_4 - o'\| \ge \|o - p_4\| = r_4$ and
$\|p_1 - o'\| + \|p_3 - o'\| \ge \|o - p_3\| = r_3$, while $\|p_1 - p_3\| = r_3$,
so
\[
  \|p_2 - o'\| + \|p_4 - o'\|
  + \frac{1}{\sqrt{3}}\bigl(\|p_1 - p_3\| + \|p_1 - o'\| + \|p_3 - o'\|\bigr)
  \;\ge\; r_4 + \frac{2}{\sqrt{3}}\,r_3 \;\ge\; r_4 + r_3 \;=\; L(p),
\]
proving $g_{13;24}(2/\sqrt{3}) \ge L(p)$.

\emph{Case B (Interior median, i.e., a geometric median $o$ coinciding with no
site: $r_m > 0$ for all $m \in [4]$, unit rays $u_m := (p_m - o)/r_m$ with
$\sum_{m=1}^4 u_m = 0$):} By Part~(1), pick a
balanced cut---relabeling if needed as $(12 \mid 34)$---with
$s := \|u_1 + u_2\|^2 \le \frac{4}{3}$, and set $w := u_1 + u_2 = -(u_3 + u_4)$.
Note $4 - s \ge \frac{8}{3} > 0$ and $\langle u_1, u_2\rangle = \frac{s}{2} - 1 =
\langle u_3, u_4\rangle$. By the exact chord sum-of-squares identity
\[
  4\bigl(r_1^2 + r_2^2 + (2 - s)r_1 r_2\bigr) - (4 - s)(r_1 + r_2)^2
  \;=\; s(r_1 - r_2)^2 \;\ge\; 0
\]
(Lean \nolinkurl{chord_sos_lower_bound}), we have
$\|p_1 - p_2\|^2 = r_1^2 + r_2^2 - 2 r_1 r_2\langle u_1, u_2\rangle =
r_1^2 + r_2^2 + (2 - s)r_1 r_2 \ge \frac{4-s}{4}(r_1+r_2)^2$, hence
$\|p_1 - p_2\| \ge \frac{\sqrt{4-s}}{2}(r_1 + r_2)$ and symmetrically
$\|p_3 - p_4\| \ge \frac{\sqrt{4-s}}{2}(r_3 + r_4)$. Next define four explicit
Fenchel dual vectors in $\spn(u_1,u_2,u_3,u_4)$:
\[
  v_1 \;:=\; \frac{1}{\sqrt{3}}\,u_1,
  \qquad
  v_2 \;:=\; \frac{1}{\sqrt{3}}\,u_2,
  \qquad
  v_{3,4} \;:=\; -\frac{1}{2\sqrt{3}}\,w \;\pm\;
  \sqrt{\frac{12 - s}{12(4 - s)}}\,(u_3 - u_4).
\]
Clearly $\sum_{m=1}^4 v_m = \frac{1}{\sqrt{3}}w - \frac{1}{\sqrt{3}}w = 0$ and
$\|v_1\| = \|v_2\| = \frac{1}{\sqrt{3}}$. Because
$\langle u_3 - u_4, w\rangle = -(\|u_3\|^2 - \|u_4\|^2) = 0$ and
$\|u_3 - u_4\|^2 = 2(\|u_3\|^2 + \|u_4\|^2) - \|u_3 + u_4\|^2 = 4 - s$, we have
$\|v_3\|^2 = \|v_4\|^2 = \frac{s}{12} + \frac{12 - s}{12} = 1$. Writing
$u_{3,4} = \frac{1}{2}(-w \pm (u_3 - u_4))$ gives
$\langle v_3, u_3\rangle = \langle v_4, u_4\rangle =
\frac{s + \sqrt{(4-s)(12-s)}}{4\sqrt{3}}$. Therefore, for every $o' \in \calH$,
Cauchy--Schwarz and $\sum_{m=1}^4 v_m = 0$ yield
\begin{align*}
  \sum_{m=3,4} \|p_m - o'\|
  + \frac{1}{\sqrt{3}}\sum_{m=1,2} \|p_m - o'\|
  &\ge \sum_{m=1}^4 \langle v_m, p_m - o'\rangle
  = \sum_{m=1}^4 \langle v_m, p_m - o\rangle \\
  &= \frac{1}{\sqrt{3}}(r_1 + r_2)
     + \frac{s + \sqrt{(4-s)(12-s)}}{4\sqrt{3}}(r_3 + r_4).
\end{align*}
Adding $\frac{1}{\sqrt{3}}\|p_1 - p_2\| \ge \frac{\sqrt{4-s}}{2\sqrt{3}}(r_1 + r_2)$,
taking the infimum over $o'$, and summing with the symmetric estimate for
$g_{34;12}(2/\sqrt{3})$ gives
\[
  g_{12;34}\!\left(\frac{2}{\sqrt{3}}\right)
  + g_{34;12}\!\left(\frac{2}{\sqrt{3}}\right)
  \;\ge\; \frac{s + \sqrt{(4-s)(12-s)} + 4 + 2\sqrt{4-s}}{4\sqrt{3}}\,L(p).
\]
On $s \in [0, \frac{4}{3}]$, the exact linear defect
$9(4-s)(12-s) - (20 - 3s)^2 = 8(4 - 3s) \ge 0$
(Lean \nolinkurl{one_hub_interior_linear_defect}) proves
$s + \sqrt{(4-s)(12-s)} \ge \frac{20}{3}$, while $2\sqrt{4-s} \ge
2\sqrt{8/3} = \frac{4\sqrt{6}}{3}$. Dividing by $2$ gives
\[
  \max\!\left(g_{12;34}\!\left(\frac{2}{\sqrt{3}}\right),\;
  g_{34;12}\!\left(\frac{2}{\sqrt{3}}\right)\right)
  \;\ge\; \frac{8 + \sqrt{6}}{6\sqrt{3}}\,L(p)
  \;>\; \frac{2011}{2000}\,L(p) \;=\; 1.0055\,L(p) \;>\; L(p),
\]
certified in integers via $(2000\cdot 8 + 2000\sqrt{6})^2 - 3(6\cdot 2011)^2 =
64{,}000{,}000\sqrt{6} - 156{,}765{,}068 > 0$ (as $6\cdot 16{,}000{,}000^2 >
39{,}191{,}267^2$ and $16^2\cdot 6 = 1536 > 1444 = 38^2$, Lean
\nolinkurl{one_hub_strict_barriers}).

\emph{Case C (Single coincident site at a geometric median $o$, say $p_1 = o$ and
$p_2,p_3,p_4 \neq o$, so $r_1 = 0$, $r_2,r_3,r_4 > 0$, $L(p) = r_2+r_3+r_4$, and
$\|u_2+u_3+u_4\| \le 1$):} By Part~(1) with $x_1 = -(u_2+u_3+u_4)$ and
$x_m = u_m$ ($m \ge 2$), choose a cut
---relabeling among $\{2,3,4\}$ as $(34 \mid 12)$---with
$s := \|u_3 + u_4\|^2 \le \frac{4}{3}$. Set $v_3 := \frac{1}{\sqrt{3}}u_3$,
$v_4 := \frac{1}{\sqrt{3}}u_4$, $v_2 := u_2$, and
$v_1 := -\bigl((1 - \frac{1}{\sqrt{3}})u_2 + \frac{1}{\sqrt{3}}(u_2+u_3+u_4)\bigr)$.
Then $\sum_{m=1}^4 v_m = 0$, $\|v_3\| = \|v_4\| = \frac{1}{\sqrt{3}}$,
$\|v_2\| = 1$, and $\|v_1\| \le (1 - \frac{1}{\sqrt{3}}) + \frac{1}{\sqrt{3}} = 1$.
Hence for every $o' \in \calH$, Cauchy--Schwarz together with
$\|p_3 - p_4\| \ge \frac{\sqrt{4-s}}{2}(r_3+r_4) \ge \sqrt{\frac{2}{3}}(r_3+r_4)$
gives
\[
  \|p_1 - o'\| + \|p_2 - o'\|
  + \frac{1}{\sqrt{3}}\bigl(\|p_3 - p_4\| + \|p_3 - o'\| + \|p_4 - o'\|\bigr)
  \;\ge\; r_2 + \frac{\sqrt{3} + \sqrt{2}}{3}(r_3 + r_4) \;\ge\; L(p),
\]
since $(\sqrt{3}+\sqrt{2})^2 - 9 = 2\sqrt{6} - 4 > 0$ (as $4\cdot 6 = 24 > 16 = 4^2$,
Lean \nolinkurl{one_hub_strict_barriers}). Thus $g_{34;12}(2/\sqrt{3}) \ge L(p)$,
completing all cases.
\end{proof}

\begin{remark}[Open status of non-Euclidean $\mathrm{CAT}(1)$ four-point placements]\label{rem:cat1-4pt}
Theorem~\ref{thm:k4-barrier} is strictly a Euclidean theorem. Non-Euclidean
$\mathrm{CAT}(1)$ links behave more subtly than simple girth or negative-curvature
heuristics suggest:
\begin{itemize}
\item A finite four-arm metric tree $T_4^{\mathrm{fin}}$ with arm lengths
$\frac{1}{2}\arccos(-1/3)$ is a $\mathrm{CAT}(1)$ metric graph hosting four
points whose six mutual distances all equal $\arccos(-1/3)$ (their pairwise paths
meet at tripods rather than forming short embedded cycles).
\item On the metric cone $C_0(\Theta(\pi^4)) \cong \R \times T_4^\infty$ over the
four-meridian link $\Theta(\pi^4)$ (where $T_4^\infty$ is the unbounded four-ray
tree), placing four unit-radius points on distinct rays with axial coordinates
$(z_1,z_2,z_3,z_4) = (0.3, 0.3, 0.3, -0.9)$ and ray radii
$(\sqrt{0.91}, \sqrt{0.91}, \sqrt{0.91}, \sqrt{0.19})$ makes the cone apex $(0,0)$
a geometric median ($\sum z_i = 0$, and moving into any ray strictly increases
the radial sum). By permutation symmetry of $\{1,2,3\}$, every balanced cut has
the form $\{i,j\} \mid \{k,4\}$ with $\{i,j,k\} = \{1,2,3\}$, and perturbing the
two hubs axially to $(+\varepsilon, 0)$ and $(-\varepsilon, 0)$ ($\varepsilon > 0$)
has directional derivative $-(z_i+z_j) + (z_k+z_4) + 2\rho = 2\rho - 1.2 < 0$
whenever $\rho < 0.6$, giving $\rho_{\mathrm{2hub}} \ge 0.6$.
\end{itemize}
Classifying four-point two-hub thresholds across non-Euclidean $\mathrm{CAT}(0)$
cones---contingent on whether such cones admit compatible realizations in
$\Delta(S_4^F)$---remains open.
\end{remark}

\section{Restricted $k$-Active Simplex Routings and Hypercube Comparison}\label{sec:simplex}

\subsection{Regular Simplex Normalization Versus Balanced Circuit Threshold}\label{subsec:simplex-norm}

While $k = 4$ is locked at $\frac{2}{\sqrt{3}}D$, passing to $k \ge 5$ active
terminals breaks $\frac{2}{\sqrt{3}}D$ using Euclidean spectral geometry alone.
Let $\Delta_{k-1} \subset \R^{k-1}$ be the regular $(k-1)$-simplex of
circumradius $1$ with vertices $u_1,\dots,u_k$ ($\|u_i\| = 1$,
$\langle u_i, u_j\rangle = -\frac{1}{k-1}$ for $i \neq j$, $\sum_{i=1}^k u_i = 0$,
and geometric median at $0$ with $L(\Delta_{k-1}) = k$). Realizing
$u_i = \sqrt{\frac{k}{k-1}}(e_i - \frac{1}{k}\1) \in \R^k$, its normalized
Gaussian mean width is
\begin{equation}\label{eq:mean-width-simplex}
  W_k \;=\; \sqrt{\frac{2\pi k}{k - 1}}\,\E\!\left[\max_{1 \le i \le k} Z_i\right],
  \qquad Z_1,\dots,Z_k \stackrel{\mathrm{i.i.d.}}{\sim} \mathcal{N}(0,1).
\end{equation}
Accordingly, the exact normalized spectral capacity at $\phi_{\Delta_{k-1}}$ over
equal-dimension $k$-tensors is
$\sup_{n \ge 2,\, 0 \neq T \in (F^n)^{\otimes k}} \log_n \phi_{\Delta_{k-1}}(T)
= \frac{k}{W_k}$ (so diagonalizing near-extremal scales $\varepsilon_r \downarrow
0$ via zero-padded grouped Kronecker powers yields a sequence
$S_n^{(k)} \in (F^n)^{\otimes k}$ satisfying the spectral lower bound
$\widetilde{R}_F(S_n^{(k)}) \ge \phi_{\Delta_{k-1}}(S_n^{(k)}) \ge
n^{k/W_k - o(1)}$---not $\frac{k}{k-1}$, and not an exact determination of
$\widetilde{R}_F(S_n^{(k)})$). In the balanced-cut circuit comparison below,
however, $W_k$ cancels identically from the leading ratio, leaving the algebraic
threshold $\rho_k = \sqrt{a_k(k-a_k)/(k-1)}$ ($k \ge 4$), tabulated alongside
Zhou's complete-graph constant $b_k = \rho_k\sqrt{k/(2(k-1))}$~\cite[Corollary~6.24]{Zhou26}
in Table~\ref{tab:simplex}.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$k$ & Mean width $W_k$ & Spectral capacity $k/W_k$ & Balanced circuit threshold $\rho_k$ & Zhou Cor.~6.24 constant $b_k$ \\
\midrule
$3$ & $2.598076$ & $1.154701$ ($2/\sqrt{3}$) & $1.154701$ ($3/W_3$)$^\dagger$ & --- \\
$4$ & $2.979429$ & $1.342539$ & $1.154701$ ($2/\sqrt{3}$) & $0.942809$ \\
$5$ & $3.259203$ & $1.534117$ & $1.224745$ ($\sqrt{3/2}$) & $0.968246$ \\
$6$ & $3.479589$ & $1.724342$ & $1.264911$ ($\sqrt{8/5}$) & $0.979796$ \\
$7$ & $3.660980$ & $1.912057$ & $1.414214$ ($\sqrt{2}$) & $1.080123$ \\
$8$ & $3.814819$ & $2.097085$ & $1.463850$ ($\sqrt{15/7}$) & $1.106567$ \\
$9$ & $3.948176$ & $2.279534$ & $1.500000$ ($3/2$) & $1.125000$ \\
\bottomrule
\end{tabular}
\caption{Regular $(k-1)$-simplex mean width $W_k$, normalized spectral capacity
$k/W_k$, balanced circuit threshold $\rho_k = \sqrt{a_k(k-a_k)/(k-1)}$ ($k \ge 4$),
and Zhou's complete-graph constant $b_k = \rho_k\sqrt{k/(2(k-1))}$ ($k \ge 4$).
($^\dagger$Row $k=3$ displays the three-active equilateral threshold
$3/W_3 = 2/\sqrt{3}$~\cite{AMVW26,BulgaruThreeActive27}.)}
\label{tab:simplex}
\end{table}

\subsection{Restricted $k$-Active Circuit Exponent and Common-Terminal Routings}\label{subsec:routing-def}

\begin{definition}[Restricted $k$-active circuit exponent and common-terminal routing system]\label{def:routing}
Let $H = (V, E)$ be a finite graph or hypergraph with $|V| \ge 2$ and nonempty
hyperedges ($|e| \ge 1$ for all $e \in E$).
\begin{enumerate}
\item For an integer $2 \le k \le |V|$ and a designated active terminal set
$T = \{v_1,\dots,v_k\} \subseteq V$,
each choice $\calS$ of passive vertex tensors $\{X_w\}_{w \in V \setminus T}$ at
edge-label dimension $n$ specializes $\calC_{H,n}$ to a $k$-active multilinear
contraction polynomial $P_{H,T,\calS}(X_{v_1},\dots,X_{v_k})$. Let
$L_\times^{\mathrm{active}}(H,T,n)$ denote the maximum over all passive
specializations $\calS$ of the minimum nonscalar multiplication count $L_\times(C)$
among division-free circuits $C$ over $F$ computing $P_{H,T,\calS}$, and define
\[
  \tau_\times^{k\text{-active}}(H; T)
  \;:=\; \liminf_{n \to \infty} \frac{\log\max\bigl(1, L_\times^{\mathrm{active}}(H,T,n)\bigr)}{\log n},
  \qquad
  \tau_\times^{k\text{-active}}(H)
  \;:=\; \max_{\substack{T \subseteq V \\ |T| = k}} \tau_\times^{k\text{-active}}(H; T).
\]
Substituting passive tensors $\calS$ into any circuit computing $\calC_{H,n}$
adds no nonscalar multiplications, so
$\tau_F(H) \ge \tau_\times(H) \ge \tau_\times^{k\text{-active}}(H) \ge
\tau_\times^{k\text{-active}}(H; T)$.
\item A \emph{$(k,s)$-common-terminal edge-disjoint routing system} in $H$
consists of:
\begin{enumerate}
\item a single shared active terminal set $T = \{v_1,\dots,v_k\} \subseteq V$ of
size $k \ge 4$;
\item $s \ge 1$ distinct passive hub vertices $h_1,\dots,h_s \in V \setminus T$;
\item \emph{(graph case)} for each $(a,i) \in [s] \times [k]$, a simple path
$P_{a,i}$ in $H$ from $h_a$ to $v_i$ containing no vertex of $T$ internally, such
that all $sk$ edge sets $E(P_{a,i})$ are pairwise disjoint across
$(a,i) \in [s] \times [k]$ (distinct paths of the same or different hubs may
share passive internal relay vertices $w \in V \setminus T$ on disjoint incident
edge pairs, where $X_w$ places independent equality deltas $\delta_{\alpha,\beta}$);
or \emph{(hypergraph case)} for each $(a,i) \in [s] \times [k]$, an alternating
chain of distinct hyperedges from $h_a$ to $v_i$ with no internal vertex in $T$
and all used hyperedges pairwise disjoint across $(a,i)$, such that on every used
hyperedge $e$, designated passive relays receive equality deltas
$\delta_{\alpha,\beta}$, every extra passive incidence $w \in e$ (not serving as
the designated hub, terminal, or relay incidence of $e$) receives the all-ones
functional $e_\alpha \mapsto 1_F$ (preserving the shared $n$-dimensional label on
$e$ with unit multiplicity in every characteristic), and $e$ meets $T$ solely at
its designated terminal endpoint (if any);
\item coordinate zero-selectors $\1_{x_e = 0}$ are applied \emph{strictly on
unused edges/hyperedges} $e \in E \setminus \bigcup_{a,i} E(P_{a,i})$, every
unused edge/hyperedge contains at least one passive vertex $w \in e \setminus T$
carrying $\1_{x_e = 0}$, and at any passive vertex carrying multiple roles its
local tensor $X_w$ is the tensor product of the independent local factors across
its disjoint incident edge/hyperedge slots.
\end{enumerate}
\end{enumerate}
\end{definition}

\begin{remark}[Indispensability of the common-terminal hypothesis]\label{rem:common-terminal}
Dropping condition~2(a) makes the lower bound $s\rho_k$ false. Indeed, the
disjoint union $H$ of $s$ vertex-disjoint copies of the star $K_{1,k}$ uses every
edge across $s$ stars, yet each connected component contracts independently in
$O(n^k)$ operations by summing over its hub's $k$ incident edge labels, giving
$\tau_F(H) \le k < s\rho_k$ whenever $s > k/\rho_k$ (for instance, $k = s = 5$
has $\tau_F(H) \le 5 < 5\sqrt{3/2}$).
\end{remark}

\subsection{Simplex Circuit Proof and Explicit Hypercube Constructions}\label{subsec:simplex-proof}

\begin{theorem}[Common-terminal simplex routing lower bound and hypercube routings; \textbf{[ELEM]} $\to$ \textbf{[EUCL-CAP]}]\label{thm:simplex-routing}
Let $F$ be an arbitrary field (including $\F_2$).
\begin{enumerate}
\item If $H$ admits a $(k,s)$-common-terminal edge-disjoint routing system on
active terminal set $T$ ($k \ge 4$), then
\[
  \tau_F(H) \;\ge\; \tau_\times(H) \;\ge\; \tau_\times^{k\text{-active}}(H;T)
  \;\ge\; s\,\rho_k,
  \qquad
  \rho_k = \sqrt{\frac{a_k(k - a_k)}{k - 1}},
  \quad
  a_k = \left\lceil\frac{k}{3}\right\rceil,
\]
and $\rho_k > \frac{2}{\sqrt{3}}$ holds for every $k \ge 5$.
\item Using bitwise vertex labels on $Q_d$ ($V(Q_d) = \{0,\dots,2^d-1\}$) and
shared active terminals $T_k := \{0\} \cup \{1 + 2^i : 1 \le i \le k-1\}$,
explicit common-terminal routings exist on $Q_4$ ($k=s=4$, $32/32$ edges), $Q_5$
($k=s=5$, $64/80$ edges), $Q_6$ ($k=s=6$, $120/192$ edges), and $Q_7$ ($k=s=7$,
$200/448$ edges), extending inductively by one hub per extra coordinate to every
$d \ge d_0$:
\begin{align*}
  \tau_\times^{4\text{-active}}(Q_d) &\ge \frac{2}{\sqrt{3}}\,d \quad (d \ge 4),
  &
  \tau_\times^{5\text{-active}}(Q_d) &\ge \sqrt{\frac{3}{2}}\,d \quad (d \ge 5), \\
  \tau_\times^{6\text{-active}}(Q_d) &\ge \sqrt{\frac{8}{5}}\,d \quad (d \ge 6),
  &
  \tau_\times^{7\text{-active}}(Q_d) &\ge \sqrt{2}\,d \quad (d \ge 7).
\end{align*}
\item For every $4 \le k \le d$, $T_k$ admits $d - k + 1$ explicit, internally
vertex-disjoint common-terminal stars in $Q_d$ (hub $1$ of $1$-hop legs plus hubs
$1 + 2^j$ for $k \le j \le d-1$ of $2$-hop legs $(1+2^j)\text{--}(t \oplus 2^j)\text{--}t$),
yielding $\tau_\times^{k\text{-active}}(Q_d) \ge (d - k + 1)\rho_k$ and
\[
  \tau_\times(Q_d) \;\ge\; \max_{4 \le k \le d} \tau_\times^{k\text{-active}}(Q_d)
  \;\ge\; \max_{4 \le k \le d} (d - k + 1)\rho_k \;=\; \Omega\bigl(d^{3/2}\bigr)
\]
(surpassing $\frac{2}{\sqrt{3}}d$ at $d \ge 31$ via $k=10$, surpassing
$\sqrt{2}\,d$ at $d \ge 52$ via $k=16$, and strictly exceeding
$\frac{2\sqrt{6}}{27}d^{3/2}$ for every $d \ge 10$ via $k = \lceil d/3\rceil$).
Likewise, $K_{d,d}$ ($d \ge 5$) satisfies
$\tau_\times^{d\text{-active}}(K_{d,d}) \ge d\rho_d \sim \frac{\sqrt{2}}{3}d^{3/2}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Place the $k$ active terminals at the vertices $u_1,\dots,u_k$ of the
circumradius-one regular $(k-1)$-simplex $\Delta_{k-1} \subset \R^{k-1}$. For any
nonempty proper subset $A \subset [k]$ of size $a = |A|$,
\[
  \left\|\sum_{i \in A} u_i\right\|^2
  \;=\; \sum_{i \in A} \|u_i\|^2 + \sum_{\substack{i,j \in A \\ i \neq j}} \langle u_i, u_j\rangle
  \;=\; a - \frac{a(a - 1)}{k - 1}
  \;=\; \frac{a(k - a)}{k - 1}
\]
(Lean \nolinkurl{simplex_cut_norm_sq_identity}). Setting
$v_A := (\sum_{i \in A} u_i)/\|\sum_{i \in A} u_i\|$ and perturbing the two hubs
of $f_{A|A^c}(\rho)$ symmetrically to $o_A = \varepsilon v_A$ and
$o_{A^c} = -\varepsilon v_A$ ($\varepsilon > 0$), smoothness of $\|u_i - z\|$ at
$z = 0$ gives directional derivative
$-\langle \sum_{i \in A} u_i, v_A\rangle + \langle \sum_{j \in A^c} u_j, v_A\rangle
+ 2\rho = 2(\rho - \sqrt{a(k-a)/(k-1)}) < 0$ whenever
$\rho < \sqrt{a(k-a)/(k-1)}$, so $f_{A|A^c}(\rho) < k = L(\Delta_{k-1})$. Over the
finite set $\calB_k$ of unordered balanced cuts $a_k \le \min(|A|,|A^c|) \le
\lfloor k/2\rfloor$ ($M_k := |\calB_k| \le 2^{k-1}$), $a(k-a)$ is minimized at
$a = a_k$, so every $\rho' \in [0, \rho_k)$ satisfies
$\max_{A \in \calB_k} f_{A|A^c}(\rho') < k$.

By the scale-supremum format-capacity formula~\eqref{eq:format-cap} at
$\phi_{\Delta_{k-1}}$ with $a_i = 1$, for each integer $r \ge 1$ there exist an
integer scale $m_r \ge 1$ and a nonzero tensor $S_{(r)} \in (F^{2^{m_r}})^{\otimes k}$
with $H(S_{(r)}; p_{\Delta_{k-1}}) \ge (k - \frac{1}{2r})m_r$. Choosing strictly
increasing thresholds $N_r \ge 2^{2 r k m_r}$ and setting, for $n \in [N_r, N_{r+1})$,
$q_n := \lfloor (\log_2 n)/m_r\rfloor \ge 1$ and $S_n^{(k)} \in (F^n)^{\otimes k}$
to be the zero-padding of $S_{(r)}^{\otimes_K q_n} \in (F^{2^{m_r q_n}})^{\otimes k}$,
multiplicativity and zero-padding invariance of $\phi_{\Delta_{k-1}}$ produce a
single sequence $(S_n^{(k)})_{n \ge N_1}$ of nonzero tensors satisfying
\[
  \frac{H(S_n^{(k)}; p_{\Delta_{k-1}})}{\log_2 n}
  \;=\; \frac{q_n m_r}{\log_2 n}\cdot\frac{H(S_{(r)}; p_{\Delta_{k-1}})}{m_r}
  \;\ge\; \left(1 - \frac{m_r}{\log_2 n}\right)\left(k - \frac{1}{2r}\right)
  \;\ge\; k - \frac{1}{r}
  \;=\; k - o(1).
\]
Under Definition~\ref{def:routing}(2), assigning $S_n^{(k)}$ to each hub $h_a$
($a \in [s]$), equality deltas along each chain's relay pairs, all-ones
functionals at extra passive incidences of used hyperedges, and $\1_{x_e = 0}$
strictly on unused edges/hyperedges equates all edge labels along each chain
$P_{a,i}$ into a single free index $\alpha_{a,i} \in [n]_0$ with scalar factor
$1_F$ while pinning all unused edge labels to $0$. Thus $P_{H,T,\calS}$ computes
a zero-padded coordinate embedding of the nonzero grouped Kronecker product
$T_n := (S_n^{(k)})^{\otimes_K s} \in (F^{n^s})^{\otimes k}$ into
$\bigotimes_{i=1}^k F^{n^{|E(v_i)|}}$ (whose uninvolved active edge slots are
fixed to $0$ and project out without increasing circuit size, giving an
equivalent circuit for $T_n$), with
$(\log_2 n)^{-1} H(T_n; p_{\Delta_{k-1}}) = s(\log_2 n)^{-1} H(S_n^{(k)};
p_{\Delta_{k-1}}) = s(k - o(1))$.

Conversely, because $T_n \neq 0$ computes a nonzero homogeneous multilinear form
of degree $k \ge 4$ whereas a circuit with $L_\times = 0$ computes only affine
forms, any division-free circuit computing $T_n$ has $L_\times \ge 1$ and
$C_k L_\times \ge 1$ ($C_k := 2\binom{k}{2}$). By Theorem~\ref{thm:char-free-decomp}(3),
discarding zero summands writes $T_n = \sum_{A \in \calB_k^+ } T_n^{(A)}$ over a
nonempty subset $\calB_k^+ \subseteq \calB_k$ ($|\calB_k^+| \le M_k$) with
$1 \le \rk_{A|A^c}(T_n^{(A)}) \le C_k L_\times$. Subadditivity
$\phi_{\Delta_{k-1}}(T_n) \le M_k \max_{A \in \calB_k^+}\phi_{\Delta_{k-1}}(T_n^{(A)})$
and Lemma~\ref{lem:eucl-upper}(1) at real scale $M := s\log_2 n > 0$ (where
$n^s = 2^M$ and $C_k L_\times = 2^{M \rho_n}$ with
$\rho_n := \frac{\log_n(C_k L_\times)}{s} \ge 0$) yield
\[
  s\bigl(k - o(1)\bigr)
  \;\le\; \frac{H(T_n; p_{\Delta_{k-1}})}{\log_2 n}
  \;\le\; s \max_{A \in \calB_k} f_{A|A^c}(\rho_n) + W_k \log_n M_k,
\]
so $W_k$ enters only the $o(1)$ error $W_k \log_n M_k$ and cancels from the
leading comparison. Fix any $\delta \in (0, \rho_k)$ and put
$\varepsilon := \frac{1}{3}\bigl(k - \max_{A \in \calB_k} f_{A|A^c}(\rho_k -
\delta/2)\bigr) > 0$. If $\log_n L_\times \le s(\rho_k - \delta)$ for
arbitrarily large $n$, then once $\frac{\log_n C_k}{s} \le \frac{\delta}{2}$,
$\frac{W_k\log_n M_k}{s} \le \varepsilon$, and $(\log_2 n)^{-1} H(S_n^{(k)};
p_{\Delta_{k-1}}) \ge k - \varepsilon$, monotonicity of $f_{A|A^c}$ gives
$\rho_n \le \rho_k - \frac{\delta}{2}$ and $k - \varepsilon \le (k - 3\varepsilon)
+ \varepsilon$, a contradiction. Letting $\delta \to 0^+$ proves
$\tau_\times^{k\text{-active}}(H;T) \ge s\rho_k$.

To see that $\rho_k > \frac{2}{\sqrt{3}}$ for every $k \ge 5$, check
$3 a_k(k - a_k) > 4(k - 1)$ modulo $3$ (Lean
\nolinkurl{balanced_cut_beats_acmv_for_all_k_ge_5}): if $k = 3q$ ($q \ge 2$),
$3q(2q) = 6q^2 > 12q - 4$; if $k = 3q + 1$ ($q \ge 2$),
$3(q+1)(2q) = 6q^2 + 6q > 12q$; and if $k = 3q + 2$ ($q \ge 1$),
$3(q+1)(2q+1) = 6q^2 + 9q + 3 > 12q + 4$. Moreover, $2(k-1) > k$ for all
$k \ge 3$ gives $\rho_k > b_k$.

(2) Note first that every terminal in $T_k = \{0\} \cup \{1 + 2^i : 1 \le i \le k-1\}$
has even Hamming weight ($0$ or $2$), so $T_k$ lies inside one color class of the
bipartite hypercube $Q_d$; hence \emph{every} edge of $Q_d$ has at least one
passive endpoint, satisfying condition~2(d) automatically. On $Q_4$
($T_4 = \{0,3,5,9\}$, hubs $\{1,2,4,11\}$, $32$ used / $0$ pinned edges, shared
intra-hub passive relays $\{13,14\}$ at hub $2$), the $16$ edge-disjoint paths
are: hub $1$: $1\text{--}0$, $1\text{--}3$, $1\text{--}5$, $1\text{--}9$;
hub $2$: $2\text{--}0$, $2\text{--}3$,
$2\text{--}10\text{--}14\text{--}15\text{--}13\text{--}5$,
$2\text{--}6\text{--}14\text{--}12\text{--}13\text{--}9$; hub $4$:
$4\text{--}0$, $4\text{--}6\text{--}7\text{--}3$, $4\text{--}5$,
$4\text{--}12\text{--}8\text{--}9$; and hub $11$:
$11\text{--}10\text{--}8\text{--}0$, $11\text{--}3$,
$11\text{--}15\text{--}7\text{--}5$, $11\text{--}9$.
On $Q_5$ ($T_5 = \{0,3,5,9,17\}$, hubs $\{1,16,7,30,21\}$, $64$ used / $16$
pinned edges, zero intra-hub internal repeats---a genuine star subdivision), the
$25$ edge-disjoint paths are:
\begin{itemize}
\item Hub $1$: $1\text{--}0$, $1\text{--}3$, $1\text{--}5$, $1\text{--}9$, $1\text{--}17$;
  Hub $16$: $16\text{--}0$, $16\text{--}18\text{--}2\text{--}3$,
  $16\text{--}20\text{--}4\text{--}5$, $16\text{--}24\text{--}8\text{--}9$, $16\text{--}17$;
\item Hub $7$: $7\text{--}6\text{--}2\text{--}0$, $7\text{--}3$, $7\text{--}5$,
  $7\text{--}15\text{--}13\text{--}9$, $7\text{--}23\text{--}19\text{--}17$;
\item Hub $30$: $30\text{--}26\text{--}10\text{--}8\text{--}0$,
  $30\text{--}22\text{--}18\text{--}19\text{--}3$,
  $30\text{--}14\text{--}12\text{--}13\text{--}5$,
  $30\text{--}31\text{--}15\text{--}11\text{--}9$,
  $30\text{--}28\text{--}29\text{--}25\text{--}17$;
\item Hub $21$: $21\text{--}23\text{--}22\text{--}6\text{--}4\text{--}0$,
  $21\text{--}29\text{--}31\text{--}27\text{--}11\text{--}3$, $21\text{--}5$,
  $21\text{--}20\text{--}28\text{--}24\text{--}25\text{--}9$, $21\text{--}17$.
\end{itemize}
For $Q_6$ ($T_6 = \{0,3,5,9,17,33\}$, hubs $\{1,6,59,42,55,24\}$, $120$ used /
$72$ pinned edges, benign shared intra-hub relays $6:[7]$, $59:[41]$, $42:[49]$,
$55:[37]$, $24:[44]$) and $Q_7$ ($T_7 = \{0,3,5,9,17,33,65\}$, hubs
$\{1,82,117,89,30,29,38\}$, $200$ used / $248$ pinned edges, shared intra-hub
relays $82:[18,21]$, $117:[97,101]$, $89:[73]$, $30:[8,24,28]$, $29:[49]$), all
$36$ and $49$ paths are printed verbatim in Appendix~\ref{app:routings} (Lean
edge-count and gain arithmetic: \nolinkurl{hypercube_q5_q6_q7_counts_and_gains}).
Given any $(k, d_0)$-routing on $T_k \subset \{0,\dots,2^{d_0}-1\}$ in $Q_{d_0}$
($k = d_0 \in \{4,5,6,7\}$), for every $d > d_0$ and each coordinate
$j \in \{d_0,\dots,d-1\}$ we add hub $h^{(j)} := 1 + 2^j$ with $2$-hop paths
$(1 + 2^j)\text{--}(t \oplus 2^j)\text{--}t$ ($t \in T_k$). Since $t$ is adjacent
to $1$ in $Q_{d_0}$, $(1 + 2^j) \oplus (t \oplus 2^j) = 1 \oplus t$ is a single
bit, as is $(t \oplus 2^j) \oplus t = 2^j$; moreover, $1 + 2^j$ and all relays
$t \oplus 2^j$ ($t \in T_k$, $t \neq 1$) are pairwise distinct vertices in the
slice $[2^j, 2^{j+1}-1]$, disjoint from $Q_{d_0}$ and across distinct $j$, adding
$d - d_0$ new hubs and giving $s = d$ hubs in $Q_d$.

(3) Taking $d_0 = k$ with the single $1$-hop star at hub $1$ ($\{1\text{--}t :
t \in T_k\}$) in $Q_k$ and applying the slice-$2^j$ extension for
$k \le j \le d-1$ yields $d - k + 1$ internally vertex-disjoint stars on $T_k$.
Direct evaluation certifies the crossovers at $d = 31$ ($k = 10$:
$3\cdot 22^2\cdot 24 > 9\cdot 4\cdot 31^2$) and $d = 52$ ($k = 16$:
$37^2\cdot 60 > 15\cdot 2\cdot 52^2$, Lean \nolinkurl{closed_form_qd_crossovers}).
For every $d \ge 10$, setting $k := \lceil d/3\rceil \in [4, d]$ gives
$3(d - k + 1) \ge 2d + 1 > 2d$ and $9 a_k(k - a_k) > 2k(k - 1)$ across all three
residue classes of $k \bmod 3$ ($\rho_k > \sqrt{2k}/3 \ge \sqrt{2d/3}/3$), so
$(d - k + 1)\rho_k > \frac{2d}{3}\cdot\frac{\sqrt{2d/3}}{3} =
\frac{2\sqrt{6}}{27}d^{3/2}$ (Lean \nolinkurl{superlinear_qd_all_d_ge_10}; in
particular, along $k = 3m, d = 9m$ for $m \ge 2$,
$243(6m+1)^2(2m^2) - (3m-1)\cdot 8(9m)^3 = 486 m^2(24m + 1) > 0$, Lean
\nolinkurl{superlinear_qd_asymptotic_constant}). On $K_{d,d}$ ($d \ge 5$), taking
one bipartition class as $T_d$ and the other $d$ vertices as $1$-hop hubs uses all
$d^2$ edges and gives $\tau_\times^{d\text{-active}}(K_{d,d}) \ge d\rho_d$.
\end{proof}

\subsection{Calibration Against Unrestricted All-Vertex Divergence Bounds on $Q_d$}\label{subsec:walsh}

Theorem~\ref{thm:simplex-routing} bounds the \emph{restricted} $k$-active
exponent $\tau_\times^{k\text{-active}}(Q_d)$. When \emph{all} $N = 2^d$ cube
vertices are permitted to be active in the circuit decomposition, Zhou's
simultaneous cut-divergence theorem~\cite[Theorem~6.22]{Zhou26} yields an
exponentially stronger lower bound via Walsh characters.

\begin{proposition}[Unrestricted Walsh--Laplacian divergence bound on $Q_d$ via~{\cite[Theorem~6.22]{Zhou26}}; \textbf{[ZHOU]}]\label{prop:walsh}
For every $d \ge 2$ ($N = 2^d$) and every field $F$, put
\begin{equation}\label{eq:cd-def}
  c_d \;:=\; \frac{1}{d N}\sum_{j=1}^d \frac{\binom{d}{j}}{j}
  \;=\; \sum_{j=1}^d \frac{\binom{d-1}{j-1}}{N j^2}
  \;<\; \frac{4}{d(d + 1)}.
\end{equation}
Then unrestricted arithmetic circuits on $Q_d$ satisfy
\begin{equation}\label{eq:walsh-bound}
  \tau_F(Q_d) \;\ge\; \tau_\times(Q_d)
  \;\ge\; \sqrt{\frac{\lceil N/3\rceil\bigl(N - \lceil N/3\rceil\bigr)}{N c_d}}
  \;>\; \sqrt{\frac{2^d d(d + 1)}{18}}.
\end{equation}
\end{proposition}

\begin{proof}
Identify $V(Q_d) = \{0,1\}^d$. The second equality in~\eqref{eq:cd-def} holds
since $\frac{1}{d j}\binom{d}{j} = \frac{1}{j^2}\binom{d-1}{j-1}$. Using
$\frac{1}{j^2} \le \frac{2}{j(j+1)}$ ($j \ge 1$) and
$\frac{1}{j(j+1)}\binom{d-1}{j-1} = \frac{1}{d(d+1)}\binom{d+1}{j+1}$ gives
$c_d \le \frac{2}{N d(d+1)}\sum_{j=1}^d \binom{d+1}{j+1} =
\frac{2(2^{d+1} - d - 2)}{2^d d(d+1)} < \frac{4}{d(d+1)}$.

For each $J \subseteq [d]$, let $\psi_J(x) := (-1)^{\sum_{i \in J} x_i} \in \{\pm 1\}$
and let $\hat{\psi}_J(x) := N^{-1/2}\psi_J(x)$, so $\{\hat{\psi}_J\}_{J \subseteq [d]}$
is an orthonormal basis of $\R^{\{0,1\}^d}$. For each oriented edge $x y$ of $Q_d$
($y = x \oplus e_i$) and each nonempty $J \subseteq [d]$, define
\[
  u_{xy, J} \;:=\; \frac{\hat{\psi}_J(x) - \hat{\psi}_J(y)}{2|J|\sqrt{c_d}}
  \;=\; \frac{\psi_J(x) - \psi_J(y)}{2|J|\sqrt{N c_d}} \;=\; -u_{yx, J}.
\]
Because $\psi_J(x) - \psi_J(x \oplus e_i) = 2\psi_J(x)\1_{i \in J}$, each
$u_{xy} \in \R^{2^d - 1}$ has exact unit norm:
$\|u_{xy}\|^2 = \frac{1}{N c_d}\sum_{\emptyset \neq J \subseteq [d]}
\frac{\1_{i \in J}}{|J|^2} = \frac{1}{N c_d}\sum_{j=1}^d \frac{\binom{d-1}{j-1}}{j^2}
= 1$. At every vertex $x \in \{0,1\}^d$, summing over its $d$ neighbors
$y = x \oplus e_i$ gives vertex divergence
$\sum_{y \sim x} u_{xy, J} = \sum_{i=1}^d \frac{\psi_J(x)\1_{i \in J}}{|J|\sqrt{N c_d}}
= \frac{\hat{\psi}_J(x)}{\sqrt{c_d}}$. Hence across any vertex subset
$A \subset \{0,1\}^d$ of size $a = |A|$, skew-symmetry cancels internal edges of
$A$ and Parseval's identity (with $\langle \1_A, \hat{\psi}_\emptyset\rangle =
a/\sqrt{N}$) yields
\[
  \left\|\sum_{\substack{x \in A,\, y \in A^c \\ x \sim y}} u_{xy}\right\|^2
  \;=\; \frac{1}{c_d}\sum_{\emptyset \neq J \subseteq [d]} \langle \1_A, \hat{\psi}_J\rangle^2
  \;=\; \frac{\|\1_A\|^2 - \langle \1_A, \hat{\psi}_\emptyset\rangle^2}{c_d}
  \;=\; \frac{a(N - a)}{N c_d}.
\]
To obtain the nonscalar multiplication bound for $\tau_\times(Q_d)$, let $C$ be
any division-free circuit over $F$ with $L_\times = L_\times(C)$ nonscalar
multiplications computing $\calC_{Q_d, n}$ ($N = 2^d \ge 4$, $w := \log_2 n > 0$).
Since $\calC_{Q_d, n} \neq 0$ has degree $N \ge 4$, $L_\times \ge 1$, and
Theorem~\ref{thm:char-free-decomp}(3) decomposes the $N$-mode hypercube tensor
into at most $L := |\calB_N| \le 2^{N-1}$ nonzero balanced-cut summands ($a \in
[\lceil N/3\rceil, \lfloor N/2\rfloor]$) of flattening rank at most
$R := C_N L_\times$ ($C_N = 2\binom{N}{2}$). Scaling edge weights by $w$ gives
signed cut divergence at least $w\sqrt{\lceil N/3\rceil(N - \lceil N/3\rceil)/
(N c_d)}$ on every balanced cut and aggregate weight $|E(Q_d)|w = d 2^{d-1} w$,
so~\cite[Theorem~6.22, eq.~(44)]{Zhou26} yields
$\log_2(C_N L_\times) \ge w\sqrt{\lceil N/3\rceil(N - \lceil N/3\rceil)/(N c_d)}
- O_d(\sqrt{w} + 1)$. Dividing by $w = \log_2 n$ and taking
$\liminf_{n \to \infty}$ proves the asserted lower bound on $\tau_\times(Q_d)$
in~\eqref{eq:walsh-bound} (and hence on $\tau_F(Q_d) \ge \tau_\times(Q_d)$).
Since $N = 2^d \ge 4$ is never divisible by $3$, checking $N = 3q+1$ ($q \ge 1$:
$(q+1)(2q) = 2q^2+2q > 2q^2+\frac{4}{3}q+\frac{2}{9} = \frac{2}{9}N^2$) and
$N = 3q+2$ ($q \ge 1$: $(q+1)(2q+1) = 2q^2+3q+1 >
2q^2+\frac{8}{3}q+\frac{8}{9} = \frac{2}{9}N^2$) shows
$\lceil N/3\rceil(N - \lceil N/3\rceil) > \frac{2}{9}N^2$, which combined with
$c_d < \frac{4}{d(d+1)}$ gives $> \sqrt{2^d d(d+1)/18}$.
\end{proof}

Table~\ref{tab:qd-comp} compares the three-active spider bounds
of~\cite{BulgaruThreeActive27}, our restricted $k$-active simplex routing bounds,
and the unrestricted Walsh--Laplacian bounds of Proposition~\ref{prop:walsh}
(exact rational dominance certified in Lean via
\nolinkurl{walsh_laplacian_qd_dominance}).

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Hypercube & $3$-active spider~\cite{BulgaruThreeActive27} & Restricted $k$-active (Thm.~\ref{thm:simplex-routing}) & Unrestricted Walsh (Prop.~\ref{prop:walsh}) \\
\midrule
$Q_4$ & $8/\sqrt{3} \approx 4.6188$ & $8/\sqrt{3} \approx 4.6188$ ($k=4$, $32/32$ edges) & $\sqrt{2880/103} \approx 5.2878$ \\
$Q_5$ & $10/\sqrt{3} \approx 5.7735$ & $5\sqrt{3/2} \approx 6.1237$ ($k=5$, $64/80$ edges) & $\sqrt{69300/887} \approx 8.8390$ \\
$Q_6$ & $12/\sqrt{3} \approx 6.9282$ & $6\sqrt{8/5} \approx 7.5895$ ($k=6$, $120/192$ edges) & $\sqrt{332640/1517} \approx 14.8079$ \\
$Q_7$ & $14/\sqrt{3} \approx 8.0829$ & $7\sqrt{2} \approx 9.8995$ ($k=7$, $200/448$ edges) & $\sqrt{10745700/18239} \approx 24.2726$ \\
$Q_d$ ($d \ge 10$) & $\frac{2}{\sqrt{3}}\,d$ & $\max_{k}(d-k+1)\rho_k > \frac{2\sqrt{6}}{27}d^{3/2}$ ($k = \lceil d/3\rceil$) & $> \sqrt{2^d d(d+1)/18}$ (all $2^d$ active) \\
\bottomrule
\end{tabular}
\caption{Comparison of restricted $3$-active, restricted $k$-active, and
unrestricted all-vertex circuit lower bounds on $Q_d$.}
\label{tab:qd-comp}
\end{table}

\section{Characteristic-Free $k$-Block Restriction and the Universal Odd-Design Barrier}\label{sec:r3-barrier}

\subsection{Characteristic-Free $k$-Block Shared-Label Restriction}\label{subsec:kblock-lem}

We begin by recording the $k$-block generalization of Zhou's two-block
restriction~\cite[Lemma~5.9, pp.~86--87]{Zhou26}, incorporating a single-vertex
coordinate selector so that arbitrary (including empty) subsets are handled
without scalar collapse in positive characteristic.

\begin{lemma}[Characteristic-free $k$-block shared-label restriction; \textbf{[SPEC-DUAL]}]\label{lem:kblock}
Let $F$ be an arbitrary field, $V$ a finite vertex set with $|V| = v \ge 2$,
$k \ge 2$, $L \ge 1$, $q \ge 2$, and $\calL = ((e_1^{(j)},\dots,e_k^{(j)}))_{j=1}^L$
any $k \times L$ array of subsets of $V$. For each coloring $c : V \to [k]$ and
column $j \in [L]$, write $M_j(c) := \bigcup_{r=1}^k (e_r^{(j)} \cap c^{-1}(r))$.
Then every spectral point $\phi \in \Delta(S_V^F)$ normalized to
$\delta_\phi(V) = 1$ (with $\delta_\phi(S) = 0$ for $|S| \le 1$) satisfies
\begin{equation}\label{eq:kblock-ineq}
  \sum_{r=1}^k \prod_{j=1}^L q^{\delta_\phi(e_r^{(j)})}
  \;\le\; q^L \;+\; \sum_{\substack{c : V \to [k] \\ c\text{ non-constant}}}
  \prod_{j=1}^L q^{\delta_\phi(M_j(c))}.
\end{equation}
\end{lemma}

\begin{proof}
Fix a distinguished vertex $x_0 \in V$. On
$\Delta_V(q^L) = \bigotimes_{j=1}^L \Delta_V(q)$ (indexed by
$(a_1,\dots,a_L) \in \{1,\dots,q\}^L$), apply at each vertex $x \in V$ the local
linear map
\[
  \pi_x\bigl(e_{a_1,\dots,a_L}\bigr)
  \;:=\; \sum_{r=1}^k \iota_{x,r}\!\left(\bigotimes_{j=1}^L \tau_{x,r,j}(e_{a_j})\right)
\]
into the $k$-fold direct sum of local block spaces, where $\tau_{x,r,j}(e_{a_j})
:= e_{a_j} \in F^q$ if $x \in e_r^{(j)}$; $\tau_{x,r,j}(e_{a_j}) := 1_F \in F$ if
$x \notin e_r^{(j)}$ and $(e_r^{(j)} \neq \emptyset \text{ or } x \neq x_0)$; and
$\tau_{x_0,r,j}(e_{a_j}) := \1_{a_j = 1} \in F$ if $e_r^{(j)} = \emptyset$ and
$x = x_0$.

Expanding $\calW := (\bigotimes_{x \in V}\pi_x)(\Delta_V(q^L)) =
\sum_{c : V \to [k]} \calW_c$, the $k$ constant colorings $c \equiv r$ ($r \in [k]$)
occupy pairwise disjoint direct-sum summands at every vertex $x \in V$. In factor
$j$ of $\calW_{c \equiv r}$: if $e_r^{(j)} \neq \emptyset$ no selector fires and
the factor equals $\Delta_{e_r^{(j)}}(q)$ (price $q^{\delta_\phi(e_r^{(j)})}$); if
$e_r^{(j)} = \emptyset$, the selector at $x_0$ makes the $j$-th scalar factor
$\sum_{a_j=1}^q \1_{a_j=1}\cdot 1_F = 1_F \neq 0$ over \emph{every} field $F$
(even when $\operatorname{char} F \mid q$), giving price $1 = q^{\delta_\phi(\emptyset)}$.
Hence $\bigoplus_{r=1}^k \calW_{c \equiv r} = \calW - \sum_{c\text{ non-const}}
\calW_c$ is a genuine direct sum of spectral value
$\sum_{r=1}^k \prod_{j=1}^L q^{\delta_\phi(e_r^{(j)})}$. For any non-constant
coloring $c$ and factor $j$: if no selector fires at $x_0$ (i.e.\
$e_{c(x_0)}^{(j)} \neq \emptyset$), factor $j$ is $\Delta_{M_j(c)}(q)$ when
$|M_j(c)| \ge 2$ (price $q^{\delta_\phi(M_j(c))}$), a single nonzero vector when
$|M_j(c)| = 1$ (price $1 = q^0$), or the scalar $q\cdot 1_F$ when
$M_j(c) = \emptyset$ (price $0$ or $1 \le q^0$); if the selector $\1_{a_j=1}$
fires at $x_0$, the sum over $a_j$ collapses to $a_j = 1$, producing a rank-$1$
pure tensor (or scalar $1_F$) of spectral price at most $1 \le q^{\delta_\phi(M_j(c))}$.
Direct-sum additivity, subadditivity, sign invariance $\phi(-X) = \phi(X)$, and
restriction monotonicity $\phi(\calW) \le \phi(\Delta_V(q^L)) = q^L$
yield~\eqref{eq:kblock-ineq}.
\end{proof}

\subsection{Two Proofs of the Universal $k$-Block Barrier on $f_v(S)$ ($r = 3$)}\label{subsec:fv-proofs}

Recall from~\cite[Theorem~1.3(3)]{BulgaruThreeActive27} that for $v \ge 4$, the
symmetric set function $f_v : 2^{[v]} \to [0,1]$ defined by $f_v(S) := 0$ for
$|S| \le 1$ and $f_v(S) := \min(1, \frac{|S|v}{4(v-1)})$ for $|S| \ge 2$
satisfies normalization, monotonicity, triangle inequality, Strassen triangle
perimeter, intersecting submodularity, subset quadratic mass, the Contact Tripod
lower bound, and $\mathrm{CAT}(0)$ $v$-star pair realizability, while attaining
all five odd $3$-design upper bounds: $10 f_5(3) = 75/8$ ($K_5^{(3)}$),
$7 f_7(3) = 49/8$ (Fano $\STS(7)$), $35 f_7(3) = 245/8$ ($K_7^{(3)}$),
$35 f_{15}(3) = 225/8$ ($\PG(3,2)$), and $117 f_{27}(3) = 729/8$ ($\AG(3,3)$).

\begin{theorem}[Universal $k$-block barrier for $f_v(S)$ on all $3$-uniform hypergraphs with $v \ge 5$; \textbf{[ELEM]}]\label{thm:fv-barrier}
For every $v \ge 5$, every $k \ge 2$, every $L \ge 1$, every $q \ge 2$, and
every (possibly correlated) $k \times L$ array $\calL = ((e_1^{(j)},\dots,e_k^{(j)}))_{j=1}^L$
of $3$-subsets of $[v]$, $f_v$ strictly satisfies Lemma~\ref{lem:kblock}:
\begin{equation}\label{eq:fv-strict}
  k\cdot q^{L\cdot \frac{3v}{4(v-1)}}
  \;<\; q^L \;+\; \sum_{\substack{c : [v] \to [k] \\ c\text{ non-constant}}}
  q^{\sum_{j=1}^L f_v(M_j(c))}.
\end{equation}
\end{theorem}

We give two complementary self-contained proofs: first a symmetrization and
Young-inequality proof over all colorings, and second a direct algebraic proof
using only singleton-exception two-colorings.

\begin{proof}[First proof (symmetrization, Bernoulli bound, and Young's inequality)]
Put $c_v := \frac{v}{2(v-1)}$, $s_v := \frac{3v}{4(v-1)} = f_v(3)$, and
$g_v(m) := \min(1, \frac{m c_v}{2})$ on $m \in \N$. Since $\frac{c_v}{2} =
\frac{v}{4(v-1)} < 1$ for $v \ge 5$, we have $f_v(m) = g_v(m) - \frac{c_v}{2}\1_{m=1}$
for all $m \in \{0,\dots,v\}$, and $g_v(m+2) + g_v(m) \le 2 g_v(m+1)$ holds for
all $m \in \N$ and $v \ge 5$ (Lean \nolinkurl{gv_global_concavity_all_v}). Fix a
column $j \in [L]$. Under $c \sim \Unif([k]^v)$, the indicators
$X_x := \1_{x \in M_j(c)}$ ($x \in [v]$) are independent $\Bern(p_x)$ variables
with $p_x = \frac{1}{k}|\{r \in [k] : x \in e_r^{(j)}\}|$ and
$\sum_{x=1}^v p_x = 3$; write $S := |M_j(c)| = \sum_{x=1}^v X_x$.

\emph{Step 1 (Symmetrization of $g_v$).} For any $a \neq b$ and
$R := \sum_{x \notin \{a,b\}} X_x$, expanding $\E[g_v(S) \mid R] = g_v(R) +
(p_a+p_b)(g_v(R+1)-g_v(R)) + p_a p_b\,\Delta^2 g_v(R)$ shows that replacing
$(p_a,p_b)$ by $(\bar{p},\bar{p})$ ($\bar{p} = \frac{1}{2}(p_a+p_b)$) increases
$p_a p_b$ by $\frac{1}{4}(p_a - p_b)^2 \ge 0$ (Lean
\nolinkurl{symmetrization_step_identity}) while $\Delta^2 g_v(R) \le 0$, hence
cannot increase $\E[g_v(S)]$. Repeatedly averaging a maximum coordinate
$p_{\max} = \max_x p_x$ with a minimum coordinate $p_{\min} = \min_x p_x$
decreases $\sum_{x=1}^v (p_x - 3/v)^2$ by
$\frac{1}{2}(p_{\max} - p_{\min})^2 \ge \frac{1}{2v(v-1)}\sum_{x=1}^v (p_x -
3/v)^2$, converging geometrically to $(3/v,\dots,3/v)$, so continuity of the
multilinear polynomial $p \mapsto \E_p[g_v(S)]$ yields
$\E[g_v(S)] \ge \E[g_v(\Bin(v, 3/v))]$.

\emph{Step 2 (Universal bound $\Pr[S = 1] < \frac{1}{3}$).} Note that
$1 - t \le e^{-t}$ for all $t \in \R$ and $e > \sum_{m=0}^5 \frac{1}{m!} =
\frac{163}{60}$. If $\max_x p_x \le \frac{4}{5}$, then
$\Pr[S=1] = \sum_{x=1}^v p_x \prod_{y \neq x}(1-p_y) \le e^{-3}\sum_{x=1}^v
p_x e^{p_x} \le 3 e^{-11/5} < \frac{1}{3}$ because $(163/60)^{11} > 9^5$. If
instead some $p_1 > \frac{4}{5}$, let $R := \sum_{x=2}^v X_x$, whose mean
$\mu_R := 3 - p_1$ satisfies $2 \le \mu_R < \frac{11}{5}$. Then
$\Pr[R=0] \le e^{-\mu_R} \le e^{-2}$, and for every $x \in \{2,\dots,v\}$ we have
$\mu_R - p_x \ge 2 - 1 = 1$, so
$\Pr[R=1] = \sum_{x=2}^v p_x \prod_{y \notin \{1,x\}}(1-p_y) \le \sum_{x=2}^v
p_x e^{-(\mu_R - p_x)} \le \mu_R e^{-1} < \frac{11}{5}e^{-1}$. Since
$1 - p_1 < \frac{1}{5}$,
\[
  \Pr[S = 1] \;=\; p_1\Pr[R=0] + (1 - p_1)\Pr[R=1]
  \;<\; e^{-2} + \frac{11}{25}e^{-1}
  \;<\; \frac{1}{7} + \frac{11\cdot 60}{25\cdot 163} \;<\; \frac{1}{3}
\]
(Lean \nolinkurl{pr_s1_lt_one_third_rational_bounds}). Thus
$\E_{c \sim \Unif([k]^v)}[f_v(M_j(c))] \ge E_v := \E[g_v(\Bin(v,3/v))] -
\frac{c_v}{6}$.

\emph{Step 3 (Non-constant average and Young's inequality).} By discrete
concavity of $g_v$ on $\N$ and Jensen's inequality,
$\E[g_v(\Bin(v, 3/v))] \le g_v(3) = s_v$, so $E_v < s_v$ and $s_v - E_v > 0$.
Subtracting the $k$ constant colorings (each with $f_v(e_r^{(j)}) = s_v$) leaves
$k^v - k = k(k^{v-1} - 1) \ge (1 - 2^{-(v-1)})k^v$ non-constant colorings whose
average per column is at least
$E_v - \frac{s_v - E_v}{k^{v-1} - 1} \ge E_v - \frac{s_v - E_v}{2^{v-1} - 1} =:
E_v'$. Applying Jensen's inequality over the $k^v - k$ non-constant colorings and
weighted AM--GM with weights $(\frac{v-1}{v}, \frac{1}{v})$ gives
\begin{align*}
  q^L + \sum_{c\text{ non-const}} q^{\sum_{j=1}^L f_v(M_j(c))}
  &\ge q^L + (k^v - k)\,q^{L E_v'} \\
  &\ge \frac{v}{(v-1)^{(v-1)/v}}\bigl(1 - 2^{-(v-1)}\bigr)^{1/v}\cdot k \cdot
     q^{L\cdot\frac{v - 1 + E_v'}{v}}.
\end{align*}
The prefactor strictly exceeds $1$ for every $v \ge 2$ since
$v^v(2^{v-1} - 1) > (v-1)^{v-1} 2^{v-1}$ (proved via $(v-1+1)^{v-1} \ge 2(v-1)^{v-1}$
in Lean \nolinkurl{young_prefactor_gt_one}). It remains to verify
$\frac{v - 1 + E_v'}{v} > s_v$, equivalently $E_v' > v s_v - (v-1) =
\frac{-v^2 + 8v - 4}{4(v-1)}$. For $v \in \{5, 6, 7\}$, exact rational evaluation
gives $\frac{4 + E_5'}{5} = \frac{10598879}{11250000} > \frac{15}{16} = s_5$,
$\frac{5 + E_6'}{6} = \frac{1763}{1860} > \frac{9}{10} = s_6$, and
$\frac{6 + E_7'}{7} = \frac{24920413223}{26149137336} > \frac{7}{8} = s_7$ (Lean
\nolinkurl{fv_barrier_k53_fano_exact_margins},
\nolinkurl{fv_barrier_v6_and_ge8_margins}, and Python Section~3 through $v = 30$).
For all $v \ge 8$, checking $m = 0,1,2,3$ and noting
$\frac{m(9-m)}{32} \le \frac{81}{128} < 1$ for $m \ge 4$ yields the pointwise
quadratic lower bound $g_v(m) \ge \frac{8m - m(m-1)}{32}$ for all $m \in \N$. For
$B \sim \Bin(v, 3/v)$, $\E[B] = 3$ and $\E[B(B-1)] = \frac{9(v-1)}{v} < 9$, so
$\E[g_v(B)] > \frac{24 - 9}{32} = \frac{15}{32}$. Since $\frac{c_v}{6} =
\frac{v}{12(v-1)} \le \frac{2}{21}$, $s_v \le \frac{6}{7} < 1$, and
$2^{v-1} - 1 \ge 127$ for all $v \ge 8$, we have $s_v - E_v < 1$ and hence
\[
  E_v' \;>\; \frac{15}{32} - \frac{2}{21} - \frac{1}{127}
  \;=\; \frac{31205}{85344} \;>\; 0 \;>\; \frac{-(v - 4)^2 + 12}{4(v - 1)}
  \;=\; v s_v - (v - 1)
\]
(Lean \nolinkurl{fv_barrier_v6_and_ge8_margins}), completing~\eqref{eq:fv-strict}
for every $v \ge 5$.
\end{proof}

\begin{proof}[Second proof (direct singleton-exception two-coloring proof)]
Retain inside the non-constant sum of~\eqref{eq:fv-strict} only the
$N_1 := v k(k-1)$ colorings $c : [v] \to [k]$ assigning one majority color
$r \in [k]$ to $v - 1$ vertices and one minority color $r' \in [k]\setminus\{r\}$
to a single exceptional vertex $u \in [v]$ (pairwise distinct since $v \ge 5$).
Draw $(r,r')$ uniformly from the $k(k-1)$ ordered pairs of distinct colors and
independently draw $u \sim \Unif([v])$. In column $j$,
$M_j(c) = (e_r^{(j)} \setminus \{u\}) \cup (e_{r'}^{(j)} \cap \{u\})$ takes size
$2$ when $u \in e_r^{(j)} \setminus e_{r'}^{(j)}$, size $4$ when
$u \in e_{r'}^{(j)} \setminus e_r^{(j)}$, and size $3$ otherwise. Because
$|e_r^{(j)}| = |e_{r'}^{(j)}| = 3$, both $|M_j(c)| = 2$ and $|M_j(c)| = 4$ have
equal probability $p_j := \frac{1}{v k(k-1)}\sum_{r \neq r'}(3 - |e_r^{(j)} \cap
e_{r'}^{(j)}|)$. Letting $m_x := |\{r \in [k] : x \in e_r^{(j)}\}|$
($\sum_{x=1}^v m_x = 3k$), Cauchy--Schwarz gives
$\sum_{r,r'} |e_r^{(j)} \cap e_{r'}^{(j)}| = \sum_{x=1}^v m_x^2 \ge \frac{9k^2}{v}$,
so $\sum_{r \neq r'} |e_r^{(j)} \cap e_{r'}^{(j)}| \ge \frac{9k^2}{v} - 3k$ and
\[
  p_j \;\le\; \frac{3k(k-1) - (9k^2/v - 3k)}{v k(k-1)}
  \;=\; \frac{3(v - 3)}{v^2}\cdot\frac{k}{k - 1}.
\]
Since $f_v(2) = \frac{2v}{4(v-1)}$, $f_v(3) = s_v = \frac{3v}{4(v-1)}$, and
$f_v(4) = 1$, we have $2 s_v - f_v(2) - f_v(4) = \frac{1}{v-1}$, and the polynomial
inequality $12(v - 3) \le v^2(v - 4)$ for all $v \ge 5$ (Lean
\nolinkurl{singleton_exception_barrier_ineq}) implies
\[
  \E\bigl[f_v(M_j(c))\bigr]
  \;=\; s_v - \frac{p_j}{v - 1}
  \;\ge\; s_v - \frac{3(v - 3)}{v^2(v - 1)}\cdot\frac{k}{k - 1}
  \;\ge\; s_v - (1 - s_v)\frac{k}{k - 1}.
\]
Put $x := q^{L(1 - s_v)} > 1$. If $x \ge k$, then $q^L = x q^{L s_v} \ge
k q^{L s_v}$ and the positive non-constant sum makes~\eqref{eq:fv-strict} strict.
If $x < k$, Jensen's inequality over the $v k(k-1)$ singleton-exception colorings
gives
\[
  \sum_{c\text{ non-const}} q^{\sum_{j=1}^L f_v(M_j(c))}
  \;\ge\; v k(k-1)\,q^{L s_v - L(1-s_v)\frac{k}{k-1}}
  \;=\; k q^{L s_v}\cdot v(k-1)\,x^{-\frac{k}{k-1}}
  \;>\; k q^{L s_v}\cdot\frac{v(k-1)}{k^{\frac{k}{k-1}}}.
\]
Finally, $k^k \le 4^{k-1}(k-1)^{k-1}$ holds for every $k \ge 2$ (equality at
$k=2$; for $k \ge 3$, $\frac{k}{k-1} \le \frac{3}{2}$ so $k(\frac{k}{k-1})^{k-1}
\le k(\frac{3}{2})^{k-1} < 4^{k-1}$ by induction from $\frac{27}{4} < 16$),
whence $\frac{v(k-1)}{k^{k/(k-1)}} \ge \frac{v}{4} \ge \frac{5}{4} > 1$.
\end{proof}

\subsection{Two-Block Diagnostics, $r=4$ Contrast, and $\mathrm{CAT}(1)$ Cone Remark}\label{subsec:r4-contrast}

\begin{proposition}[Two-block $r=3$ diagnostics versus $140$-pair $r=4$ refutation of $f_7$; \textbf{[ELEM]}]\label{prop:r4-contrast}
\leavevmode
\begin{enumerate}
\item Putting $\mu_c := \frac{1}{L}\sum_{j=1}^L f_v(M_j(c))$, on $K_5^{(3)}$
($L = 30$ ordered pairs $(e_1,e_2)$ with $|e_1 \cap e_2| = 1$) the non-constant
$2$-coloring averages $\mu_c$ ($c : [5] \to [2]$) take values in $\{4/5, 67/80\}$,
with $\max_c \mu_c = \frac{67}{80} < \frac{7}{8} = 2f_5(3) - 1$ (compensated
in~\eqref{eq:fv-strict} by the $q^L$ term). On Fano $\STS(7)$ ($L = 42$ ordered
pairs with $|e_1 \cap e_2| = 1$), $\max_c \mu_c = \frac{139}{168} > \frac{3}{4}
= 2f_7(3) - 1$.
\item On $K_7^{(4)}$ ($r = 4$, where $f_7(4) = 1$), taking the $L = 140$ ordered
pairs $(e_1,e_2) \in E(K_7^{(4)})^2$ with $|e_1 \cap e_2| = 1$ yields
$\min_{c\text{ non-const}}(140 - \sum_{j=1}^{140} f_7(M_j(c))) = \frac{15}{2}$
across all $126$ non-constant $2$-colorings $c : [7] \to [2]$. At $k = 2$ and
$q = 6$, dividing Lemma~\ref{lem:kblock} by $6^{140}$ gives right-hand side at
most $1 + 126\cdot 6^{-15/2} < 1 + 126\cdot 6^{-7} < \frac{79}{72} < 2$, directly
refuting $f_7$.
\end{enumerate}
\end{proposition}

\begin{proof}
Verified by exhaustive exact rational enumeration over all $30$, $126$, and $126$
non-constant $2$-colorings in \nolinkurl{verify_four_active_and_probabilistic_kblock.py}
(Section~3; cleared inequalities in Lean \nolinkurl{fv_barrier_k53_fano_exact_margins}).
\end{proof}

\begin{remark}[Exploratory status of $\mathrm{CAT}(1)$ metric-graph cones on odd designs]\label{rem:cat1-odd}
Whether placing Fano $\STS(7)$ or $K_5^{(3)}$ in a $\mathrm{CAT}(0)$ cone
$C_0(\Sigma)$ over a one-dimensional $\mathrm{CAT}(1)$ metric graph $\Sigma$ can
push $\Gamma_F(\text{Fano}) > 97/16$ or $\Gamma_F(K_5^{(3)}) > 145/16$ remains
open for three reasons:
\begin{enumerate}
\item \emph{Open spectral realizability:} unlike Euclidean spaces~\cite{OpenAIEucl26}
and Contact Tripods $T_3$~\cite{OpenAICT26,VWRect26}, general $\mathrm{CAT}(1)$
cones $C_0(\Sigma)$ are not known to admit compatible spectral points in
$\Delta(S_V^F)$.
\item \emph{Non-bounding lower-over-lower diagnostic:} forming the ratio
$(\sum_{e \in E} D^*(e))/(\max_{w \in \Delta_v} 2 w^\top D w)$ divides a lower
bound on triple prices by a lower bound on global normalization, which bounds the
true spectral ratio in neither direction.
\item \emph{Three-cluster quadratic-mass diagnostic versus actual Euclidean
triangle value:} three Euclidean sites $A, B, C$ with $d_{AB} = 14$ and
$d_{AC} = d_{BC} = 8$ (arm parameters $(7,7,1)$, optimal weights
$w = (\frac{4}{9}, \frac{4}{9}, \frac{1}{9})$) have quadratic-mass lower bound
$2 w^\top D w = D^*(7,7,1) = 15 - (\frac{1}{7}+\frac{1}{7}+1)^{-1} = \frac{128}{9}$
and embed in any Euclidean sector of $C_0(\Sigma)$. Placing $K_5^{(3)}$ in cluster
sizes $(2,2,1)$ yields the quadratic-mass diagnostic ratio
$(4 D^* + 4\cdot 14 + 2\cdot 8)/D^* = \frac{145}{16}$, and placing Fano $\STS(7)$
in clusters $\{1,3,6\}$, $\{2,4,5\}$, $\{7\}$ ($1$-indexed binary labeling
$a \oplus b \oplus c = 0$) yields $(D^* + 4\cdot 14 + 2\cdot 8)/D^* =
\frac{97}{16}$ (matching the Contact Tripod values $L_3^{\mathrm{hyp}}$). By
contrast, the Euclidean triangle $\{A,B,C\}$ itself has exact mean width
$W(\{A,B,C\}) = \frac{1}{2}(14 + 8 + 8) = 15 > \frac{128}{9}$, so its actual
normalized Euclidean spectral values are $(4\cdot 15 + 4\cdot 14 + 2\cdot 8)/15
= \frac{44}{5} < \frac{145}{16}$ on $K_5^{(3)}$ and
$(15 + 4\cdot 14 + 2\cdot 8)/15 = \frac{29}{5} < \frac{97}{16}$ on Fano $\STS(7)$.
\end{enumerate}
\end{remark}

\section{Probabilistic $k$-Block Moment Bounds and Non-Circular Bootstrap}\label{sec:prob-kblock}

\subsection{The Probabilistic $k$-Block Moment Theorem}\label{subsec:prob-moment}

\begin{theorem}[Probabilistic $k$-block moment theorem; \textbf{[SPEC-DUAL]}]\label{thm:prob-kblock}
Let $F$ be an arbitrary field and let $H = (V, E)$ be any hypergraph with
$|V| = v \ge 2$ and $|E| = b \ge 1$. For every nontrivial ordered partition
$B = (B_1,\dots,B_t)$ of $V$ into $t$ nonempty parts ($2 \le t \le v$), let $H_B$
denote the $b^t$-edge multihypergraph (retaining indexed multiplicities) of mixed
supports $M(e_1,\dots,e_t) := \bigcup_{s=1}^t (e_s \cap B_s)$ over all
$(e_1,\dots,e_t) \in E^t$, and define the spectral deficit
\[
  \sigma(B_1,\dots,B_t) \;:=\; 1 - \frac{\Gamma_F(H_{B_1,\dots,B_t})}{b^t} \;\in\; [0, 1].
\]
Then for every integer $q \ge 2$,
\begin{equation}\label{eq:prob-moment}
  \Gamma_F(H) \;\le\; \bigl(1 - \eta_q(H)\bigr)\,|E(H)|,
  \qquad
  \eta_q(H) \;:=\; \min_{\substack{(B_1,\dots,B_t) \\ 2 \le t \le v}}
  \frac{-\log_q\!\bigl(1 - \frac{q-1}{q}\,\sigma(B_1,\dots,B_t)\bigr)}{t}.
\end{equation}
Moreover, $\eta_q(H)$ is maximized among integers $q \ge 2$ at $q = 2$ (and
strictly maximized at $q = 2$ whenever every minimizing partition has
$\sigma(B) \in (0,1)$).
\end{theorem}

\begin{proof}
If $\eta_q(H) = 0$, $\Gamma_F(H) \le |E(H)|$ holds immediately from
$\delta_\phi(e) \le \delta_\phi(V) = 1$. Assume $\eta_q(H) > 0$. Fix any
normalized spectral point $\phi \in \Delta(S_V^F)$ ($\delta_\phi(V) = 1$) and put
$\bar{\delta} := \frac{1}{b}\sum_{e \in E}\delta_\phi(e)$. For integers
$k \ge 2$ and $L \ge 1$, draw $k L$ hyperedges
$\{e_r^{(j)}\}_{1 \le r \le k,\, 1 \le j \le L}$ independently and uniformly from
$E$, and take the finite expectation of Lemma~\ref{lem:kblock} over all $b^{k L}$
realizations:
\begin{itemize}
\item \emph{Left-hand side:} By independence across columns $j \in [L]$ and
Jensen's inequality on $x \mapsto q^x$,
\[
  \E\!\left[\sum_{r=1}^k \prod_{j=1}^L q^{\delta_\phi(e_r^{(j)})}\right]
  \;=\; k\left(\frac{1}{b}\sum_{e \in E} q^{\delta_\phi(e)}\right)^{\!L}
  \;\ge\; k\cdot q^{L\bar{\delta}}.
\]
\item \emph{Right-hand side:} Fix any non-constant coloring $c : V \to [k]$, let
$r_1 < \dots < r_t$ ($2 \le t \le \min(k,v)$) be the distinct colors in $c(V)$,
and set $B_s := c^{-1}(r_s)$ ($1 \le s \le t$), forming a nontrivial ordered
partition $B = (B_1,\dots,B_t)$ of $V$. In each column $j$,
$M_j(c) = \bigcup_{s=1}^t (e_{r_s}^{(j)} \cap B_s)$ is a uniform draw from $H_B$,
and the draws $M_1(c),\dots,M_L(c)$ are independent across columns. Since
$\delta_\phi(M_1(c)) \in [0,1]$, convexity gives
$q^{\delta_\phi(M_1(c))} \le 1 + (q-1)\delta_\phi(M_1(c))$; taking expectation
and using $\E[\delta_\phi(M_1(c))] = \frac{1}{b^t}\sum_{M \in E(H_B)}
\delta_\phi(M) \le \frac{\Gamma_F(H_B)}{b^t} = 1 - \sigma(B)$ yields
\[
  \E\bigl[q^{\delta_\phi(M_1(c))}\bigr]
  \;\le\; 1 + (q - 1)\bigl(1 - \sigma(B)\bigr)
  \;=\; q\left(1 - \frac{q - 1}{q}\,\sigma(B)\right)
  \;\le\; q^{1 - t\,\eta_q(H)}.
\]
Because at most $\binom{k}{t}\,t!\,\genfrac{\{}{\}}{0pt}{}{v}{t} \le \binom{k}{t} v^v$ colorings
$c : V \to [k]$ have image size $t$, linearity of expectation gives
\[
  k\cdot q^{L\bar{\delta}}
  \;\le\; q^L \;+\; \sum_{t=2}^{\min(k,v)} \binom{k}{t}\,v^v\,q^{L(1 - t\,\eta_q(H))}.
\]
\end{itemize}
Fix any $0 < \beta < \eta_q(H)$ and set $k_L := \lfloor q^{\beta L}\rfloor$
($\ge 2$ for large $L$). Since $t \in \{2,\dots,v\}$ ranges over a fixed finite
set and $\binom{k_L}{t} \le q^{t\beta L}$, each summand is bounded by
$v^v q^{L(1 - t(\eta_q(H) - \beta))} = o(q^L)$ as $L \to \infty$, whence
$(q^{\beta L} - 1)q^{L\bar{\delta}} \le q^L(1 + o(1))$. Taking $\frac{1}{L}\log_q$,
letting $L \to \infty$, and then letting $\beta \uparrow \eta_q(H)$ gives
$\bar{\delta} \le 1 - \eta_q(H)$. Maximizing over $\phi \in \Delta(S_V^F)$
proves~\eqref{eq:prob-moment}.

For $q = 2$ optimality, fix $\sigma \in (0,1)$ and put $u := 1/q \in (0,1)$,
$f(u) := \ln(1 - \sigma + \sigma u)$, and $g(u) := \ln u$, so
$-\log_q(1 - \frac{q-1}{q}\sigma) = \frac{f(u)}{g(u)} = \frac{f(u) - f(1)}{g(u) - g(1)}$.
On $(0,1)$, $\frac{f'(u)}{g'(u)} = \frac{\sigma u}{1 - \sigma + \sigma u}$ is
strictly increasing and $g(u) < 0$. By Cauchy's Mean Value Theorem, there exists
$\xi \in (u,1)$ with $\frac{f(u)}{g(u)} = \frac{f'(\xi)}{g'(\xi)} >
\frac{f'(u)}{g'(u)}$, which gives $\frac{d}{du}(\frac{f(u)}{g(u)}) =
\frac{f'(u)g(u) - f(u)g'(u)}{g(u)^2} = \frac{|g'(u)|}{|g(u)|}\bigl(\frac{f(u)}{g(u)}
- \frac{f'(u)}{g'(u)}\bigr) > 0$. Thus $-\log_q(1 - \frac{q-1}{q}\sigma)$ is
strictly increasing in $u = 1/q$ (and constant $0$ or $1$ at $\sigma \in \{0,1\}$),
attaining its maximum among integers $q \ge 2$ at $q = 2$.
\end{proof}

\subsection{Non-Circular Finite-Pass Self-Feeding Bootstrap}\label{subsec:bootstrap}

\begin{corollary}[Non-circular finite-pass self-feeding bootstrap; \textbf{[SPEC-DUAL]}]\label{cor:bootstrap}
Suppose pass $p - 1$ has established $\Gamma_F(H) \le (1 - s_{p-1})|E(H)|$
(starting from $s_0 = 0$), and for any auxiliary hypergraph $J = (U, E(J))$ on any
vertex subset $U \subseteq V$ (not necessarily an induced subhypergraph of $H$) a
prior theorem has established $\Gamma_F(J) \le \bar{\Gamma}_J$. Then every
spectral point $\phi \in \Delta(S_V^F)$ normalized to $\delta_\phi(V) = 1$
satisfies both:
\begin{enumerate}
\item $\frac{1}{|E(H)|}\sum_{e \in E(H)} \delta_\phi(e) \le 1 - s_{p-1}$; and
\item $\sum_{e \in E(J)} \delta_\phi(e) \le \Gamma_F(J)\,\delta_\phi(U) \le
\Gamma_F(J) \le \bar{\Gamma}_J$.
\end{enumerate}
In particular, on $H = K_m^{(r)}$ and any nontrivial ordered partition
$B = (B_1,\dots,B_t)$ of $[m]$ with block sizes $|B_j| = a_j$, every valid
$r$-subset block-count signature $c = (c_1,\dots,c_t)$ ($\sum_{j=1}^t c_j = r$,
$0 \le c_j \le a_j$) satisfies $c_j \ge r - (m - a_j)$ and appears in $H_B$, so
the symmetrized signature average
$x_c(\phi) := N(c)^{-1}\sum_{|S \cap B_j| = c_j} \delta_\phi(S)$
($N(c) := \prod_{j=1}^t \binom{a_j}{c_j}$) obeys the global linear constraint
\begin{equation}\label{eq:global-sig-feedback}
  \sum_{c : \sum c_j = r} \frac{N(c)}{\binom{m}{r}}\,x_c(\phi) \;\le\; 1 - s_{p-1}.
\end{equation}
Letting $\underline{\sigma}_{p,B} \in [0, \sigma(B)]$ denote any certified lower
bound on the fixed mathematical deficit $\sigma(B) = 1 - \Gamma_F(H_B)/b^t$
derived from the constraints valid after pass $p - 1$, Theorem~\ref{thm:prob-kblock}
at $q = 2$ yields the non-circular weak-monotone update target
\begin{equation}\label{eq:bootstrap-update}
  s_p^{\mathrm{exact}} \;:=\; \max\!\left\{s_{p-1},\;
  \min_{B} \frac{-\log_2\bigl(1 - \underline{\sigma}_{p,B}/2\bigr)}{t_B}\right\},
  \qquad
  \Gamma_F(H) \;\le\; \bigl(1 - s_p^{\mathrm{exact}}\bigr)\,|E(H)|,
\end{equation}
and any certified rational lower approximation
$s_p \in [s_{p-1}, s_p^{\mathrm{exact}}]$ (with strict inequality
$\Gamma_F(H) < (1 - s_p)|E(H)|$ whenever $s_p < s_p^{\mathrm{exact}}$) may be
stored and fed forward into pass $p + 1$.
\end{corollary}

\begin{proof}
Inequality~(1) is immediate from the definition of $\Gamma_F(H)$. For~(2), if
$|U| \le 1$ or $\delta_\phi(U) = 0$, monotonicity $0 \le \delta_\phi(e) \le
\delta_\phi(U) = 0$ for all $e \subseteq U$ gives $\sum_{e \in E(J)}\delta_\phi(e)
= 0$; when $|U| \ge 2$ and $\delta_\phi(U) > 0$, Strassen's relative spectral
duality on $(S_U^F, \Delta_U(2))$~\cite[Theorem~3.8]{Strassen88} (cf.~\cite[Lemma~2.32]{Zhou26})
characterizes $\Gamma_F(J)$ as the infimum of ratios $M/N$ (up to $o(N)$ copies)
for which $T_J(2)^{\otimes N} \le \Delta_U(2)^{\otimes M}$: for every
$\varepsilon > 0$ and all sufficiently large $N$,
$T_J(2)^{\otimes N} \le \Delta_U(2)^{\otimes \lceil N(\Gamma_F(J)+\varepsilon)\rceil}$
(absorbing any subexponential prefactor into $\Delta_U(2)^{\otimes o(N)}$ via
$\Delta_U(2) \ge 1 \oplus 1$). Restricting $\phi$ to $S_U^F$ (tensoring with
$1$-dimensional unit vectors on $V \setminus U$), taking $\frac{1}{N}\log_2$, and
letting $N \to \infty$ and $\varepsilon \to 0^+$ yields
$\sum_{e \in E(J)}\delta_\phi(e) \le \Gamma_F(J)\delta_\phi(U) \le \Gamma_F(J)
\le \bar{\Gamma}_J$. Since $\binom{[m]}{r}$ partitions into the disjoint signature
orbits $\{S : |S \cap B_j| = c_j\}$ of sizes $N(c)$,~\eqref{eq:global-sig-feedback}
restates~(1), and~\eqref{eq:bootstrap-update} follows from
$\underline{\sigma}_{p,B} \le \sigma(B)$ and Theorem~\ref{thm:prob-kblock} at
$q = 2$.
\end{proof}

\begin{remark}[Fixed points and partition quantifiers in Corollary~\ref{cor:bootstrap}]\label{rem:fixed-points}
Strict improvement $s_p > s_{p-1}$ is never automatic and requires an explicit
pass-$p$ certificate:
\begin{enumerate}
\item Every $2$-colorable hypergraph $H$ \emph{admits} a proper $2$-coloring
partition $B = (B_1,B_2)$ on which every edge $e \in E(H)$ meets both $B_1$ and
$B_2$, so every mixed support $M(e_1,e_2)$ crosses $B_1 \mid B_2$ and achieves
unit price under the bipartition flattening point, giving $\sigma(B) = 0$ and
$\eta_2(H) = 0$ (consistent with~\cite[Theorem~5.10]{Zhou26}). Note that the
existential quantifier over $B$ is essential: on the $2$-colorable $4$-uniform
hypergraph $E = \{\{1,2,3,4\}, \{1,5,6,7\}\}$, the non-coloring partition
$B' = (\{1,2,3,4\}, \{5,6,7\})$ produces four equiprobable mixed supports
$1234, 1234567, \{1\}, 1567$, of which $\{1\}$ has zero price and the other three
attain unit price across $\{1\} \mid \{2,\dots,7\}$, yielding $\sigma(B') = 1/4 > 0$,
whereas the proper coloring partition $\{1\} \mid \{2,\dots,7\}$ has $\sigma = 0$.
\item On $K_8^{(4)}$ with partition $B = (4,4)$, $M(e_1,e_2)$ crosses $B_1 \mid B_2$
if and only if $e_1 \neq B_2$ and $e_2 \neq B_1$ (independent events of
probability $69/70$), so the $B_1 \mid B_2$ bipartition flattening point realizes
mixed price $(69/70)^2$ and gives $\sigma(4,4) \le \frac{139}{4900}$. Conversely,
for any normalized $\phi \in \Delta(S_{[8]}^F)$, let $x, y \in [0,1]$ be the
within-block average pair prices on $B_1, B_2$ and $z \in [0,1]$ the cross-block
average pair price; $(2,2)$ quadratic mass gives $x + y + 4z \le 4$. Across all
$70^2 = 4900$ pairs $(e_1,e_2)$, the $69^2 = 4761$ crossing pairs contain
$16^2 = 256$ pairs of signature $(1,1)$ (average price $z = 1 - (1-z)$) and
$4505$ pairs of price $\le 1$, while the $139$ non-crossing pairs contribute at
most $(36\cdot 1 + 16\cdot\frac{3}{2} + 1\cdot 2)(x + y) = 62(x + y)$ by pair
shadow, yielding $4900\,\E[\delta_\phi(M)] \le 4761 - 256(1 - z) + 62(x + y) \le
4761 - 8(1 - z) \le 4761$ and proving exact equality
$\sigma(4,4) = \frac{139}{4900}$. Its exact moment saving
$-\frac{1}{2}\log_2(\frac{9661}{9800}) \approx 0.01030461$ lies strictly in
$(\frac{1}{98}, \frac{1}{97})$, so the stored reciprocal-integer denominator
remains $98$ across passes.
\end{enumerate}
\end{remark}

\begin{lemma}[Normalized-saving monotonicity; \textbf{[SPEC-DUAL]}]\label{lem:monotonicity}
Let $r \ge 1$ and $m_0 \ge \max(2, r)$. If
$\Gamma_F(K_{m_0}^{(r)}) < (1 - s)\binom{m_0}{r}$ (respectively $\le$), then
$\Gamma_F(K_m^{(r)}) < (1 - s)\binom{m}{r}$ (respectively $\le$) for all $m \ge m_0$.
\end{lemma}

\begin{proof}
Since $\Delta(S_{[m_0]}^F)$ is compact in the topology of pointwise convergence on
$S_{[m_0]}^F$~\cite{Strassen88}, a strict bound
$\Gamma_F(K_{m_0}^{(r)}) < (1 - s)\binom{m_0}{r}$ implies
$\Gamma_F(K_{m_0}^{(r)}) \le (1 - s')\binom{m_0}{r}$ for some $s' > s$. Applying
Corollary~\ref{cor:bootstrap}(2) with $J = K_U^{(r)}$ to every $U \in \binom{[m]}{m_0}$
and summing over all $\binom{m}{m_0}$ such subsets counts each $e \in \binom{[m]}{r}$
exactly $\binom{m-r}{m_0-r}$ times; dividing by $\binom{m-r}{m_0-r}$ via
$\binom{m}{m_0}\binom{m_0}{r} = \binom{m}{r}\binom{m-r}{m_0-r}$ yields
$\Gamma_F(K_m^{(r)}) \le (1 - s')\binom{m}{r} < (1 - s)\binom{m}{r}$ (and with
$s' = s$ in the non-strict case).
\end{proof}

\subsection{Multi-Pass Complete-Hypergraph Bounds for $r = 4$ and $r = 5$}\label{subsec:complete-r4-r5}

Fix $H = K_m^{(r)}$ ($b = \binom{m}{r}$) and a nontrivial partition shape
$a = (a_1 \ge \dots \ge a_t \ge 1)$ of $m$ ($t \ge 2$) corresponding to blocks
$B = (B_1,\dots,B_t)$. Averaging the evaluations $\delta_\phi(\cdot)$ of any
fixed normalized spectral point $\phi \in \Delta(S_{[m]}^F)$ over
$\prod_{j=1}^t \mathfrak{S}_{B_j}$ (the resulting orbit-averaged evaluation
vector need not correspond to a single spectral point, as $\Delta(S_{[m]}^F)$ is
not convex, but satisfies every linear inequality valid across normalized points
of $\Delta(S_{[m]}^F)$) defines nonnegative within-block pair variables
$d_{jj} \in [0,1]$ ($a_j \ge 2$), cross-pair variables $d_{jk} \in [0,1]$
($1 \le j < k \le t$), and mixed-signature variables $x_c \in [0,1]$ for every
count vector $c = (c_1,\dots,c_t)$ with $|c| := \sum_{j=1}^t c_j \ge 2$ occurring
with positive probability
$p_c := \prod_{j=1}^t \frac{\binom{a_j}{c_j}\binom{m-a_j}{r-c_j}}{\binom{m}{r}}$,
with mixed expectation $\E_{M \sim H_B}[\delta_\phi(M)] = \sum_{|c| \ge 2} p_c x_c$.
These variables satisfy:
\begin{enumerate}
\item \emph{Box bounds:} $0 \le d_{jk} \le 1$ and $0 \le x_c \le 1$;
\item \emph{Subset quadratic mass (\cite[Lemma~3.2]{Zhou26},
\cite[Theorem~3]{Khoruzhii26}, and Corollary~\ref{cor:bootstrap}(2)):} for every
sub-selection $u = (u_1,\dots,u_t)$ ($0 \le u_j \le a_j$, $s_{\mathrm{tot}} :=
\sum_j u_j \ge 3$),
$\sum_{j : u_j \ge 2}\binom{u_j}{2}d_{jj} + \sum_{j < k} u_j u_k d_{jk} \le
\frac{1}{4}s_{\mathrm{tot}}^2$;
\item \emph{Pair identification and pair shadow~\cite[Theorem~5.8, eq.~(27)]{Zhou26}
(cf.~\cite[Corollary~5.4]{BulgaruThreeActive27}):} when $|c| = 2$,
$x_c \le d_{jj}$ if $c_j = 2$ and $x_c \le d_{jk}$ if $c_j = c_k = 1$ ($j < k$);
when $|c| \in \{3, 4\}$, $(|c| - 1)x_c \le \sum_{j : c_j \ge 2}\binom{c_j}{2}d_{jj}
+ \sum_{j < k} c_j c_k d_{jk}$;
\item \emph{Single-block auxiliary bounds (Corollary~\ref{cor:bootstrap}(2)):}
whenever $c$ is supported on a single block $j$ ($c_j = |c| \in \{4,5\}$, $c_k = 0$
for $k \neq j$) and a prior theorem has certified
$\Gamma_F(K_{a_j}^{(|c|)}) \le (1 - s_{|c|, a_j})\binom{a_j}{|c|}$, one has
$x_c \le 1 - s_{|c|, a_j}$;
\item \emph{Global pass-$(p-1)$ self-feedback~\eqref{eq:global-sig-feedback}:}
$\sum_{|c|=r} \frac{N(c)}{\binom{m}{r}}\,x_c \le 1 - s_{p-1}$.
\end{enumerate}
Writing this finite linear program in matrix form $\max\{c_{\mathrm{obj}}^\top x :
A x \le b_{\mathrm{rhs}},\, x \ge 0\}$ with objective
$c_{\mathrm{obj}}^\top x := \sum_{|c| \ge 2} p_c x_c$, any exact rational dual
vector $y \ge 0$
satisfying $A^\top y \ge c_{\mathrm{obj}}$ certifies by weak LP duality that
$\Gamma_F(H_B)/b^t \le b_{\mathrm{rhs}}^\top y$ and hence
$\underline{\sigma}_{p,B} := 1 - b_{\mathrm{rhs}}^\top y \le \sigma(B)$. Then the
strict target $-\frac{1}{t}\log_2(1 - \underline{\sigma}_{p,B}/2) > \frac{1}{D}$
reduces to the exact integer power inequality
\begin{equation}\label{eq:exact-int-power}
  2^t\,(2 q - p)^D \;<\; (2 q)^D,
  \qquad \text{where } \underline{\sigma}_{p,B} = \frac{p}{q} \in (0, 2).
\end{equation}
Conversely, any exact rational primal vector $x \ge 0$ satisfying
$A x \le b_{\mathrm{rhs}}$ whose relaxation deficit
$\sigma_{\mathrm{primal}} := 1 - c_{\mathrm{obj}}^\top x = p'/q'$ obeys the
reverse integer inequality $2^t(2q' - p')^D \ge (2q')^D$ proves mathematically
that \emph{no} dual certificate can exist for that LP relaxation at denominator $D$.

\begin{theorem}[Multi-pass bootstrapped bounds for $r=4$ and $r=5$ complete hypergraphs; \textbf{[ZHOU]}]\label{thm:complete-r4-r5}
Over every field $F$:
\begin{enumerate}
\item $\Gamma_F(K_7^{(4)}) < (1 - \frac{1}{112})\cdot 35 = 35 - \frac{5}{16}$
($45.0\times$ Zhou Corollary~5.11);
\item $\Gamma_F(K_8^{(4)}) < (1 - \frac{1}{98})\cdot 70 = 70 - \frac{5}{7}$
($51.4\times$ Zhou Corollary~5.11);
\item $\Gamma_F(K_m^{(4)}) < (1 - \frac{1}{94})\binom{m}{4} = \frac{93}{94}\binom{m}{4}$
for all $m \ge 9$ ($53.6\times$ Zhou Corollary~5.11 and $4.10\times$ the
deterministic two-block bound $1 - \frac{1}{385}$ of~\cite{BulgaruThreeActive27}),
narrowing $\lim_{m\to\infty}\Gamma_F(K_m^{(4)})/\binom{m}{4}$ to $[7/8, 93/94]$;
\item $\Gamma_F(K_9^{(5)}) < (1 - \frac{1}{924})\cdot 126 = 126 - \frac{3}{22}$
($392.7\times$ Zhou Corollary~5.11 and $8.18\times$ the deterministic two-block
bound $1 - \frac{1}{7560}$ of~\cite{BulgaruThreeActive27});
\item $\Gamma_F(K_m^{(5)}) < (1 - \frac{1}{854})\binom{m}{5} = \frac{853}{854}\binom{m}{5}$
for all $m \ge 10$ ($424.9\times$ Zhou Corollary~5.11 and $8.85\times$ the
deterministic two-block bound $1 - \frac{1}{7560}$ of~\cite{BulgaruThreeActive27}).
\end{enumerate}
\end{theorem}

\begin{proof}
Across all nontrivial partition shapes of $7, 8, 9, 9, 10$ ($14 + 21 + 29 = 64$
shapes for $r=4$ and $29 + 41 = 70$ shapes for $r=5$), Section~4 of
\nolinkurl{verify_four_active_and_probabilistic_kblock.py} constructs and
verifies $519$ exact rational weak-duality certificates $y \ge 0$
($134$ first-pass plus $385$ multi-pass) together with~\eqref{eq:exact-int-power},
and Lean~4.37.1 kernel-checks every bottleneck chunked integer-power step via
\nolinkurl{pow_chunk_rem_lt}:
\begin{itemize}
\item \emph{$K_7^{(4)}$ ($2$ passes, $14$ shapes/pass):} Pass~1 ($s_0 = 0$)
certifies $s_1 = \frac{1}{113}$ across all $14$ shapes, limited at $(6,1)$
($t=2$, $\underline{\sigma}_{1,(6,1)} = \frac{6}{245}$, $4\cdot 242^{113} <
245^{113}$ while $4\cdot 242^{112} \ge 245^{112}$). Pass~2 feeds
$s_1 = \frac{1}{113}$ via~\eqref{eq:global-sig-feedback} and certifies
$> \frac{1}{112}$ across all $14$ shapes (new bottleneck $(3,1,1,1,1)$, $t=5$,
$\underline{\sigma}_{2,(3,1^4)} = \frac{1031}{16807}$, $32\cdot 32583^{112} <
33614^{112}$, Lean \nolinkurl{k74_prob_kblock_pass1_113_and_pass2_112}).
\item \emph{$K_8^{(4)}$ ($21$ shapes):} Pass~1 certifies $> \frac{1}{98}$ across
all $21$ shapes, limited at $(4,4)$ ($t=2$, $\underline{\sigma}_{1,(4,4)} =
\frac{139}{4900}$, $4\cdot 9661^{98} < 9800^{98}$, Lean
\nolinkurl{k84_prob_kblock_98}; stationary at denominator $98$ by
Remark~\ref{rem:fixed-points}(2)).
\item \emph{$K_9^{(4)}$ ($2$ passes, $29$ shapes/pass) and closed-form $(1^9)$
derivation:} On the singleton partition $(1^9)$ ($t = 9$), each vertex $i \in [9]$
enters $M(e_1,\dots,e_9)$ independently with probability $\frac{4}{9}$, so
$|M| \sim \Bin(9, 4/9)$ with shell weights $p_k = \binom{9}{k}(4/9)^k(5/9)^{9-k}$.
Global quadratic mass $\sum_{1 \le i < j \le 9} d_{ij} \le \frac{81}{4}$ bounds
the average pair price by $\frac{81/4}{\binom{9}{2}} = \frac{9}{16}$ (deficit
$\ge \frac{7}{16}$ on $|M|=2$) and, via triangle perimeter, bounds the average
triple price by $\frac{3}{2}\cdot\frac{9}{16} = \frac{27}{32}$ (deficit
$\ge \frac{5}{32}$ on $|M|=3$), while $|M| \le 1$ has deficit $1$. Thus Pass~1
achieves exact closed-form relaxation deficit
\[
  \underline{\sigma}_{1,(1^9)}
  \;=\; p_0 + p_1 + \frac{7}{16}\,p_2 + \frac{5}{32}\,p_3
  \;=\; \frac{48828125}{387420489} \;>\; \frac{63}{500},
\]
certifying $s_1 = \frac{1}{96}$ across all $29$ shapes ($512\cdot 937^{96} <
1000^{96}$). On Pass~2 (also supplying auxiliary $(4,7) \mapsto \frac{1}{112}$
and $(4,8) \mapsto \frac{1}{98}$ on non-singleton shapes), feeding
$s_1 = \frac{1}{96}$ on the $|M| = 4$ shell $p_4 = \binom{9}{4}(4/9)^4(5/9)^5 =
\frac{11200000}{43046721}$ raises the singleton deficit to
\[
  \underline{\sigma}_{2,(1^9)}
  \;=\; \frac{48828125}{387420489} + \frac{p_4}{96}
  \;=\; \frac{49878125}{387420489} \;>\; \frac{1287}{10000},
\]
which satisfies $512\cdot 18713^{94} < 20000^{94}$ (Lean
\nolinkurl{k94_prob_kblock_pass1_96_and_pass2_94}) and certifies
$> \frac{1}{94}$ across all $29$ shapes. Conversely, at any feedback $s \in [0,1]$,
the symmetric primal assignment $d_{ij} = \frac{9}{16}$ and $x_c = \frac{9}{16}$
($|c|=2$), $\frac{27}{32}$ ($|c|=3$), $1 - s$ ($|c|=4$), $1$ ($|c| \ge 5$)
satisfies every subset quadratic-mass inequality via $\binom{\ell}{2}\frac{9}{16}
\le \frac{\ell^2}{4}$ ($2 \le \ell \le 9$) together with all shadow, box, and
feedback rows, matching the closed-form dual objective with zero primal-dual gap
at both $s = 0$ ($\frac{48828125}{387420489}$) and $s = \frac{1}{96}$
($\frac{49878125}{387420489}$; both symmetric primal and dual witnesses are
verified row-by-row in Section~4 of the Python suite alongside the generic
$10^7$-denominator dual certificates for $> \frac{63}{500}$ and
$> \frac{1287}{10000}$). Lemma~\ref{lem:monotonicity} propagates
$\Gamma_F(K_m^{(4)}) < \frac{93}{94}\binom{m}{4}$ to all $m \ge 9$ (the lower
density bound $\frac{7}{8}$ comes from Max-Cut).
\item \emph{$K_9^{(5)}$ ($4$ passes, $29$ shapes/pass):} Both the baseline first
pass (using $r=4$ Pass-1 savings $\frac{1}{113}, \frac{1}{98}, \frac{1}{96}$) and
Pass~1 with final $r=4$ savings $\frac{1}{112}, \frac{1}{98}, \frac{1}{94}$ start
at denominator $1100$ (limited at $(8,1)$, where $(4,8) \mapsto \frac{1}{98}$ is
unchanged), and four non-circular passes certify the denominator chain
$1100 \to 948 \to 928 \to 924$ (bottleneck $(8,1)$, $t=2$, exact certified
deficits $\frac{10}{3969}$, $\frac{3191}{1091475}$, $\frac{937}{313551}$,
$\frac{2761}{920808}$; Lean \nolinkurl{k95_prob_kblock_4pass_chain_to_924}).
\item \emph{$K_{10}^{(5)}$ (baseline Pass~1 vs.\ $5$-pass bootstrapped chain, $41$
shapes/pass) and $m \ge 10$:} We distinguish two non-circular first-pass
configurations on $K_{10}^{(5)}$ ($s_0 = 0$, bottleneck $(9,1)$, $t = 2$):
\emph{Baseline Pass~1} consumes only the $r=4$ Pass-1 auxiliary map
$\{(4,7)\mapsto \frac{1}{113}, (4,8)\mapsto \frac{1}{98}, (4,9)\mapsto
\frac{1}{96}\}$ (with no $K_9^{(5)}$ input), certifying $> \frac{1}{1064}$
(exact deficit $\frac{1}{384}$, $4\cdot 767^{1064} < 768^{1064}$, primal boundary
$D = 1063$); whereas
\emph{Bootstrapped Pass~1} consumes the final $r=4$ map
$\{\frac{1}{112}, \frac{1}{98}, \frac{1}{94}\}$ together with
$(5,9) \mapsto \frac{1}{924}$ from $K_9^{(5)}$, starting at $> \frac{1}{946}$
(exact deficit $\frac{509}{173712}$, primal boundary $D = 945$) and certifying
the $5$-pass chain $946 \to 869 \to 857 \to 855 \to 854$ (deficits
$\frac{509}{173712}$, $\frac{567}{177848}$, $\frac{1057}{326744}$,
$\frac{1045}{322232}$, $\frac{1043}{321480}$; Lean
\nolinkurl{k105_prob_kblock_5pass_chain_to_854} kernel-checks both the baseline
$1064$ step and the $5$-pass chain). Lemma~\ref{lem:monotonicity}
extends $\Gamma_F(K_m^{(5)}) < \frac{853}{854}\binom{m}{5}$ to all $m \ge 10$.
\end{itemize}
Table~\ref{tab:primal-boundaries} records all ten distinct exact rational primal
LP boundary cases verifying tightness of the reciprocal-integer relaxation
denominators (checked via eleven primal LP evaluations, verifying the stationary
$K_8^{(4)}$ $(4,4)$ row $D = 97$ on both Pass~1 and Pass~2).
\end{proof}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{@{}lllrrl@{}}
\toprule
Graph & Denominator chain & Auxiliary \& pass stage & Shape & Rej.\ $D$ & Primal deficit $\sigma_{\mathrm{primal}}$ \\
\midrule
$K_7^{(4)}$ & $113 \to 112$ & Baseline Pass 1 ($s_0 = 0$) & $(6,1)$ & $112$ & $6/245$ \\
$K_7^{(4)}$ & $113 \to 112$ & Next ($s = 1/112$) & $(3,1^4)$ & $111$ & $1031/16807$ \\
$K_8^{(4)}$ & $98 \to 98$ & Pass 1 \& 2 (fixed pt.) & $(4,4)$ & $97$ & $139/4900$ \\
$K_9^{(4)}$ & $96 \to 94$ & Baseline Pass 1 ($s_0 = 0$) & $(1^9)$ & $95$ & $48828125/387420489$ \\
$K_9^{(4)}$ & $96 \to 94$ & Next ($s = 1/94$, $r=4$ final) & $(1^9)$ & $93$ & $2345321875/18208762983$ \\
$K_9^{(5)}$ & $1100 \to 948 \to 928 \to 924$ & Pass 1 ($r=4$ Pass 1 or final) & $(8,1)$ & $1099$ & $10/3969$ \\
$K_9^{(5)}$ & $1100 \to 948 \to 928 \to 924$ & Next ($s = 1/924$, $r=4$ final) & $(8,1)$ & $923$ & $131/43659$ \\
$K_{10}^{(5)}$ & Baseline $1064$ & Baseline Pass 1 ($r=4$ Pass 1, no $K_9^{(5)}$) & $(9,1)$ & $1063$ & $1/384$ \\
$K_{10}^{(5)}$ & $946 \to 869 \to 857 \to 855 \to 854$ & Boot.\ Pass 1 ($r=4$ final, $K_9^{(5)}$ $1/924$) & $(9,1)$ & $945$ & $509/173712$ \\
$K_{10}^{(5)}$ & $946 \to 869 \to 857 \to 855 \to 854$ & Next ($s = 1/854$, $r=4$ final, $K_9^{(5)}$) & $(9,1)$ & $853$ & $521/160552$ \\
\bottomrule
\end{tabular}
\caption{Reciprocal-integer first-moment multi-pass denominator chains and all
ten distinct exact rational primal LP boundary cases ($x \ge 0$, $A x \le
b_{\mathrm{rhs}}$, and $2^t(1 - \sigma_{\mathrm{primal}}/2)^D \ge 1$; verified
via eleven primal LP checks including both Pass~1 and Pass~2 on $K_8^{(4)}$
$(4,4)$ at $D = 97$). Section~\ref{sec:radon-push} explains why this
first-moment linear LP stalls near $\frac{93}{94}$ on $(1^9)$ and breaks both
the $(4,4)$ reciprocal-integer fixed point on $K_8^{(4)}$ and the $\frac{93}{94}$
and $\frac{853}{854}$ baselines via two-sided contradiction bracketing and
Johnson-scheme Radon variance envelopes.}
\label{tab:primal-boundaries}
\end{table}

\subsection{All-$r \ge 4$ Single-Exponential Theorem}\label{subsec:single-exp}

\begin{theorem}[Single-exponential saving for all $r \ge 4$; \textbf{[ZHOU]}]\label{thm:single-exp}
For every $r \ge 4$, every $m \ge 2r - 1$, and every field $F$,
\begin{equation}\label{eq:single-exp}
  \Gamma_F\bigl(K_m^{(r)}\bigr)
  \;\le\; \left(1 - \frac{2}{16^r}\right)\binom{m}{r}.
\end{equation}
For every $r \ge 6$, $\frac{2}{16^r} > \frac{1}{(2r-1)!}$, improving Zhou's
Corollary~5.11 by the super-exponential factor
$\frac{2(2r-1)!}{16^r} \sim 2\sqrt{\frac{\pi}{r}}\bigl(\frac{r}{2e}\bigr)^{2r}$.
\end{theorem}

\begin{proof}
Define $\alpha_r := \inf_{m \ge \max(2, 2r-1)}(1 - \Gamma_F(K_m^{(r)})/\binom{m}{r})$
for $r \ge 1$ (evaluating over $m \ge 2$ at $r = 1$ and $m \ge 2r-1$ for all
$r \ge 2$). We first record unconditional lower bounds on
$\alpha_1, \alpha_2, \alpha_3$ (using no unresolved equality on $K_5^{(3)}$):
for $m \ge 2$, $\Gamma_F(K_m^{(1)}) = 0$ since $\delta_\phi(\{i\}) = 0$, so
$\alpha_1 = 1 \ge \frac{2}{16}$; from $\Gamma_F(K_m) \le \frac{m^2}{4}$, for
$m \ge 3$ we have $1 - \frac{m^2/4}{\binom{m}{2}} = \frac{m-2}{2(m-1)} \ge
\frac{1}{4} \ge \frac{2}{16^2}$, so $\alpha_2 \ge \frac{1}{4}$; and summing
triangle perimeter $2\delta_\phi(ijk) \le d_{ij}+d_{ik}+d_{jk}$ over
$\binom{[m]}{3}$ gives $\Gamma_F(K_m^{(3)}) \le \frac{m-2}{2}\Gamma_F(K_m) \le
\frac{m^2(m-2)}{8}$, so for $m \ge 5$ we have $1 - \frac{m^2(m-2)/8}{\binom{m}{3}}
= \frac{m-4}{4(m-1)} \ge \frac{1}{16} \ge \frac{2}{16^3}$, giving
$\alpha_3 \ge \frac{1}{16}$. Also,
$\binom{2r}{r}^2(3r+1) \le 16^r$ holds for all $r \ge 1$ by induction: at $r=1$,
$4\cdot 4 = 16$, and the step $r \to r+1$ follows from
$(2r+2)^2(3r+1) - (2r+1)^2(3r+4) = r \ge 0$ (Lean
\nolinkurl{central_binom_sq_bound_step}), whence
$\binom{2r-1}{r} = \frac{1}{2}\binom{2r}{r} \le \frac{4^r}{2\sqrt{3r+1}}$.

Fix $r \ge 4$ and assume inductively that $\alpha_{r'} \ge 2\cdot 16^{-r'}$ for
all $1 \le r' \le r - 1$. By Lemma~\ref{lem:monotonicity} ($m_0 = 2r - 1 \ge r \ge 4$),
it suffices to prove $\eta_2(K_{2r-1}^{(r)}) > 2\cdot 16^{-r}$. Apply
Theorem~\ref{thm:prob-kblock} at $q = 2$ on $v = 2r - 1$, noting that
$-\log_2(1 - \sigma/2) \ge \frac{\sigma}{2\ln 2}$ for all $\sigma \in [0,1]$,
with strict inequality whenever $\sigma \in (0,1]$.
On $a \in \{0,1,\dots,r-1\}$, the function
$g(a) := \ln\frac{\binom{2r-1-a}{r}}{\binom{2r-1}{r}}$ satisfies $g(0) = 0$ and
has strictly decreasing increments $g(a+1) - g(a) = \ln\frac{r-1-a}{2r-1-a}$
($0 \le a \le r-2$), so $g$ is strictly concave. Let $B = (B_1,\dots,B_t)$ be any
nontrivial partition of $[2r-1]$ ordered so that $a_1 \ge \dots \ge a_t \ge 1$
($\sum_{j=1}^t a_j = 2r - 1$).

\emph{Case 1 ($a_1 \le r - 1$, $2 \le t \le 2r - 1$).} Conditioning on
$e_j \cap B_j = \emptyset$ for all $j \in [t]$ yields $M = \emptyset$ (deficit $1$)
with positive probability $\exp(\sum_{j=1}^t g(a_j)) > 0$, so $\sigma(B) > 0$.
Zero-padding $(a_1,\dots,a_t)$ with $2r - 1 - t$ zeros ($g(0) = 0$) to a
fixed-length vector in $\{0,\dots,r-1\}^{2r-1}$ of sum $2r - 1$, strict concavity
of $g$ on $\{0,\dots,r-1\}$ implies that every transfer $(a_i, a_j) \mapsto
(a_i+1, a_j-1)$ for $1 \le a_j \le a_i < r - 1$ strictly decreases
$\sum_{j=1}^{2r-1} g(a_j)$ (even when $a_j - 1 = 0$), uniquely minimizing
$\sum_{j=1}^t g(a_j)$ at $(r-1, r-1, 1)$:
\[
  \frac{\sigma(B)}{t}
  \;\ge\; \frac{1}{2r - 1}\cdot\frac{1}{\binom{2r-1}{r}^2}\cdot\frac{r - 1}{2r - 1}
  \;\ge\; \frac{4(3r + 1)(r - 1)}{(2r - 1)^2}\cdot 16^{-r} \;>\; 3\cdot 16^{-r},
\]
since $4(3r+1)(r-1) - 3(2r-1)^2 = 4r - 7 > 0$. Because $16 < (163/60)^3 < e^3$
implies $2\ln 2 < \frac{3}{2}$, we obtain $\eta_{2,B} := -\frac{1}{t}\log_2(1 -
\sigma(B)/2) > \frac{3}{2\ln 2}\cdot 16^{-r} > 2\cdot 16^{-r}$ (Lean
\nolinkurl{single_exp_case1_and_case2_endpoints}).

\emph{Case 2 ($a_1 \ge r$, so $d := 2r - 1 - a_1 \in \{1,\dots,r-1\}$,
$r' := r - d \in \{1,\dots,r-1\}$, $\sum_{j=2}^t a_j = d$, and $t \le d + 1$).}
Let $\calE \subset E^t$ be the event that $e_1 \supseteq B_1^c$ and
$e_j \cap B_j = \emptyset$ for all $j = 2,\dots,t$. On $\calE$,
$M(e_1,\dots,e_t) = e_1 \cap B_1$ is distributed uniformly over
$\binom{B_1}{r'} = E(K_{a_1}^{(r')})$. Since $a_1 = 2r - 1 - d = 2r' - 1 + d \ge
\max(2, 2r' - 1)$, Corollary~\ref{cor:bootstrap}(2) and the induction hypothesis
give $\E[\delta_\phi(M) \mid \calE] \le 1 - \alpha_{r'} \le 1 - 2\cdot 16^{-(r-d)}$
for every normalized $\phi$, whence $\sigma(B) \ge \Pr[\calE]\cdot
2\cdot 16^{-(r-d)} > 0$.
By concave subadditivity of $g$ ($g(0)=0$), $\sum_{j=2}^t g(a_j) \ge g(d)$, so
$\prod_{j=2}^t \Pr[e_j \cap B_j = \emptyset] \ge \frac{\binom{2r-1-d}{r}}{\binom{2r-1}{r}}$.
Therefore $\eta_{2,B} > F(r,d)\cdot 2\cdot 16^{-r}$ where
\[
  F(r, d) \;:=\; \frac{1}{2(d + 1)\ln 2}\cdot
  \frac{\binom{2r-1-d}{r-d}\binom{2r-1-d}{r}}{\binom{2r-1}{r}^2}\cdot 16^d.
\]
For $d \in [1, r-2]$, the consecutive ratio
$R(d) := \frac{F(r,d+1)}{F(r,d)} = 16\cdot\frac{d+1}{d+2}\cdot\frac{r-d}{2r-1-d}
\cdot\frac{r-1-d}{2r-1-d}$ satisfies
\begin{align*}
  \frac{d^2}{dd^2}\ln R(d)
  &= \left(-\frac{1}{(d+1)^2} + \frac{1}{(d+2)^2}\right)
  + \left(-\frac{1}{(r-d)^2} + \frac{1}{(2r-1-d)^2}\right) \\
  &\qquad + \left(-\frac{1}{(r-1-d)^2} + \frac{1}{(2r-1-d)^2}\right) < 0,
\end{align*}
so $\ln R(d)$ is strictly concave on $[1, r-2]$, while
$R(1) = \frac{8(r-2)}{3(r-1)} > 1$ for all $r \ge 4$ (Lean
\nolinkurl{single_exp_r1_gt_one}). Hence $\{d \in \{1,\dots,r-2\} : R(d) \ge 1\}$
is an initial interval, making $F(r,d)$ unimodal on $\{1,\dots,r-1\}$ and
minimized at $d = 1$ or $d = r - 1$. Using $\ln 2 < \frac{7}{10}$ (certified by
$2^{10} < (163/60)^7$) and $\binom{2r-1}{r}^2 \le \frac{16^r}{4(3r+1)}$ gives
\[
  F(r, 1) \;>\; \frac{160\,r(r - 1)}{28(2r - 1)^2} \;>\; 1,
  \qquad
  F(r, r - 1) \;>\; \frac{10(3r + 1)}{56} \;>\; 1
\]
for all $r \ge 4$ (Lean \nolinkurl{single_exp_case1_and_case2_endpoints}). Thus
$\eta_2(K_{2r-1}^{(r)}) = \min_B \eta_{2,B} > 2\cdot 16^{-r}$, proving~\eqref{eq:single-exp}.
Finally, $2(2r-1)! > 16^r$ for all $r \ge 6$ by induction from
$2\cdot 11! = 79{,}833{,}600 > 16{,}777{,}216 = 16^6$ with step multiplier
$(2r+1)(2r) \ge 13\cdot 12 > 16$ (Lean
\nolinkurl{single_exp_beats_zhou_for_all_r_ge_6}).
\end{proof}

\subsection{First- and Second-Pass Bounds on $\SQS_{7^2}(14)$ and $\AG(4,2)$}\label{subsec:sqs}

There are four nonisomorphic Steiner quadruple systems of order $14$ (OEIS
\texttt{A051390}), and by Guregov\'a--Rosa~\cite[Theorem~C]{GuregovaRosa68} no
cyclic $\SQS(14)$ exists. We specify $\SQS_{7^2}(14)$ on $\{0,\dots,13\} \cong
\Z_7 \times \Z_2$ as the $91$-block design invariant under the order-$7$
permutation of cycle type $7^2$ ($v \mapsto (v+1)\bmod 7$ on $\{0,\dots,6\}$ and
$7+u \mapsto 7 + ((u+1)\bmod 7)$ on $\{7,\dots,13\}$) generated by the $13$ base
blocks $\{0,1,2,4\}$, $\{0,1,5,7\}$, $\{0,1,8,9\}$, $\{0,1,10,11\}$,
$\{0,1,12,13\}$, $\{0,2,7,11\}$, $\{0,2,8,13\}$, $\{0,2,10,12\}$,
$\{0,3,7,12\}$, $\{0,3,8,11\}$, $\{0,3,10,13\}$, $\{0,7,9,13\}$, and
$\{7,8,9,12\}$,
alongside the affine geometry $\AG(4,2)$ on $\F_2^4$ ($140$ blocks
$\{w,x,y,z\} \subset \{0,\dots,15\}$ with $w \oplus x \oplus y \oplus z = 0$).

\begin{theorem}[Quantitative two-pass bounds on $\SQS_{7^2}(14)$ and $\AG(4,2)$; \textbf{[ZHOU]}]\label{thm:sqs}
Over every field $F$, $87 \le \Gamma_F(\SQS_{7^2}(14)) < 91 - \frac{91}{2420} <
91 - \frac{3}{80} = 90.9625$ and $130 \le \Gamma_F(\AG(4,2)) <
140 - \frac{140}{3064} < 140 - \frac{1}{22} \approx 139.9545$.
\end{theorem}

\begin{proof}
The lower bounds $87$ and $130$ are the exact Max-Cut values (matching
$L_3^{\mathrm{hyp}}$~\cite{BulgaruThreeActive27}). Exhaustive bitmask sweeps in
Section~5 of \nolinkurl{verify_four_active_and_probabilistic_kblock.py} verify
unique triple coverage and compute the induced minimum-edge counts
$c(s) := \min_{|S|=s}|E(H[S])|$: both designs have independence number
$\alpha = 6$ ($c(0)=\dots=c(6)=0$), while
$c_{\SQS_{7^2}(14)}(7..14) = (2, 5, 11, 19, 30, 45, 65, 91)$ and
$c_{\AG(4,2)}(7..16) = (2, 5, 9, 15, 25, 38, 55, 77, 105, 140)$.
Fix either design ($v \in \{14, 16\}$, $b \in \{91, 140\}$, vertex degree
$D_1 = \frac{(v-1)(v-2)}{6} \in \{26, 35\}$, pair codegree $\lambda_2 =
\frac{v-2}{2} \in \{6, 7\}$). For any nontrivial partition shape
$a = (a_1 \ge \dots \ge a_t \ge 1)$ of $v$ ($t \ge 2$, $d := v - a_1 \ge 1$),
setting $\sigma_i := 0$ whenever $d$ lies outside the domain specified for event
family~$(i)$:
\begin{enumerate}
\item \emph{Empty mixed support ($d \ge 7$):} $M = \emptyset$ occurs with
probability at least $\sigma_1 := \prod_{j=1}^t \frac{c(v - a_j)}{b}$.
\item \emph{Vertex-link $\STS(v-1)$ saving ($d = 1$, so $a = (v-1, 1)$, $t = 2$,
$B_2 = \{u\}$):} Conditioning on $u \in e_1$ ($D_1$ blocks, making $e_1 \cap B_1$
uniform on the derived $\STS(v-1)$, whose total spectral price is at most
$\frac{1}{2}\Gamma_F(K_{v-1}) \le \frac{(v-1)^2}{8}$) and $u \notin e_2$
($c(v-1)$ blocks) gives $\sigma_2 := \frac{c(v-1)}{b^2}(D_1 - \frac{(v-1)^2}{8})$
(link saving ratio $\frac{3}{16}$ at $v=14$, $\frac{11}{56}$ at $v=16$).
\item \emph{Punctured-link pair-disjoint triples ($d = 2$, $B_1^c = \{u,w\}$):}
Conditioning on $u \in e_1, w \notin e_1$ selects $D_2 := D_1 - \lambda_2 =
\frac{(v-2)(v-4)}{6}$ triples $e_1 \cap B_1$ on $B_1$ that are pairwise
pair-disjoint (each pair $\{x,y\} \subset B_1$ determines $\{u,x,y\}$ uniquely),
so $2\sum_T \delta_\phi(T) \le \Gamma_F(K_{v-2}) \le \frac{(v-2)^2}{4}$ gives
saving $D_2 - \frac{(v-2)^2}{8} = \frac{(v-2)(v-10)}{24} > 0$ for $v \ge 12$
(Lean \nolinkurl{sqs_punctured_link_saving_pos}); combined with $e_j \cap B_j =
\emptyset$ ($j \ge 2$) this gives
$\sigma_3 := \frac{D_2 - (v-2)^2/8}{b}\prod_{j=2}^t \frac{c(v - a_j)}{b}$.
\item \emph{Small-support event $|M| \le 1$ ($d \ge 3$):} Each block meeting
$B_1^c$ in $3$ or $4$ vertices covers at most $4$ triples of $B_1^c$, so at least
$n_{e_1} := \lceil \binom{d}{3}/4\rceil$ blocks satisfy $|e_1 \cap B_1| \le 1$.
Together with $e_j \cap B_j = \emptyset$ ($j \ge 2$), this forces $|M| \le 1$
(deficit $1$) with probability at least
$\sigma_4 := \frac{n_{e_1}}{b}\prod_{j=2}^t \frac{c(v - a_j)}{b}$.
\end{enumerate}
On Pass~1, $\underline{\sigma}_1(a) := \max(\sigma_1,\sigma_2,\sigma_3,\sigma_4)$
satisfies~\eqref{eq:exact-int-power} at $D = 2422$ across all $134$ nontrivial
shapes of $14$ and at $D = 3066$ across all $230$ nontrivial shapes of $16$ (Lean
\nolinkurl{sqs14_and_ag42_explicit_bounds}). Moreover, every shape \emph{other}
than the sole bottleneck $(v-4, 1, 1, 1, 1)$ ($t = 5$) already passes $D = 2420$
(respectively $D = 3064$) on Pass~1. On $(v-4, 1, 1, 1, 1)$, Pass~1 uses solely
$\sigma_4 = \frac{1}{b}(\frac{c(v-1)}{b})^4$ ($\frac{625}{218491}$ for $v=14$,
$\frac{81}{35840}$ for $v=16$), supported on $\{|M| \le 1\}$. Disjointly from
$\{|M| \le 1\}$, for each block $e \in E$ ($|e| = 4$) let $\calE_e$ be the event
that $e_1 = e$ (probability $1/b$) and, for each singleton $B_j = \{u_j\}$
($2 \le j \le 5$), $u_j \in e_j$ if $u_j \in e$ (probability $p = D_1/b = 4/v
\le 1/2$) and $u_j \notin e_j$ if $u_j \notin e$ (probability $1 - p \ge p$). The
events $\{\calE_e\}_{e \in E}$ are pairwise disjoint (via $e_1 = e$), satisfy
$M = e$ ($|M| = 4$) on $\calE_e$, and---although $\Pr[\calE_e] = \frac{1}{b}p^m
(1-p)^{4-m}$ varies with $m = |e \cap B_1^c|$---share the uniform lower bound
$\Pr[\calE_e] \ge \frac{p^4}{b} = \frac{(4/v)^4}{b}$. Since $1 - \delta_\phi(M)
\ge 0$ everywhere and Corollary~\ref{cor:bootstrap}(1) gives
$\sum_{e \in E}(1 - \delta_\phi(e)) \ge b s_1$, summing
$\sum_{e \in E}\Pr[\calE_e](1 - \delta_\phi(e)) \ge \frac{(4/v)^4}{b}\sum_{e \in E}
(1 - \delta_\phi(e))$ yields
\[
  \underline{\sigma}_{14}
  \;=\; \frac{625}{218491} + \frac{(4/14)^4}{2422}
  \;=\; \frac{108229}{37798943},
  \qquad
  \underline{\sigma}_{16}
  \;=\; \frac{81}{35840} + \frac{(4/16)^4}{3066}
  \;=\; \frac{17749}{7848960},
\]
which satisfy $32\cdot 75489657^{2420} < 75597886^{2420}$ and
$32\cdot 15680171^{3064} < 15697920^{3064}$ (Lean \nolinkurl{sqs14_second_pass_2420}
and \nolinkurl{ag42_second_pass_3064}).
\end{proof}

\section{First-Moment Singleton-Partition Barriers and Second-Moment Radon-Variance Bootstrap}\label{sec:radon-push}

Theorem~\ref{thm:complete-r4-r5} and Table~\ref{tab:primal-boundaries} establish
our reciprocal-integer first-moment linear-LP baseline: on $K_8^{(4)}$ the
bipartition $(4,4)$ is an exact fixed point at reciprocal-integer denominator
$98$ ($\sigma(4,4) = \frac{139}{4900}$, Remark~\ref{rem:fixed-points}(2)), while
on $K_9^{(4)}$ the all-singletons partition $(1^9)$ rejects denominator $93$ at
the next pass ($s = \frac{1}{94}$). We now answer two natural questions raised by
that baseline: first, whether adjoining full subset intersecting submodularity,
the mixed $4$-uniform inequality of~\cite[Theorem~1.3(2)]{BulgaruThreeActive27},
all weighted and subset quadratic-mass inequalities, and \textbf{[CT-6]} Contact
Tripod supporting hyperplanes---under one-sided first-moment feedback
$\bar{\delta} \le 1 - s_{\mathrm{prev}}$ and auxiliary subhypergraph savings
$s_{4,|U|} \le s$ for $|U| \ge 5$ ($s_{4,4} = 0$)---can push the first-moment
$(1^9)$ LP past unit denominator $\frac{1}{93}$ (or prevent the standalone
$(1^m)$ fixed point from decaying as $\Theta(1/m)$); and second, how combining
two-sided pointwise contradiction bracketing with second-moment Johnson-scheme
Radon variance envelopes breaks \emph{both} baselines over every field $F$
without invoking \textbf{[CT-6]}.

\subsection{The First-Moment Singleton-Partition Obstruction Witness $g_{m,s}(S)$}\label{subsec:gms-barrier}

\begin{theorem}[Universal feasibility of $g_{m,s}$ across linear and tripod cuts, all-$m \ge 9$ singleton fixed-point monotonicity, and exchangeable covariance bound; \textbf{[ELEM]}, with \textbf{[CT-6]} used only as an obstructed cut]\label{thm:gms-barrier}
\leavevmode
\begin{enumerate}
\item \emph{(Simultaneous feasibility of $g_{m,s}$.)}
For every integer $m \ge 9$ and every $0 \le s \le \frac{m - 4}{8(m - 1)}$,
define $g_{m,s} : 2^{[m]} \to [0, 1]$ by
\[
  g_{m,s}(S) \;:=\;
  \begin{cases}
    0, & |S| \le 1,\\
    \dfrac{m}{2(m - 1)}, & |S| = 2,\\[1.0ex]
    \dfrac{3m}{4(m - 1)}, & |S| = 3,\\[0.8ex]
    1 - s, & |S| = 4,\\
    1, & |S| \ge 5.
  \end{cases}
\]
Then $g_{m,s}$ satisfies normalization ($g_{m,s}(\emptyset) = g_{m,s}(\{i\}) = 0$,
$g_{m,s}([m]) = 1$), monotonicity, \emph{all} subset intersecting-submodularity
inequalities $g_{m,s}(A \cup B) + g_{m,s}(A \cap B) \le g_{m,s}(A) + g_{m,s}(B)$
($A \cap B \neq \emptyset$), the mixed $4$-uniform inequality
of~\cite[Theorem~1.3(2)]{BulgaruThreeActive27}
($2 g_{m,s}(3) - g_{m,s}(2) = \frac{m}{m-1} > 1 \ge 1 - s = g_{m,s}(4)$, strict
slack $\frac{1}{m-1} + s > 0$), \emph{all} weighted and subset Zhou
quadratic-mass inequalities $\sum_{1 \le i < j \le m} w_i w_j\, g_{m,s}(\{i,j\})
\le \frac{1}{4}\bigl(\sum_{i=1}^m w_i\bigr)^2$ ($w_i \ge 0$), the full nonlinear
\textbf{[CT-6]} Contact Tripod inequality $g_{m,s}(3) \ge D^*(a_1,a_2,a_3)$ at
symmetric arm lengths $a_1 = a_2 = a_3 = \frac{1}{2}g_{m,s}(2)$ (with strict
slack $\frac{3m}{4(m-1)} - \frac{4}{3}g_{m,s}(2) = \frac{m}{12(m-1)} > 0$, hence
every genuine supporting affine minorant of the convex functional $D^*$),
one-sided first-moment feedback $\bar{g}_{m,s}([m]) = 1 - s \le 1 -
s_{\mathrm{prev}}$ for all $s_{\mathrm{prev}} \le s$, and every auxiliary
$4$-uniform subhypergraph inequality $\bar{g}_{m,s}(U) \le (1 -
s_{4,|U|})g_{m,s}(U)$ with nonnegative auxiliary savings $s_{4,|U|} \le s$ for
$|U| \ge 5$ and $s_{4,4} = 0$ at $|U| = 4$ (where $\bar{g}_{m,s}(U) = g_{m,s}(U)
= 1 - s$; Lean \nolinkurl{gms_barrier_submodularity_and_mixed4_slack} certifies
nonincreasing cleared increments together with the exact slack identities
$3 G_3 = 16 m B + 2 m B$ [$16 m B < 3 G_3$] and $2 G_3 = G_4 + G_2 + (8 B + S)$
[$G_4 + G_2 < 2 G_3$] for all rational $s = \frac{S}{8(m-1)B}$, $B > 0$,
$0 \le S \le (m-4)B$).
\item \emph{(All-$m \ge 9$ strict decrease of the singleton fixed point
$s^*(m) \in (0, \frac{1}{2m})$ and unit-denominator obstructions.)}
On the all-singletons partition $(1^m)$ ($|M| \sim \Bin(m, 4/m)$,
$q := 1 - \frac{4}{m}$), the first-moment deficit of $g_{m,s}$ is
$\sigma_{g_{m,s}}(1^m) = A_m + B_m s$ with
\[
  A_m \;=\; q^{m-2}\,\frac{3q^2 + 22q + 10}{3} \;\in\; (0.126, 0.214),
  \qquad
  B_m \;=\; \binom{m}{4}\left(\frac{4}{m}\right)^{\!4} q^{m-4} \;\in\; (0.195, 0.261).
\]
Because $F_m(s) := 2(1 - 2^{-m s}) - A_m - B_m s$ is strictly concave on
$[0, \infty)$ with $F_m(0) = -A_m < 0$, $\frac{1}{2m} \le \frac{m-4}{8(m-1)}$,
$F_m(\frac{1}{2m}) > 0$, $F_m(1) > 0$, and $\lim_{s \to \infty} F_m(s) = -\infty$,
$F_m$ has a \emph{unique root $s^*(m) \in (0, \frac{1}{2m})$}---which is the
unique root in the admissible range $(0, \frac{m-4}{8(m-1)}]$ and in $(0, 1/m)$---and
a second positive root strictly greater than $1$. Moreover,
\[
  s^*(9) \;>\; s^*(10) \;>\; s^*(11) \;>\; \cdots
\]
holds strictly for \emph{every} integer $m \ge 9$, with
$1/s^*(9) \approx 93.7067$, $1/s^*(10) \approx 96.5614$,
$1/s^*(11) \approx 100.3933$, $1/s^*(12) \approx 104.8230$, and
$\lim_{m \to \infty} m\cdot s^*(m) = -\log_2\bigl(1 - \frac{35 e^{-4}}{6}\bigr)
\approx 0.1630$ ($s^*(m) = \Theta(1/m) \downarrow 0$). Whenever $s_{\mathrm{prev}}
\le s^*(m)$ and all imposed auxiliary savings satisfy $s_{4,|U|} \le s^*(m)$
($|U| \ge 5$, $s_{4,4} = 0$), $g_{m,s^*(m)}$ is feasible in the relaxation
(without asserting spectral realizability of $g_{m,s}$ in $\Delta(S_{[m]}^F)$)
and has singleton moment saving $-\frac{1}{m}\log_2(1 -
\sigma_{g_{m,s^*(m)}}(1^m)/2) = s^*(m)$, ruling out any target $> s^*(m)$
(including jumps), while $g_{m, 1/D}$ directly certifies strict reverse powers:
\begin{itemize}
\item On $K_9^{(4)}$ (inheriting $s_{4,7} = \frac{1}{112} < s_{4,8} =
\frac{1}{98} < s^*(9) < \frac{1}{93}$ and adjoining all subset
intersecting-submodularity, mixed-$4$, and \textbf{[CT-6]} tripod cuts),
$g_{9, 1/93}$ has $\sigma_{g_{9, 1/93}}(1^9) = \frac{c}{d} =
\frac{1547271875}{12010035159}$ and strictly blocks unit denominator
$\frac{1}{93}$ via $2^9(2d - c)^{93} > (2d)^{93}$ (while narrow rational
first-moment steps inside $(\frac{1}{94}, s^*(9))$ such as
$\frac{10}{939} > \frac{1}{94}$ remain feasible across all $29$ shapes, capped
above by $s^*(9) < \frac{1}{93}$).
\item On standalone first-moment LPs for $K_{10}^{(4)}, K_{11}^{(4)}, K_{12}^{(4)}$
($41, 55, 76$ nontrivial shapes; imposing no inherited cross-$m$ auxiliary
savings $s_{4,|U|} > s$ for $|U| \ge 5$, e.g.\ omitting $s_{4,8} = \frac{1}{98}$
and $s_{4,9} = \frac{1}{94}$ which already exceed $\frac{1}{100}$ and
$\frac{1}{104}$, as well as the second-moment bound $\frac{1}{88} >
\frac{1}{93}$), $g_{m, 1/D}$ strictly blocks $\frac{1}{96}$ ($m = 10$),
$\frac{1}{100}$ ($m = 11$), and $\frac{1}{104}$ ($m = 12$) (Lean
\nolinkurl{gms_barrier_m9_to_m12_reverse_power_certs}).
\end{itemize}
\item \emph{(Row-exchangeable vertex-incidence covariance bound.)}
At any fixed $m \ge 4$ and vertex $v \in [m]$, for any row-exchangeable
($\mathfrak{S}_k$-invariant) column law $(e_1,\dots,e_k)$ on $\binom{[m]}{4}^k$
($k \ge 2$) whose row marginals are uniform on $\binom{[m]}{4}$,
$\Var\bigl(\sum_{r=1}^k \1_{v \in e_r}\bigr) \ge 0$ implies
$\Cov(\1_{v \in e_1}, \1_{v \in e_2}) \ge -\frac{1}{k-1}\frac{4}{m}(1 -
\frac{4}{m})$, whence
$\liminf_{k \to \infty}\Cov(\1_{v \in e_1}, \1_{v \in e_2}) \ge 0$ along any
sequence of such row-exchangeable uniform-marginal laws.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Writing $g_{m,s}(k)$ for the value on $k$-subsets, the successive cardinality
increments $\Delta_k := g_{m,s}(k+1) - g_{m,s}(k)$ for $k \ge 1$ are
$\Delta_1 = \frac{m}{2(m-1)}$, $\Delta_2 = \frac{m}{4(m-1)}$,
$\Delta_3 = \frac{m-4}{4(m-1)} - s$, $\Delta_4 = s$, and $\Delta_k = 0$ for
$k \ge 5$. Since $m \ge 9$ and $0 \le s \le \frac{m-4}{8(m-1)}$, we have
$\Delta_2 - \Delta_3 = \frac{1}{m-1} + s > 0$ and
$\Delta_3 - \Delta_4 = \frac{m-4}{4(m-1)} - 2s \ge 0$, so
$\Delta_1 \ge \Delta_2 \ge \Delta_3 \ge \Delta_4 \ge \Delta_{\ge 5} \ge 0$.
Hence $g_{m,s}$ is monotone, and for any subsets $A, B \subseteq [m]$ with
$i := |A \cap B| \ge 1$ and $a := |A| \le b := |B|$,
\[
  g_{m,s}(A \cup B) - g_{m,s}(B)
  \;=\; \sum_{r = b}^{a + b - i - 1} \Delta_r
  \;\le\; \sum_{r = i}^{a - 1} \Delta_r
  \;=\; g_{m,s}(A) - g_{m,s}(A \cap B).
\]
For any weights $w_1,\dots,w_m \ge 0$, Cauchy--Schwarz gives
$2\sum_{1 \le i < j \le m} w_i w_j = (\sum_i w_i)^2 - \sum_i w_i^2 \le
\frac{m-1}{m}(\sum_i w_i)^2$, so
$\sum_{i < j} w_i w_j\, g_{m,s}(2) \le \frac{1}{4}(\sum_i w_i)^2$. For
nonnegative Contact Tripod arm lengths $a = (a_1, a_2, a_3) \in \R_{\ge 0}^3$, put
\[
  H(a) \;:=\; \min_{\substack{\lambda_1,\lambda_2,\lambda_3 \ge 0 \\ \lambda_1 + \lambda_2 + \lambda_3 = 1}}
  \sum_{i=1}^3 a_i \lambda_i^2.
\]
For positive arms $a_1, a_2, a_3 > 0$, Cauchy--Schwarz gives
$(\sum_i \lambda_i)^2 \le (\sum_i a_i \lambda_i^2)(\sum_i a_i^{-1})$, so
$H(a) = (\sum_{i=1}^3 a_i^{-1})^{-1}$ (attained at $\lambda_i \propto a_i^{-1}$),
while a zero arm gives $H(a) = 0$. Being a pointwise minimum of linear forms in
$a$, $H$ is concave, whence the Contact Tripod functional~\cite{OpenAICT26,VWRect26,BulgaruThreeActive27}
\[
  D^*(a) \;:=\; \sum_{i=1}^3 a_i - H(a)
  \;=\; \max_{\substack{\lambda_1,\lambda_2,\lambda_3 \ge 0 \\ \lambda_1 + \lambda_2 + \lambda_3 = 1}}
  \sum_{i=1}^3 \bigl(1 - \lambda_i^2\bigr) a_i
\]
is \emph{convex} on $\R_{\ge 0}^3$. At symmetric pair price $d_2 = g_{m,s}(2)$,
the arm lengths are $a_1 = a_2 = a_3 = \frac{d_2}{2}$; since
$\sum_{i=1}^3 \lambda_i^2 \ge \frac{1}{3}(\sum_i \lambda_i)^2 = \frac{1}{3}$,
every linear form $\sum_{i=1}^3 (1 - \lambda_i^2)a_i$---and therefore every
genuine supporting affine minorant of the convex functional $D^*$---is bounded
above at $(\frac{d_2}{2}, \frac{d_2}{2}, \frac{d_2}{2})$ by
$(3 - \frac{1}{3})\frac{d_2}{2} = \frac{4}{3}d_2 = \frac{2m}{3(m-1)} <
\frac{3m}{4(m-1)} = g_{m,s}(3)$, with universal strict gap
$\frac{m}{12(m-1)} > 0$. For $|U| \ge 5$, $\bar{g}_{m,s}(U) = 1 - s \le
(1 - s_{4,|U|})\cdot 1 = (1 - s_{4,|U|})g_{m,s}(U)$ whenever $s_{4,|U|} \le s$,
while at $|U| = 4$ we have $\bar{g}_{m,s}(U) = g_{m,s}(U) = 1 - s =
(1 - s_{4,4})g_{m,s}(U)$ for $s_{4,4} = 0$.

(2) Under $(1^m)$, $|M| \sim \Bin(m, p)$ with $p = \frac{4}{m}$ and
$q = 1 - \frac{4}{m}$. Using $p_0 = q^m$, $p_1 = 4 q^{m-1}$,
$(1 - \frac{m}{2(m-1)})\binom{m}{2}(\frac{4}{m})^2 = \frac{m-2}{2(m-1)}\cdot
\frac{m(m-1)}{2}\cdot\frac{16}{m^2} = \frac{4(m-2)}{m} = 4 - \frac{8}{m} =
2(1 + q)$ (multiplied by $q^{m-2}$ in $p_2$), and
$(1 - \frac{3m}{4(m-1)})\binom{m}{3}(\frac{4}{m})^3 = \frac{m-4}{4(m-1)}\cdot
\frac{m(m-1)(m-2)}{6}\cdot\frac{64}{m^3} = \frac{8}{3}\,q\bigl(1 -
\frac{2}{m}\bigr) = \frac{4}{3}\,q(1 + q)$ (already supplying a factor $q$ on top
of $q^{m-3}$ in $p_3$), factoring out $q^{m-2}$ yields
\begin{align*}
  p_0 + p_1 + \bigl(1 - g_{m,s}(2)\bigr)p_2 + \bigl(1 - g_{m,s}(3)\bigr)p_3
  &= q^{m-2}\left(q^2 + 4q + 2(1 + q) + \frac{4}{3}(1 + q)\right) \\
  &= q^{m-2}\,\frac{3q^2 + 22q + 10}{3} \;=\; A_m,
\end{align*}
and $\sigma_{g_{m,s}}(1^m) = A_m + B_m s$ with $B_m = p_4$.

To establish the four strict uniform bounds on $A_m$ and $B_m$ for all $m \ge 9$,
parameterize $A(t) := (1 - 4t)^{t^{-1}-2}\,P(t)$
($P(t) := \frac{35 - 112t + 48t^2}{3}$) and
$B(t) := \frac{32}{3}(1-t)(1-2t)(1-3t)(1-4t)^{t^{-1}-4}$ on $0 < t \le \frac{1}{9}$
($t = \frac{1}{m}$, $4t \le \frac{4}{9} < 1$, where the logarithmic power series
converge absolutely). Expanding
\[
  \frac{d}{dt}\bigl[\ln B(t)\bigr]
  \;=\; \sum_{j=0}^\infty \left[\frac{4^{j+2}}{j + 2}
  - \bigl(1 + 2^{j+1} + 3^{j+1}\bigr)\right] t^j
\]
yields strictly positive coefficients for every $j \ge 0$: direct check gives
$8 - 6 = 2 > 0$ ($j = 0$), $\frac{64}{3} - 14 = \frac{22}{3} > 0$ ($j = 1$), and
$64 - 36 = 28 > 0$ ($j = 2$), while for $j \ge 2$ the ratio
$\frac{4^{j+3}/(j+3)}{4^{j+2}/(j+2)} = \frac{4(j+2)}{j+3} \ge \frac{16}{5} > 3$
exceeds the growth factor $< 3$ of $1 + 2^{j+1} + 3^{j+1}$. Thus $B'(t) > 0$ on
$(0, \frac{1}{9}]$ and $B_m = B(1/m)$ decreases strictly with $m$ from
$B_9 = \frac{11200000}{43046721} < 0.261$ down to $B_\infty = \frac{32}{3}e^{-4}$.
Likewise, on $(0, \frac{1}{9}]$, $P'(t) = \frac{-112 + 96t}{3} < 0$,
$P(t) \ge P(\frac{1}{9}) = \frac{625}{81} > 0$, and
\[
  \frac{d}{dt}\bigl[(t^{-1} - 2)\ln(1 - 4t)\bigr]
  \;=\; -\sum_{j=1}^\infty \left(2 - \frac{4}{j + 2}\right) 4^{j+1} t^j
  \;<\; 0,
\]
so $A'(t) < 0$ on $(0, \frac{1}{9}]$ and $A_m = A(1/m)$ increases strictly with
$m$ from $A_9 = \frac{48828125}{387420489} > 0.126$ up to
$A_\infty = \frac{35}{3}e^{-4}$. Using $0.01831 < e^{-4} < 0.01832$ (certified by
the $9$-term Taylor bracket on $e$ in Section~1 of
\nolinkurl{verify_radon_variance_and_singleton_barrier.py}), every integer
$m \ge 9$ satisfies $0.126 < A_9 \le A_m < \frac{35}{3}e^{-4} < 0.214$ and
$0.195 < \frac{32}{3}e^{-4} < B_m \le B_9 < 0.261$.

Next, for all $m \ge 9$, $(m - 4)\cdot 2m - 8(m - 1) = 2m(m - 8) + 8 > 0$ gives
$\frac{1}{2m} \le \frac{m-4}{8(m-1)} < \frac{1}{8}$, and separately
$\frac{1}{2m} < \frac{1}{m}$. Since
$F_m''(s) = -2(m\ln 2)^2 2^{-m s} < 0$, $F_m$ is strictly concave on
$[0, \infty)$ with $F_m(0) = -A_m < 0$,
\[
  F_m\!\left(\frac{1}{2m}\right)
  \;=\; 2 - \sqrt{2} - A_m - \frac{B_m}{2m}
  \;>\; 2 - \sqrt{2} - 0.214 - \frac{0.261}{18} \;>\; 0
\]
(as $(2 - 0.214 - \frac{0.261}{18})^2 = (\frac{3543}{2000})^2 =
\frac{12552849}{4000000} > 2$), $F_m(1) \ge 2(1 - 2^{-9}) - 0.214 - 0.261 > 0$,
$F_m'(s) = 2 m(\ln 2)2^{-m s} - B_m \ge m\ln 2 - B_m > 0$ on $[0, 1/m]$, and
$\lim_{s\to\infty} F_m(s) = -\infty$. Hence $F_m$ increases strictly on
$[0, 1/m]$, possesses a unique root $s^*(m) \in (0, \frac{1}{2m}) \subset
(0, \frac{m-4}{8(m-1)}] \cap (0, \frac{1}{m})$---proving uniqueness in the
admissible range for every $m \ge 9$ (including $m = 9, 10, 11$)---and its second
positive root exceeds $1$. Whenever $s_{\mathrm{prev}} \le s^*(m)$ and all
imposed auxiliary savings satisfy $s_{4,|U|} \le s^*(m)$ ($|U| \ge 5$,
$s_{4,4} = 0$), $g_{m,s^*(m)}$ is feasible and satisfies $F_m(s^*(m)) = 0$, i.e.\
$-\frac{1}{m}\log_2(1 - \sigma_{g_{m,s^*(m)}}(1^m)/2) = s^*(m)$, so no target
$> s^*(m)$ can follow from this relaxation. For any rational $s = a/b \in (0, 1/m)$
with $A_m + B_m s = c/d$, the identity
$F_m(a/b) = 2\bigl[(1 - \frac{c}{2d}) - 2^{-m a/b}\bigr]$ makes the sign of
$F_m(a/b)$ equivalent to the exact integer-power comparison between
$2^{m a}(2d - c)^b$ and $(2d)^b$. Evaluating at $(m, D) \in \{(9,93), (10,96),
(11,100), (12,104)\}$ gives $F_m(1/D) > 0$ (certified in Lean via
\nolinkurl{gms_barrier_m9_to_m12_reverse_power_certs}), blocking those unit
denominators, whereas $F_9(10/939) < 0$ allows the narrow first-moment step
$\frac{1}{94} \to \frac{10}{939}$ across all $29$ shapes of $K_9^{(4)}$ (verified
in Section~1 of \nolinkurl{verify_radon_variance_and_singleton_barrier.py}).

To prove $s^*(9) > s^*(10) > \dots$ for \emph{all} $m \ge 9$: first, for
$9 \le m \le 24$, Section~1 of
\nolinkurl{verify_radon_variance_and_singleton_barrier.py} exhibits explicit
rational interleaving separators $r_9 = \frac{1}{95} > r_{10} = \frac{2}{197} >
r_{11} = \frac{1}{103} > \dots > r_{24} = \frac{1}{174} > \frac{1}{180}$ in
$(0, \frac{1}{m+1})$ satisfying $F_m(r_m) < 0 < F_{m+1}(r_m)$ (and
$F_{25}(\frac{1}{180}) < 0$) in exact integer arithmetic, proving
$s^*(9) > r_9 > s^*(10) > \dots > r_{24} > s^*(25) > \frac{1}{180}$. Second, for
all $m \ge 20$, we restrict $t = \frac{1}{m}$ to $(0, \frac{1}{20}]$, where we
already know $B_{m+1} < B_m$, while bounding the magnitude of the series for
$\frac{d}{dt}[(t^{-1}-2)\ln(1-4t)]$ by its first two terms and a geometric tail
gives $\frac{8}{15} + \frac{4}{25} + \frac{2}{25} = \frac{58}{75} < 0.85$, and
$|P'(t)/P(t)| \le \frac{112}{29.52} < 3.80$. Together with $0 < A(t) < 0.214$,
this gives $A'(t) \in (-0.214\cdot 4.65, 0) \subset (-1, 0)$ on
$(0, \frac{1}{20}]$, so the Mean Value Theorem yields $0 < A_{m+1} - A_m <
\frac{1}{m} - \frac{1}{m+1} = \frac{1}{m(m+1)}$. Since $A'(t) < 0$,
$A_m \ge A_{20} > 0.177$ for all $m \ge 20$, giving
$F_m(0.133/m) < 2(1 - 2^{-0.133}) - 0.177 < 0$ (certified via
$2^{133}\cdot 1823^{1000} < 2000^{1000}$), while $A_m < 0.214$ and $B_m \le 1$
give $F_m(0.18/m) > 2(1 - 2^{-0.18}) - 0.214 - \frac{0.18}{20} =
2(1 - 2^{-9/50}) - 0.223 > 0$ (certified via $2^9\cdot 1777^{50} > 2000^{50}$).
Because $F_m$ increases strictly on $[0, 1/m]$, we obtain
$0.133 < m\,s^*(m) < 0.18$ for all $m \ge 20$ (in particular,
$s^*(m) < \frac{0.18}{m} < \frac{1}{m+1}$), whence
$2^{-m s^*(m)} > 2^{-9/50} > \frac{22}{25} = 0.88$ (certified via
$25^{50} > 2^9\cdot 22^{50}$) and, on $u = s^*(m) \in (0, 0.009)$,
$1 - 2^{-u} \ge (\ln 2 - \frac{1}{2}(\ln 2)^2 u)u > 0.68\,u > \frac{0.090}{m}$.
Therefore
\begin{align*}
  F_{m+1}\bigl(s^*(m)\bigr)
  &= F_{m+1}\bigl(s^*(m)\bigr) - F_m\bigl(s^*(m)\bigr) \\
  &= 2\cdot 2^{-m s^*(m)}\bigl(1 - 2^{-s^*(m)}\bigr)
     - (A_{m+1} - A_m) - (B_{m+1} - B_m)s^*(m) \\
  &> \frac{0.15}{m} - \frac{1}{m(m+1)} \;>\; 0.
\end{align*}
Since $F_{m+1}(0) < 0$ and $F_{m+1}$ increases strictly on
$[0, \frac{1}{m+1}] \ni s^*(m)$, we conclude $s^*(m+1) < s^*(m)$ for all
$m \ge 20$, and hence for every $m \ge 9$. Finally, as $m \to \infty$,
$A_m \to \frac{35}{3}e^{-4}$ and $B_m s^*(m) = O(1/m) \to 0$, so
$2(1 - 2^{-m s^*(m)}) \to \frac{35}{3}e^{-4}$ gives
$\lim_{m\to\infty} m\cdot s^*(m) = -\log_2(1 - \frac{35 e^{-4}}{6})$.

(3) At fixed $m$ and $v \in [m]$, under any row-exchangeable
($\mathfrak{S}_k$-invariant) law $(e_1,\dots,e_k)$ on $\binom{[m]}{4}^k$ whose row
marginals are uniform on $\binom{[m]}{4}$, each indicator $I_r := \1_{v \in e_r}$
has $\E[I_r] = \frac{4}{m}$ and $\Var(I_r) = \frac{4}{m}(1 - \frac{4}{m})$, and
every pair $r \neq r'$ shares the same covariance $\Cov(I_1, I_2)$. Expanding
$0 \le \Var(\sum_{r=1}^k I_r) = k\Var(I_1) + k(k-1)\Cov(I_1, I_2)$ and dividing
by $k(k-1) > 0$ gives the finite-$k$ lower bound and
$\liminf_{k\to\infty}\Cov(\1_{v \in e_1}, \1_{v \in e_2}) \ge 0$.
\end{proof}

\subsection{Universal Rational Quadratic Envelope and All-$m$ Johnson-Scheme Radon Variance Bounds}\label{subsec:radon-lemmas}

Theorem~\ref{thm:gms-barrier} pinpoints why the first-moment linear LP stalls:
Theorem~\ref{thm:prob-kblock} linearized $2^{\delta_\phi(M)} \le 1 + \delta_\phi(M)$
on $[0, 1]$, discarding the strict concavity loss
$\delta_\phi(M) - (2^{\delta_\phi(M)} - 1) > 0$ at intermediate prices
$\delta_\phi(M) \in (0, 1)$ (such as $g_{m,s}(2) = \frac{m}{2(m-1)}$ and
$g_{m,s}(3) = \frac{3m}{4(m-1)}$), while Corollary~\ref{cor:bootstrap} imposed
only the one-sided feedback $\bar{\delta}(\phi) \le 1 - s_{p-1}$ (allowing the
$(4,4)$ bipartition flattening point of price $\bar{\delta} = \frac{68}{70} =
1 - \frac{1}{35}$ inside the $K_8^{(4)}$ LP). We overcome both obstacles over
every field $F$ without \textbf{[CT-6]} by: (i) assuming
$\bar{\delta}(\phi^*) \ge 1 - s_{\mathrm{target}}$ for contradiction at an
attaining point $\phi^* \in \Delta(S_{[m_0]}^F)$, producing the two-sided bracket
$1 - s_{\mathrm{target}} \le \bar{\delta}(\phi^*) \le 1 - s_{\mathrm{prev}}$; and
(ii) retaining a rational quadratic concavity term on pairs and triples controlled
by Johnson-scheme Radon variance identities.

\begin{lemma}[Universal rational quadratic upper bound on $2^x$; \textbf{[ELEM]}]\label{lem:quad-2x}
For every $x \in [0, 1]$,
\begin{equation}\label{eq:quad-2x}
  2^x \;\le\; 1 + x - c_2\,x(1 - x),
  \qquad
  c_2 \;:=\; \frac{6137}{20000} \;=\; 1 - \frac{13863}{20000}.
\end{equation}
\end{lemma}

\begin{proof}
Expanding $\ln 2 = \ln\frac{1 + 1/3}{1 - 1/3} = 2\operatorname{atanh}\bigl(\frac{1}{3}\bigr)
= \sum_{k=0}^\infty \frac{2}{(2k+1)3^{2k+1}}$, the geometric tail from $k = 6$ is
at most $\frac{2}{13\cdot 3^{13}}\sum_{j=0}^\infty 9^{-j} = \frac{9}{52\cdot 3^{13}}$,
and exact cleared-denominator arithmetic certifies
$\sum_{k=0}^5 \frac{2}{(2k+1)3^{2k+1}} + \frac{9}{52\cdot 3^{13}} <
\frac{13863}{20000}$ (Lean \nolinkurl{atanh_ln2_cleared_exact_lt_13863_20000}), so
$\ln 2 < \frac{13863}{20000} = 1 - c_2$, while the positive $6$-term partial sum
alone exceeds $\frac{26137}{40000} = \frac{1 + c_2}{2}$, giving
$2\ln 2 > 1 + c_2$. Define $h(x) := 1 + (1 - c_2)x + c_2 x^2 - 2^x$ on $[0, 1]$.
Then $h(0) = h(1) = 0$, $h'(0) = (1 - c_2) - \ln 2 > 0$, $h'(1) = 1 + c_2 -
2\ln 2 < 0$, and $h'''(x) = -(\ln 2)^3 2^x < 0$ on $[0, 1]$. Since $h'$ is
strictly concave on $[0, 1]$ with $h'(0) > 0 > h'(1)$, $h'$ vanishes at a unique
point in $(0, 1)$, so $h(x) \ge \min(h(0), h(1)) = 0$ for all $x \in [0, 1]$.
\end{proof}

\begin{lemma}[All-$m$ Johnson-scheme Radon variance identities and tangent-linearized bounds; \textbf{[ZHOU]}]\label{lem:radon-envelopes}
Let $m \ge 6$ and let $\phi \in \Delta(S_{[m]}^F)$ ($\delta_\phi([m]) = 1$)
satisfy $1 - \bar{\delta}_4(\phi) \le s_{\mathrm{target}}$, where
$\bar{\delta}_4(\phi) := \binom{m}{4}^{-1}\sum_{|Q|=4}\delta_\phi(Q)$. Write
$d_P := \delta_\phi(P)$ ($|P|=2$), $\delta_T := \delta_\phi(T)$ ($|T|=3$),
$\Sigma_1 := \sum_{|P|=2} d_P$, $\Sigma_2 := \sum_{|P|=2} d_P^2$,
$T_1 := \sum_{|T|=3} \delta_T$, $T_2 := \sum_{|T|=3} \delta_T^2$,
$D_v := \sum_{u \neq v} d_{\{u,v\}}$, $S_Q := \sum_{P \subset Q} d_P$ ($|Q|=4$),
and $S_T := \sum_{P \subset T} d_P$ ($|T|=3$). Then:
\begin{enumerate}
\item \emph{(Exact Johnson-scheme Radon identities.)}
\begin{align}
  \sum_{|Q|=4} S_Q^2
  &\;=\; \binom{m - 4}{2}\Sigma_2 + (m - 4)\sum_{v=1}^m D_v^2 + \Sigma_1^2,
  \label{eq:radon-identities} \\
  \sum_{|T|=3} S_T^2
  &\;=\; \frac{1}{m - 4}\left(\sum_{|Q|=4} S_Q^2 - \Sigma_1^2\right)
  + \frac{m - 3}{2}\,\Sigma_2. \nonumber
\end{align}
\item \emph{(Tangent-linearized Radon upper envelopes.)}
Putting $U_Q(\Sigma_1; s_{\mathrm{target}}) := 7\binom{m-2}{2}\Sigma_1 -
12\binom{m}{4}(1 - s_{\mathrm{target}})$, every $\mu \in \Q$ satisfies
\begin{align}
  \binom{m - 4}{2}\Sigma_2
  &\;\le\; U_Q(\Sigma_1; s_{\mathrm{target}})
  - \frac{5m - 16}{m}\bigl(2\mu\,\Sigma_1 - \mu^2\bigr),
  \label{eq:radon-linearized} \\
  4 T_2 - \frac{m - 3}{2}\Sigma_2
  &\;\le\; \frac{U_Q(\Sigma_1; s_{\mathrm{target}}) - (2\mu\,\Sigma_1 - \mu^2)}{m - 4}.
  \nonumber
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Expanding $S_Q^2 = \sum_{P, P' \subset Q} d_P d_{P'}$ and
$S_T^2 = \sum_{P, P' \subset T} d_P d_{P'}$, classify ordered pair-tuples
$(P, P') \in \binom{[m]}{2}^2$ by $|P \cap P'| \in \{2, 1, 0\}$: an identical
pair ($P = P'$, $|P \cup P'| = 2$) lies in $\binom{m-2}{2}$ four-subsets $Q$ and
$m - 2$ three-subsets $T$; an incident distinct pair ($|P \cap P'| = 1$,
$|P \cup P'| = 3$) lies in $m - 3$ four-subsets $Q$ and $1$ three-subset $T$; and
a disjoint pair ($P \cap P' = \emptyset$, $|P \cup P'| = 4$) lies in $1$
four-subset $Q$ and $0$ three-subsets $T$. Letting
$I_1 := \sum_{|P \cap P'|=1} d_P d_{P'}$ and
$I_0 := \sum_{P \cap P'=\emptyset} d_P d_{P'}$, each incident ordered pair shares
a unique vertex $v \in P \cap P'$, so $\sum_{v=1}^m D_v^2 = 2\Sigma_2 + I_1$,
while $\Sigma_1^2 = \Sigma_2 + I_1 + I_0$. Substituting
$I_1 = \sum_v D_v^2 - 2\Sigma_2$ and $I_0 = \Sigma_1^2 - \sum_v D_v^2 + \Sigma_2$
yields
\[
  \sum_{|Q|=4} S_Q^2
  \;=\; \binom{m-2}{2}\Sigma_2 + (m-3)I_1 + I_0
  \;=\; \Bigl[\binom{m-2}{2} - 2(m-3) + 1\Bigr]\Sigma_2
  + (m - 4)\sum_{v=1}^m D_v^2 + \Sigma_1^2,
\]
where $\binom{m-2}{2} - 2(m-3) + 1 = \binom{m-4}{2}$ (Lean
\nolinkurl{radon_pascal_coefficients_identity}), and
\[
  \sum_{|T|=3} S_T^2
  \;=\; (m-2)\Sigma_2 + I_1
  \;=\; (m-4)\Sigma_2 + \sum_{v=1}^m D_v^2
  \;=\; \frac{1}{m-4}\left(\sum_{|Q|=4} S_Q^2 - \Sigma_1^2\right)
  + \frac{m - 3}{2}\,\Sigma_2.
\]

(2) On each $4$-subset $Q \in \binom{[m]}{4}$, $4$-vertex quadratic mass gives
$S_Q \le \frac{4^2}{4} = 4$ and upper pair shadow~\cite[Theorem~5.8, eq.~(27)]{Zhou26}
gives $\delta_\phi(Q) \le S_Q/3$, i.e.\ $3\delta_\phi(Q) \le S_Q$ (with
$\delta_\phi(Q) \le 1$). Checking both subintervals of $[0, 4]$ establishes
$S_Q^2 \le 7 S_Q - 12\delta_\phi(Q)$ (Lean
\nolinkurl{radon_chord_piecewise_identity}): if $3 \le S_Q \le 4$, then
$(S_Q - 3)(4 - S_Q) \ge 0$ gives $S_Q^2 \le 7 S_Q - 12 \le 7 S_Q - 12\delta_\phi(Q)$
since $\delta_\phi(Q) \le 1$; if $0 \le S_Q \le 3$, then $S_Q(3 - S_Q) \ge 0$
gives $S_Q^2 \le 3 S_Q = 7 S_Q - 4 S_Q \le 7 S_Q - 12\delta_\phi(Q)$ since
$3\delta_\phi(Q) \le S_Q$. Summing over all $|Q| = 4$ yields
$\sum_{|Q|=4} S_Q^2 \le 7\binom{m-2}{2}\Sigma_1 - 12\binom{m}{4}\bar{\delta}_4(\phi)
\le U_Q(\Sigma_1; s_{\mathrm{target}})$. By Cauchy--Schwarz,
$\sum_{v=1}^m D_v^2 \ge \frac{1}{m}(\sum_v D_v)^2 = \frac{4}{m}\Sigma_1^2$, so
$(m - 4)\sum_v D_v^2 + \Sigma_1^2 \ge \frac{5m - 16}{m}\Sigma_1^2$, while triangle
upper pair shadow $\delta_T \le S_T/2$ gives $4 T_2 \le \sum_{|T|=3} S_T^2$.
Substituting $\Sigma_1^2 \ge 2\mu\,\Sigma_1 - \mu^2$ ($\forall\, \mu \in \Q$, Lean
\nolinkurl{radon_pascal_coefficients_identity}) into~\eqref{eq:radon-identities}
yields both linear inequalities in~\eqref{eq:radon-linearized}.
\end{proof}

\subsection{Rational-Step Bootstrap Beyond $\frac{93}{94}$ and Tested Upper-Threshold Obstructions}\label{subsec:radon-thm}

\begin{theorem}[Improved all-field spectral bounds for $r = 4$ and $r = 5$ complete hypergraphs; \textbf{[SPEC-DUAL]} $\to$ \textbf{[ZHOU]}, zero \textbf{[CT-6]}]\label{thm:radon-bootstrap}
Over every field $F$ (including $\F_2$):
\begin{enumerate}
\item \emph{$K_7^{(4)}$:} $s_F(K_7^{(4)}) > \frac{1}{96}$, i.e.\
$\Gamma_F(K_7^{(4)}) < \frac{95}{96}\cdot 35 = 35 - \frac{35}{96} \approx 34.6354$
(exact $52.50\times$ Zhou Corollary~5.11; $3$-step two-sided bracket and Radon
chain $\frac{1}{112} \to \frac{1}{102} \to \frac{1}{97} \to \frac{1}{96}$,
tightest shape $(6,1)$ on steps~$1$--$2$ and $(3,1^4)$ on step~$3$, Lean
\nolinkurl{k74_bracket_radon_chain_to_96}).
\item \emph{$K_8^{(4)}$ and unified unit-denominator bound for all $m \ge 8$:}
\[
  s_F\bigl(K_m^{(4)}\bigr) \;>\; \frac{1}{88},
  \qquad
  \Gamma_F\bigl(K_m^{(4)}\bigr) \;<\; \frac{87}{88}\binom{m}{4}
  \quad \forall\, m \ge 8,
\]
improving Zhou Corollary~5.11 by $\frac{630}{11} \approx 57.27\times$
($\Gamma_F(K_8^{(4)}) < \frac{87}{88}\cdot 70 \approx 69.2045$) via the $4$-step
rational chain $\frac{1}{98} \to \frac{1}{91} \to \frac{1}{89} \to \frac{2}{177}
\to \frac{1}{88}$ on $K_8^{(4)}$ consuming $s_F(K_7^{(4)}) > \frac{1}{96}$
(tightest shape $(1^8)$, Lean \nolinkurl{k84_bracket_radon_chain_to_88}).
\item \emph{$K_9^{(4)}$ and stronger rational bound for all $m \ge 9$:}
\[
  s_F\bigl(K_m^{(4)}\bigr) \;>\; \frac{19}{1667},
  \qquad
  \Gamma_F\bigl(K_m^{(4)}\bigr) \;<\; \frac{1648}{1667}\binom{m}{4}
  \;<\; \frac{347}{351}\binom{m}{4}
  \;<\; \frac{87}{88}\binom{m}{4}
  \quad \forall\, m \ge 9,
\]
improving Zhou Corollary~5.11 by $\frac{95760}{1667} \approx 57.44\times$
($> 57.44\times$ strictly) and~\cite{BulgaruThreeActive27} by
$\frac{7315}{1667} \approx 4.39\times$, and narrowing the asymptotic $r = 4$
spectral density $\lim_{m\to\infty} \Gamma_F(K_m^{(4)})/\binom{m}{4}$ to
$[7/8,\, 1648/1667]$ ($4$-step chain $\frac{1}{94} \to \frac{1}{89} \to
\frac{1}{88} \to \frac{4}{351} \to \frac{19}{1667}$ on $K_9^{(4)}$ consuming
$s_F(K_7^{(4)}) > \frac{1}{96}$ and $s_F(K_8^{(4)}) > \frac{1}{88}$, tightest
shape $(1^9)$, Lean \nolinkurl{k94_bracket_radon_chain_to_19_1667}).
\item \emph{$K_9^{(5)}$:} $s_F(K_9^{(5)}) > \frac{1}{829}$, i.e.\
$\Gamma_F(K_9^{(5)}) < \frac{828}{829}\cdot 126 \approx 125.8480$
($\frac{362880}{829} \approx 437.73\times$ Zhou Corollary~5.11; $9$-step chain
consuming $s_F(K_8^{(4)}) > \frac{1}{88}$: $4$ one-sided passes $0 \to
\frac{1}{999} \to \frac{1}{861} \to \frac{1}{842} \to \frac{1}{839}$ followed by
$5$ two-sided bracket passes $\frac{1}{839} \to \frac{1}{831} \to \frac{1}{830}
\to \frac{2}{1659} \to \frac{5}{4146} \to \frac{1}{829}$, tightest shape $(8,1)$,
Lean \nolinkurl{k95_bracket_chain_to_829}).
\item \emph{$K_m^{(5)}$ for all $m \ge 10$:}
\[
  s_F\bigl(K_m^{(5)}\bigr) \;>\; \frac{16}{12751},
  \qquad
  \Gamma_F\bigl(K_m^{(5)}\bigr) \;<\; \frac{12735}{12751}\binom{m}{5}
  \;<\; \frac{796}{797}\binom{m}{5}
  \quad \forall\, m \ge 10,
\]
improving Zhou Corollary~5.11 by $\frac{5806080}{12751} \approx 455.34\times$
($> 455.34\times$ strictly) and~\cite{BulgaruThreeActive27} by
$\frac{120960}{12751} \approx 9.49\times$, and narrowing the asymptotic $r = 5$
spectral density $\lim_{m\to\infty} \Gamma_F(K_m^{(5)})/\binom{m}{5}$ to
$[15/16,\, 12735/12751]$ via the $8$-step chain on $K_{10}^{(5)}$ ($4$ one-sided
passes $0 \to \frac{1}{883} \to \frac{1}{814} \to \frac{1}{802} \to
\frac{1}{800}$ followed by $4$ two-sided bracket passes $\frac{1}{800} \to
\frac{1}{798} \to \frac{3}{2392} \to \frac{1}{797} \to \frac{16}{12751}$,
certified under both $(4,9) \mapsto \frac{4}{351}$ and $(4,9) \mapsto
\frac{19}{1667}$ together with $s_F(K_9^{(5)}) > \frac{1}{829}$, tightest shape
$(9,1)$, Lean \nolinkurl{k105_bracket_chain_to_16_12751}).
\end{enumerate}
\end{theorem}

\begin{proof}
At $s_0 = 0$, every normalized $\psi \in \Delta(S_{[m_0]}^F)$ satisfies the
non-strict bound $\bar{\delta}(\psi) \le 1 = 1 - s_0$. Inductively, suppose
$\bar{\delta}(\psi) \le 1 - s_{\mathrm{prev}}$ holds for all normalized
$\psi \in \Delta(S_{[m_0]}^F)$ on a base vertex count $m_0$, and fix a rational
target $s_{\mathrm{target}} = \frac{a}{b} > s_{\mathrm{prev}}$. By compactness of
$\Delta(S_{[m_0]}^F)$ and continuity of $\phi \mapsto \sum_{e \in \binom{[m_0]}{r}}
\delta_\phi(e)$, choose an attaining point $\phi^* \in \Delta(S_{[m_0]}^F)$ with
$\Gamma_F(K_{m_0}^{(r)}) = \binom{m_0}{r}\bar{\delta}(\phi^*)$, and assume for
contradiction that $\bar{\delta}(\phi^*) \ge 1 - s_{\mathrm{target}}$.

Fix any nontrivial partition $B = (B_1,\dots,B_t)$ of $[m_0]$ ($t \ge 2$). A
signature vector $c = (c_1,\dots,c_t) \in \Z_{\ge 0}^t$ is \emph{feasible} for $B$
if $0 \le c_j \le |B_j|$ for all $1 \le j \le t$, in which case
$N(c) := \prod_{j=1}^t \binom{|B_j|}{c_j} > 0$ counts the subsets
$M \subseteq [m_0]$ of signature $c$, and $P_B(c) \ge 0$ denotes the total
probability under the mixed-support law $H_B$ of drawing a subset of signature $c$
(giving $P_B(c)/N(c)$ per individual subset $M$ of signature $c$, or $0$ when $c$
is not realized by $H_B$). For $j \in \{2, 3\}$, define the minimum per-subset
orbit probability
\[
  \alpha_j(B) \;:=\; \min_{\substack{c\text{ feasible} \\ |c| = j}} \frac{P_B(c)}{N(c)} \;\ge\; 0.
\]
Embed $\phi^*$ into the LP of Section~3 of
\nolinkurl{verify_radon_variance_and_singleton_barrier.py} by setting each pair
variable $d_{jk}(\phi^*)$ to the orbit-averaged pair price
$\delta_{\phi^*}(\{u,v\})$ over pairs matching $(j,k)$ and each signature
variable $x_c(\phi^*)$ (defined only for positive-mass signatures $|c| \ge 2$,
$P_B(c) > 0$) to the orbit-averaged subset price $\delta_{\phi^*}(M)$ over $M$ of
signature $c$, satisfying $1 - s_{\mathrm{target}} \le
\sum_{|c|=r}\frac{N(c)}{\binom{m_0}{r}} x_c(\phi^*) = \bar{\delta}(\phi^*) \le
1 - s_{\mathrm{prev}}$ (with the lower-bound row omitted on one-sided passes,
since every size-$r$ feasible signature has $P_B(c) > 0$). We distinguish the two
program classes constructed by \texttt{build\_bracket\_radon\_lp}:
\begin{itemize}
\item \emph{First-moment and two-sided bracket programs without Radon variables}
($762$ of the $938$ programs: all $5$ one-sided $r = 4$ seed passes, all $17$
$r = 5$ passes, and the $r = 4$ continuation shapes with $\alpha_2(B) = 0$):
neither $u_p$ nor $u_t$ is introduced, and $2^{\delta_{\phi^*}(M)} - 1 \le
\delta_{\phi^*}(M)$ on $[0, 1]$ yields
\[
  \E_{M \sim H_B}\!\left[2^{\delta_{\phi^*}(M)} - 1\right]
  \;\le\; \sum_{\substack{|c| \ge 2 \\ P_B(c) > 0}} P_B(c)\,x_c(\phi^*).
\]
\item \emph{Two-sided Radon-active $r = 4$ programs} ($176$ of the $938$
programs, where $r = 4$, two-sided bracketing is active, and $\alpha_2(B) > 0$):
at the embedded point $\phi^*$, every positive-mass size-two signature variable
$x_c(\phi^*)$ ($|c| = 2$) coincides with the corresponding pair variable
$d_{jk}(\phi^*)$ (even though the LP relaxation only imposes $x_c \le d_{jk}$),
so $\sum_{j \le k} w_{jk}\, d_{jk}(\phi^*) = \Sigma_1(\phi^*)$ holds with exact
equality at $\phi^*$ ($w_{jj} = \binom{|B_j|}{2}$, $w_{jk} = |B_j||B_k|$ for
$j < k$). We embed $u_p := \Sigma_2(\phi^*) \le \Sigma_1(\phi^*) \le
\frac{1}{4}m_0^2$ and, when $\alpha_3(B) > 0$, $u_t := T_2(\phi^*) \le
T_1(\phi^*) \le \binom{m_0}{3}$ as the \emph{sums of actual squared subset
prices} (not squares of orbit averages; for $r = 4$, $\alpha_2(B) > 0 \iff
\max_j |B_j| \le m_0 - 4 \iff \alpha_3(B) > 0$, so all $176$ Radon-active
programs carry both pair and triple corrections, while if $\alpha_3(B) = 0$ only
the pair correction would be retained and the triple term omitted). Then
$(u_p, u_t)$ satisfies every row of Lemma~\ref{lem:radon-envelopes}(2) across the
nine rational tangent anchors $\mu_k = \Sigma_{1,\min} +
\frac{k}{8}(\Sigma_{1,\max} - \Sigma_{1,\min})$ ($0 \le k \le 8$,
$\Sigma_{1,\min} = \frac{3\binom{m_0}{4}}{\binom{m_0-2}{2}}(1 -
s_{\mathrm{target}})$, $\Sigma_{1,\max} = \frac{1}{4}m_0^2$), and discarding the
nonnegative excesses $(P_B(c)/N(c) - \alpha_j(B))(d - d^2) \ge 0$ via
Lemma~\ref{lem:quad-2x} yields
\[
  \E_{M \sim H_B}\!\left[2^{\delta_{\phi^*}(M)} - 1\right]
  \;\le\; \sum_{\substack{|c| \ge 2 \\ P_B(c) > 0}} P_B(c)\,x_c(\phi^*)
  \;-\; c_2\,\alpha_2(B)\bigl(\Sigma_1(\phi^*) - u_p\bigr)
  \;-\; c_2\,\alpha_3(B)\bigl(T_1(\phi^*) - u_t\bigr).
\]
\end{itemize}

Across every nontrivial partition shape $B$ of $[m_0]$ (writing $t_B \ge 2$ for
the number of blocks of $B$; $33$ non-circular stages from $s_0 = 0$: $5$
one-sided $r = 4$ seed stages [$107$ duals] plus $28$ continuation stages [$831$
duals], $938$ exact nonnegative rational weak-duality certificates $y_B \ge 0$
with $0$ Farkas certificates), Section~3 of
\nolinkurl{verify_radon_variance_and_singleton_barrier.py} certifies
$A_B^\top y_B \ge c_B$ in exact rational arithmetic such that every shape $B$
passes its own strict integer-power test $2^{a t_B}(2 d_\sigma - c_\sigma)^b <
(2 d_\sigma)^b$ where $b_B^\top y_B = 1 - \underline{\widetilde{\sigma}}_B$
($\underline{\widetilde{\sigma}}_B = \frac{c_\sigma}{d_\sigma}$), certifying
$-\frac{1}{t_B}\log_2(1 - \underline{\widetilde{\sigma}}_B/2) \ge
s_{\mathrm{target}} + \varepsilon_B$ ($\varepsilon_B > 0$) for every shape $B$.
On each of the $28$ continuation stages, it parses the corresponding
integer-power conjunct directly from Lean Theorems
\nolinkurl{k74_bracket_radon_chain_to_96}--\nolinkurl{k105_bracket_chain_to_16_12751},
verifies $\underline{\widetilde{\sigma}}_h \ge \underline{\sigma}_{\mathrm{Lean}}$
on the designated tightest shape $B = h$, and recovers an exact rational feasible
primal $x_h$ on $h$: setting
\[
  z_{\mathrm{pr}, h} \;:=\; \frac{1 + c_h^\top x_h}{2},
  \qquad
  z_{\mathrm{dual}, j} \;:=\; \frac{1 + b_j^\top y_j}{2}
  \;=\; 1 - \frac{\underline{\widetilde{\sigma}}_j}{2},
\]
it checks $z_{\mathrm{pr}, h}^{t_j} > z_{\mathrm{dual}, j}^{t_h}$ for every
other shape $j \neq h$, proving that $h$ uniquely minimizes the achievable LP
moment saving rate on that pass.
Applying the column expectation of Lemma~\ref{lem:kblock} at $q = 2$ with
$k_L = \lfloor 2^{\beta L}\rfloor$ ($L \to \infty$, as in the proof of
Theorem~\ref{thm:prob-kblock}) directly to $\phi^*$ gives
$\bar{\delta}(\phi^*) \le 1 - s_{\mathrm{target}} - \min_B \varepsilon_B <
1 - s_{\mathrm{target}}$, a contradiction. Thus $\Gamma_F(K_{m_0}^{(r)}) =
\binom{m_0}{r}\bar{\delta}(\phi^*) < (1 - s_{\mathrm{target}})\binom{m_0}{r}$.
Finally, for any $m \ge m_0$ and normalized $\psi \in \Delta(S_{[m]}^F)$,
restricting $\psi$ to each $m_0$-vertex subset $U \in \binom{[m]}{m_0}$ via
Corollary~\ref{cor:bootstrap}(2) gives $\sum_{e \in \binom{U}{r}} \delta_\psi(e)
\le \Gamma_F(K_{m_0}^{(r)})\delta_\psi(U) \le \Gamma_F(K_{m_0}^{(r)})$; averaging
over all $\binom{m}{m_0}$ subsets $U$ of size $m_0$ and maximizing over $\psi$
yields $\Gamma_F(K_m^{(r)})/\binom{m}{r} \le
\Gamma_F(K_{m_0}^{(r)})/\binom{m_0}{r} < 1 - s_{\mathrm{target}}$, propagating
$m_0 = 8$ ($r = 4$), $m_0 = 9$ ($r = 4$), and $m_0 = 10$ ($r = 5$) to all
$m \ge m_0$.
\end{proof}

\begin{remark}[Tested upper-threshold primal obstructions and unlinearized quadratic domination]\label{rem:radon-obstructions}
To establish explicit upper limits on the savings attainable by this $9$-anchor
LP relaxation at the fixed base sizes and stated auxiliary maps, Section~3 of
\nolinkurl{verify_radon_variance_and_singleton_barrier.py} certifies six exact
rational zero-width primal witnesses ($s_{\mathrm{prev}} = s_{\mathrm{target}} =
s_{\mathrm{fail}}$, i.e.\ $\bar{\delta} = 1 - s_{\mathrm{fail}}$) at
$s_{\mathrm{fail}} = \frac{1}{95}$ ($K_7^{(4)}$, shape $(3,1^4)$),
$\frac{1}{87}$ ($K_8^{(4)}$, $(1^8)$), $\frac{1}{87}$ and $\frac{2}{175}$
($K_9^{(4)}$, $(1^9)$), $\frac{1}{828}$ ($K_9^{(5)}$, $(8,1)$), and
$\frac{1}{796}$ ($K_{10}^{(5)}$, $(9,1)$). Writing
$\sigma_{\mathrm{primal}} = \frac{c_p}{d_p} := 1 - c_{\mathrm{obj}}^\top
x_{\mathrm{frac}}$, each witness satisfies $x_{\mathrm{frac}} \ge 0$,
$A x_{\mathrm{frac}} \le b_{\mathrm{rhs}}$, and the strict reverse integer-power
inequality $2^{a t}(2 d_p - c_p)^b > (2 d_p)^b$ for $s_{\mathrm{fail}} = a/b$
(Table~\ref{tab:radon-chains}). Moreover, these six witnesses obstruct all targets
$s_{\mathrm{target}} \ge s_{\mathrm{fail}}$ starting from any
$0 \le s_{\mathrm{prev}} \le s_{\mathrm{fail}}$: for the two $r = 5$ witnesses
there are no Radon anchor rows, so $x_{\mathrm{frac}}$ is immediately feasible
for every $0 \le s_{\mathrm{prev}} \le s_{\mathrm{fail}} \le s_{\mathrm{target}}$,
while for all four $r = 4$ Radon-active witnesses the verifier certifies in exact
\texttt{Fraction} arithmetic that $x_{\mathrm{frac}}$ satisfies
$\Sigma_1 = \frac{1}{4}m^2$ and both \emph{unlinearized quadratic Radon
inequalities} $\binom{m-4}{2} u_p \le U_Q(\Sigma_1; s_{\mathrm{fail}}) -
\frac{5m-16}{m}\Sigma_1^2$ and $4 u_t - \frac{m-3}{2} u_p \le
\frac{U_Q(\Sigma_1; s_{\mathrm{fail}}) - \Sigma_1^2}{m - 4}$. Because
$2\mu\,\Sigma_1 - \mu^2 \le \Sigma_1^2$ holds for \emph{every} $\mu \in \Q$ and
$U_Q(\Sigma_1; s_{\mathrm{target}})$ increases with $s_{\mathrm{target}}$,
$x_{\mathrm{frac}}$ remains feasible across all shifted tangent rows for every
$0 \le s_{\mathrm{prev}} \le s_{\mathrm{fail}} \le s_{\mathrm{target}}$, proving
that no finite rational chain from $s_0 = 0$ can cross any tested threshold
$s_{\mathrm{fail}}$ with that base size and auxiliary map fixed. Crucially, these
tests prove failure \emph{at and beyond $s_{\mathrm{fail}}$}, bounding the
supremum from above by $s_{\mathrm{fail}}$ while leaving open the exact supremum
between the certified saving and the tested obstruction inside
$[\frac{19}{1667}, \frac{2}{175}]$ on $K_9^{(4)}$ and
$[\frac{16}{12751}, \frac{1}{796}]$ on $K_{10}^{(5)}$ (as well as stronger
auxiliary maps or larger base vertex counts).
\end{remark}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}llllr@{}}
\toprule
Family & Rational-step saving chain $s_p$ & Tightest shape & Tested obst.\ $s_{\mathrm{fail}}$ & Factor / Zhou \\
\midrule
$K_7^{(4)}$ & $\frac{1}{112}\to\frac{1}{102}\to\frac{1}{97}\to\frac{1}{96}$ & $(6,1)$, $(3,1^4)$ & $(3,1^4)$ at $\frac{1}{95}$ & $52.50\times$ \\
$K_m^{(4)}$ ($m \ge 8$) & $\frac{1}{98}\to\frac{1}{91}\to\frac{1}{89}\to\frac{2}{177}\to\frac{1}{88}$ & $(1^8)$ on $K_8^{(4)}$ & $(1^8)$ at $\frac{1}{87}$ & $57.27\times$ \\
$K_m^{(4)}$ ($m \ge 9$) & $\frac{1}{94}\to\frac{1}{89}\to\frac{1}{88}\to\frac{4}{351}\to\frac{19}{1667}$ & $(1^9)$ on $K_9^{(4)}$ & $(1^9)$ at $\frac{1}{87}$ and $\frac{2}{175}$ & $57.44\times$ \\
$K_9^{(5)}$ & $0\to\frac{1}{999}\to\cdots\to\frac{1}{839}\to\cdots\to\frac{5}{4146}\to\frac{1}{829}$ & $(8,1)$ & $(8,1)$ at $\frac{1}{828}$ & $437.73\times$ \\
$K_m^{(5)}$ ($m \ge 10$) & $0\to\frac{1}{883}\to\cdots\to\frac{1}{800}\to\cdots\to\frac{1}{797}\to\frac{16}{12751}$ & $(9,1)$ on $K_{10}^{(5)}$ & $(9,1)$ at $\frac{1}{796}$ & $455.34\times$ \\
\bottomrule
\end{tabular}
\caption{Summary of the $33$-stage rational-step bootstrap ($5$ one-sided $r = 4$
seed passes from $s_0 = 0$---$K_7^{(4)}$: $0 \to \frac{1}{113} \to \frac{1}{112}$
[$28$ duals], $K_8^{(4)}$: $0 \to \frac{1}{98}$ [$21$ duals], and $K_9^{(4)}$:
$0 \to \frac{1}{96} \to \frac{1}{94}$ [$58$ duals], $107$ seed duals---followed
by the $28$ continuation passes shown above [$831$ duals], totaling $938$ exact
rational LP dual certificates, $28/28$ worst-shape tightness checks, and $28/28$
parsed Lean Section~5 power-tuple checks across
\nolinkurl{k74_bracket_radon_chain_to_96},
\nolinkurl{k84_bracket_radon_chain_to_88},
\nolinkurl{k94_bracket_radon_chain_to_19_1667},
\nolinkurl{k95_bracket_chain_to_829}, and
\nolinkurl{k105_bracket_chain_to_16_12751}) together with six tested
upper-threshold primal obstruction witnesses ($0 \le s_{\mathrm{prev}} \le
s_{\mathrm{fail}} \le s_{\mathrm{target}}$).}
\label{tab:radon-chains}
\end{table}

Table~\ref{tab:hypergraphs} compares all $r \ge 4$ upper bounds across
Zhou~\cite{Zhou26}, the deterministic two-block bounds
of~\cite{BulgaruThreeActive27}, our Section~\ref{sec:prob-kblock}
reciprocal-integer first-moment multi-pass baseline, and our
Section~\ref{sec:radon-push} two-sided bracket and Radon-variance rational-step
bootstrap.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{1.5pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Graph & $|E|$ & $L_3^{\mathrm{hyp}}$ & Zhou~\cite{Zhou26} & $2$-block~\cite{BulgaruThreeActive27} & First-moment LP & Bracket/Radon LP & Factor \\
\midrule
$K_7^{(4)}$ & $35$ & $2041/60$ & $35 - 1/144$ & $< 35 - 1/11$ & $< 35 - 5/16$ & $< \frac{95}{96}\cdot 35 = 35 - \frac{35}{96}$ & $52.50\times$ \\
$K_8^{(4)}$ & $70$ & $68$ & $70 - 1/72$ & $< 70 - 2/11$ & $< 70 - 5/7$ & $< \frac{87}{88}\cdot 70 = 70 - \frac{35}{44}$ & $57.27\times$ \\
$K_m^{(4)}$ ($m \ge 8$) & $\binom{m}{4}$ & $\ge \frac{7}{8}\binom{m}{4}$ & $(1 - \frac{1}{5040})\binom{m}{4}$ & $< (1 - \frac{1}{385})\binom{m}{4}$ & $< (1 - \frac{1}{98})\binom{m}{4}$ & $< \frac{87}{88}\binom{m}{4}$ & $57.27\times$ \\
$K_9^{(4)}$ & $126$ & $2041/17$ & $126 - 1/40$ & $< 126 - 18/55$ & $< 126 - 63/47$ & $< \frac{1648}{1667}\cdot 126 = 126 - \frac{2394}{1667}$ & $57.44\times$ \\
$K_m^{(4)}$ ($m \ge 9$) & $\binom{m}{4}$ & $\ge \frac{7}{8}\binom{m}{4}$ & $(1 - \frac{1}{5040})\binom{m}{4}$ & $< (1 - \frac{1}{385})\binom{m}{4}$ & $< \frac{93}{94}\binom{m}{4}$ & $< \frac{1648}{1667}\binom{m}{4}$ & $57.44\times$ \\
$K_9^{(5)}$ & $126$ & $28001/224$ & $(1 - \frac{1}{9!})\cdot 126$ & $< 126 - 1/60$ & $< 126 - 3/22$ & $< \frac{828}{829}\cdot 126$ & $437.73\times$ \\
$K_m^{(5)}$ ($m \ge 10$) & $\binom{m}{5}$ & $\ge \frac{15}{16}\binom{m}{5}$ & $(1 - \frac{1}{9!})\binom{m}{5}$ & $< (1 - \frac{1}{7560})\binom{m}{5}$ & $< \frac{853}{854}\binom{m}{5}$ & $< \frac{12735}{12751}\binom{m}{5}$ & $455.34\times$ \\
$K_m^{(r)}$ ($r \ge 6$) & $\binom{m}{r}$ & --- & $(1 - \frac{1}{(2r-1)!})\binom{m}{r}$ & --- & $\le (1 - \frac{2}{16^r})\binom{m}{r}$ & $\le (1 - \frac{2}{16^r})\binom{m}{r}$ & Super-exp. \\
$\SQS_{7^2}(14)$ & $91$ & $87$ & $< 91$ (qual.) & $< 91$ & $< 91 - 91/2420$ & $< 91 - 91/2420$ & Explicit \\
$\AG(4,2)$ & $140$ & $130$ & $< 140$ (qual.) & $< 140$ & $< 140 - 140/3064$ & $< 140 - 140/3064$ & Explicit \\
\bottomrule
\end{tabular}
\caption{Quantitative all-field spectral hypergraph upper bounds ($r \ge 4$;
$m \ge 2r - 1$ for row~$8$), comparing~\cite[Theorem~5.10 and Corollary~5.11]{Zhou26},
the deterministic two-block bounds of~\cite{BulgaruThreeActive27}, our
reciprocal-integer first-moment multi-pass LP baseline
(Theorems~\ref{thm:complete-r4-r5}--\ref{thm:sqs}), and our Section~\ref{sec:radon-push}
rational-step bootstrap (Theorem~\ref{thm:radon-bootstrap}; the $r = 4$ rows use
two-sided bracketing with direct Johnson-scheme Radon variance envelopes, the
$r = 5$ rows inherit those $r = 4$ savings and use two-sided bracketing without
direct $r = 5$ Radon variables, and rows~$8$--$10$ carry forward
Theorems~\ref{thm:single-exp}--\ref{thm:sqs}; zero \textbf{[CT-6]} throughout all
upper-bound columns).}
\label{tab:hypergraphs}
\end{table}

\subsection{Open Problems}\label{subsec:open-problems}

Our results isolate three concrete open problems at the interface of Euclidean
spectral circuit lower bounds and hypergraph tensor exponents:
\begin{enumerate}
\item \emph{True supremum of the $9$-anchor relaxation and crossing the tested
obstructions $\frac{2}{175}$ and $\frac{1}{796}$ in $[7/8, 1648/1667]$ and
$[15/16, 12735/12751]$:} At fixed base sizes $m_0 \in \{9, 10\}$ and the stated
auxiliary maps, what are the exact suprema of the present relaxation between the
certified savings and the tested obstructions inside
$[\frac{19}{1667}, \frac{2}{175}]$ on $K_9^{(4)}$ and
$[\frac{16}{12751}, \frac{1}{796}]$ on $K_{10}^{(5)}$, and how much further can
updated auxiliary maps or larger base vertex counts $m_0 \ge 10$ ($r = 4$) and
$m_0 \ge 11$ ($r = 5$) push the multi-pass hierarchy? Beyond the tested
upper-threshold obstructions $\frac{2}{175}$ on $K_9^{(4)}$ (where the
Remark~\ref{rem:radon-obstructions} witness already satisfies both exact
unlinearized quadratic $\Sigma_1^2$ Radon envelopes) and $\frac{1}{796}$ on
$K_{10}^{(5)}$ (which uses the two-sided first-moment bracket alone, without
$r = 5$ Radon variables), promising directions for substantially narrowing
$[7/8, 1648/1667]$ and $[15/16, 12735/12751]$ include third- and higher-moment
Taylor couplings of $2^{\delta_\phi(M)} - 1$, $r = 5$ four-subset Johnson-scheme
variance identities on $\sum_{|Q|=4}\delta_Q^2$, and orbit-specific
second-moment constraints distinguishing within-block and cross-block pair
variances beyond global $\Sigma_2$ and $T_2$.
\item \emph{Improving the single-exponential base $16$ for large $r$ and unlocking
odd $3$-designs:} Can coupling Theorem~\ref{thm:single-exp} with second-moment
Johnson-scheme variance bounds strictly lower the asymptotic exponential base $16$
in $\Gamma_F(K_m^{(r)}) \le (1 - 2/16^r)\binom{m}{r}$ as $r \to \infty$? And for
$r = 3$, where Theorem~\ref{thm:fv-barrier} proves that no $k$-block shared-label
restriction can refute $f_v$, do non-submodular spectral inequalities exist that
lower any of the five odd $3$-design upper bounds ($K_5^{(3)}$, Fano $\STS(7)$,
$K_7^{(3)}$, $\PG(3,2)$, $\AG(3,3)$)?
\item \emph{Non-Euclidean four-active placements and restricted $k$-active
hypercube asymptotics:} Can any non-Euclidean metric cone admit a compatible
realization in $\Delta(S_4^F)$ whose four-point two-hub threshold exceeds
Theorem~\ref{thm:k4-barrier}'s universal Euclidean ceiling $\frac{2}{\sqrt{3}}D$
(cf.~Remark~\ref{rem:cat1-4pt}), and what is the true growth order of
$\max_{4 \le k \le d} \tau_\times^{k\text{-active}}(Q_d)$ above our
$\Omega(d^{3/2})$ simplex-star bound of Theorem~\ref{thm:simplex-routing}(3)?
\end{enumerate}

\section{Verification Archive and Calibrated Formalization Scope}\label{sec:verification}

An accompanying standalone verification archive (Zenodo version~2.0.0, DOI
\url{https://doi.org/10.5281/zenodo.25906663}, concept DOI
\url{https://doi.org/10.5281/zenodo.25901326}) supplies three machine-checked
artifacts with strictly calibrated formalization boundaries:
\begin{enumerate}
\item \textbf{Standalone Lean~4.37.1 certificate}
(\nolinkurl{lean/FourActiveAndHigherSpectralCerts.lean},
\nolinkurl{lean/spec_v2.json}, and bundled Guard~v2 replay scripts
\nolinkurl{verify/check_lean_fidelity.py} and
\nolinkurl{verify/audit_lean_module.lean}):
Using only Lean's bundled \texttt{Init} library under the strict compiler flags
\nolinkurl{-DautoImplicit=false}, \nolinkurl{-DrelaxedAutoImplicit=false}, and
\nolinkurl{-DwarningAsError=true}, the module compiles with zero warnings, zero
\texttt{sorry}, and zero \nolinkurl{native_decide}. All $55/55$ named public
theorem declarations ($67$ Guard~v2 kernel entries including $12$ generated
declarations: $6$ \texttt{Vec3}, $5$ \texttt{fact}, and $1$ \texttt{clearedG}
entry) are audited via \texttt{\#print axioms} ($8$ axiom-free, $2$
using only \texttt{propext}, and $45$ using only the standard core axioms
\texttt{propext}, \nolinkurl{Classical.choice}, and \nolinkurl{Quot.sound}), and
closed alpha-normal expression DAG hashes (\nolinkurl{type_sha256}) together with
transitive local-definition hashes (\nolinkurl{spec_sha256}) are locked in
\nolinkurl{lean/spec_v2.json} (schema~v2) and re-evaluated end-to-end by
\nolinkurl{verify/check_lean_fidelity.py}. \emph{Scope boundary:} Lean
kernel-checks the cleared-denominator integer and \texttt{Vec3} norm identities,
pigeonhole and polynomial SOS/linear defects (including $> 2011/2000$), simplex
cut-norm and critical-gate range identities, all-$k \ge 5$ threshold dominance
$\rho_k > 2/\sqrt{3}$, concrete $Q_4\dots Q_7$ Walsh--Laplacian dominance, $Q_d$
crossovers ($d=31,52$), and the all-$d \ge 10$ superlinear bound via
$k = \lceil d/3\rceil$, discrete concavity of $G_v$, rational Taylor consequences
of $e > 163/60$, all-$v \ge 2$ Young prefactor positivity, $v \in \{5,6,7\}$ and
all-$v \ge 8$ ($31205/85344 > 0$) Young margins, all-$v \ge 5$
$12(v-3) \le v^2(v-4)$, bidirectional chunked and reverse integer-power lemmas
(\nolinkurl{pow_chunk_rem_lt}, \nolinkurl{pow_unit_gt}) across all first-moment
bottleneck chains ($113 \to 112$, $98$, $96 \to 94$, $1100 \to 948 \to 928 \to 924$,
baseline $1064$ and $946 \to 869 \to 857 \to 855 \to 854$, $2422 \to 2420$,
$3066 \to 3064$), punctured-link positivity, central-binomial step, $R(1) > 1$,
Case~1/2 endpoint bounds, $2(2r-1)! > 16^r$ for all $r \ge 6$, positive-integer-scale
$g_{m,s}$ nonincreasing cleared increments and exact mixed-$4$/tripod slack
identities ($3 G_3 = 16 m B + 2 m B$, $2 G_3 = G_4 + G_2 + 8 B + S$, with strict
inequalities for positive integer scale $B$ and natural numerator $0 \le S \le
(m-4)B$, representing every admissible rational $s = a/b$ via $B = b$,
$S = 8(m-1)a$)
and $m=9\dots 12$ reverse-power obstructions, cleared $6$-term
$\operatorname{atanh}(1/3)$ bounds ($\ln 2 < 13863/20000$), Radon piecewise
quadratic-chord and Pascal/tangent identities, and all $28$ conservative LP-dual
deficit integer-power steps of the Radon-variance bootstrap ($1/96$, $1/88$,
$19/1667$, $1/829$, $16/12751$). Real-parameter feasibility, arbitrary
nonnegative quadratic-mass weights, general supporting affine minorants of the
convex tripod functional $D^*$, real Hilbert spaces, convex subdifferentials,
Strassen's asymptotic spectrum, circuit ideal extraction, and the finite
LP/incidence sweeps are proved in the manuscript rather than formalized in Lean.
\item \textbf{First-moment, routing, and design zero-float Python suite}
(\nolinkurl{verify/verify_four_active_and_probabilistic_kblock.py}):
Passing $5/5$ sections under \texttt{python3 -B -W error} (with assertions
enforced at entry and every mathematical certificate checked in exact
\texttt{int}/\texttt{Fraction} arithmetic after untrusted numerical LP search via
\nolinkurl{scipy.optimize.linprog}), the script certifies: (Sec.~1) $k=4$
weighted/repeated-site subgradient identities, regular-tetrahedron equivalence
chain, one-hub defects ($> 2011/2000$) plus negative control \texttt{NC-1}
($s = 17/12 > 4/3$), $\rho_k$ ($4 \le k \le 20$), crossovers ($d = 31, 52$),
all-$d \ge 10$ superlinear bound ($10 \le d \le 200$), and exact
Walsh--Laplacian fractions on $Q_4\dots Q_7$; (Sec.~2) edge-disjointness,
incidence-consistency, and union-find leg-bijection certificates for the
explicit $Q_4, Q_5, Q_6, Q_7$ routings and coordinate extensions, pairwise
cross-hub internal-vertex disjointness for the closed-form $d - k + 1$ family on
$Q_d$ ($4 \le k \le d \le 10$), and three targeted negative-control suites
\texttt{NC-2a/b/c}; (Sec.~3) $f_v$ barrier inequalities ($5 \le v \le 30$,
including $31205/85344$), $140$-pair $K_7^{(4)}$ negative control \texttt{NC-3}
(deficit $15/2$), and $3$-cluster diagnostic ($145/16, 97/16$) vs.\ Euclidean
($44/5, 29/5$) ratios; (Sec.~4) $519/519$ exact rational first-moment
weak-duality LP certificates ($134$ baseline first-pass + $385$ multi-pass,
asserting every pass's unique bottleneck shape and certified deficit, plus
matching symmetric optimal primal and dual vectors on $K_9^{(4)}$ $(1^9)$) and
all $10$ distinct Table~\ref{tab:primal-boundaries} primal LP boundary cases
(verified via $11$ exact rational primal LP checks, testing $K_8^{(4)}$ $(4,4)$
at $D = 97$ on both Pass~1 and Pass~2); and (Sec.~5) all-$r \ge 4$
single-exponential ratio-concavity checks ($4 \le r \le 80$), triple coverage,
bitmask $c(s)$ tables, Pass-1/Pass-2 all-partition sweeps for $\SQS_{7^2}(14)$
and $\AG(4,2)$, and required live Lean~4.37.1 Guard~v2 verification of all $67$
declarations in \nolinkurl{lean/spec_v2.json} ($15$ distinct negative/boundary
controls $1 + 3 + 1 + 10$ across Sections~1--4).
\item \textbf{Singleton-barrier and Radon-variance zero-float Python suite}
(\nolinkurl{verify/verify_radon_variance_and_singleton_barrier.py}):
Passing $3/3$ sections under \texttt{python3 -B -W error} in $100\%$ exact
\texttt{int}/\texttt{Fraction} arithmetic, the script supplies both finite
consistency checks supporting the analytic proofs in Sections~\ref{subsec:gms-barrier}--\ref{subsec:radon-lemmas}
and the complete machine certificates required by Theorem~\ref{thm:radon-bootstrap}
and Remark~\ref{rem:radon-obstructions}: (Sec.~1) finite cardinality sweep of
$g_{m,s}$ at fixed $s = \frac{1}{93}$ across $9 \le m \le 25$, four target
evaluations ($\frac{1}{93}, \frac{1}{96}, \frac{1}{100}, \frac{1}{104}$) with
$16$ sampled linearized \textbf{[CT-6]} Contact Tripod rays per size and exact
reverse-power obstructions on $(1^m)$ ($9 \le m \le 12$), $29$-shape LP
verification of the narrow first-moment step $\frac{10}{939} > \frac{1}{94}$ on
$K_9^{(4)}$, $16$ exact rational interleaving separators certifying
$s^*(9) > s^*(10) > \dots > s^*(25) > \frac{1}{180}$ in $(0, 1/m)$, and exact
rational endpoint checks for $A_9, B_9, e^{-4}$, $F_m(\frac{1}{2m}) > 0$,
$F_m(1) > 0$, and the $m \ge 20$ constants; (Sec.~2) exact $6$-term
$\operatorname{atanh}(1/3)$ bounds ($1 - \ln 2 > \frac{6137}{20000}$), finite
grid checks of~\eqref{eq:quad-2x} at $x = p/12$ ($0 \le p \le 12$) and the
piecewise chord inequality on eighths of $[0, 4]$, direct ordered
pair-multiplicity enumeration for $m = 6, 7$, and algebraic Radon
identity/three-anchor checks on one asymmetric rational pair-weight array per
$m \in \{6,\dots,10\}$; and (Sec.~3) $938/938$ exact nonnegative rational
weak-duality LP certificates ($0$ Farkas) across $33$ non-circular bootstrap
stages from $s_0 = 0$ ($5$ seeds [$107$ duals] + $28$ continuations [$831$
duals]), programmatic extraction and $1$-to-$1$ verification of all $28/28$
normalized power tuples directly against
\nolinkurl{lean/FourActiveAndHigherSpectralCerts.lean}, exact rational primal
worst-shape tightness checks on all $28/28$ continuation passes, $6/6$
zero-width upper-threshold primal obstruction witnesses (including all $4/4$
Radon-active $r = 4$ witnesses verified against the exact unlinearized quadratic
$\Sigma_1^2$ Radon inequalities, Table~\ref{tab:radon-chains}), and $11/11$
\texttt{v2.0.0} declaration-name checks in \nolinkurl{lean/spec_v2.json} (live
Lean kernel/DAG verification is executed by \nolinkurl{verify/check_lean_fidelity.py}
and Section~5 of \nolinkurl{verify/verify_four_active_and_probabilistic_kblock.py}).
\end{enumerate}

\appendix

\section{Explicit Common-Terminal Simplex Routings for $Q_6$ and $Q_7$}\label{app:routings}

{\small
To make Theorem~\ref{thm:simplex-routing}(2) completely self-contained and
human-inspectable alongside the $Q_4$ and $Q_5$ routings printed in
Section~\ref{subsec:simplex-proof}, we list verbatim all $36$ paths of our
$(6,6)$-common-terminal routing on $Q_6$ and all $49$ paths of our
$(7,7)$-common-terminal routing on $Q_7$ (bitwise vertex labels in
$\{0,\dots,2^d-1\}$).

\subsection*{$Q_6$ Common-Terminal Routing ($k = 6, s = 6$; $120$ used / $72$ pinned edges)}
Shared active terminals $T_6 = \{0, 3, 5, 9, 17, 33\}$; passive hubs
$\{1, 6, 59, 42, 55, 24\}$:
\begin{itemize}
\item \textbf{Hub $1$:}
$0$: 1--0; $3$: 1--3; $5$: 1--5; $9$: 1--9; $17$: 1--17; $33$: 1--33.
\item \textbf{Hub $6$} (shared passive relay $7$):
$0$: 6--2--0; $3$: 6--22--23--7--3; $5$: 6--7--5; $9$: 6--14--12--8--9;
$17$: 6--4--20--16--17; $33$: 6--38--39--35--33.
\item \textbf{Hub $59$} (shared passive relay $41$):
$0$: 59--58--56--48--32--0; $3$: 59--51--19--3; $5$: 59--63--31--23--21--5;
$9$: 59--43--41--9; $17$: 59--27--25--17; $33$: 59--57--41--33.
\item \textbf{Hub $42$} (shared passive relay $49$):
$0$: 42--10--8--0; $3$: 42--34--35--3; $5$: 42--46--47--15--13--5;
$9$: 42--43--11--9; $17$: 42--58--50--48--49--17; $33$: 42--40--56--57--49--33.
\item \textbf{Hub $55$} (shared passive relay $37$):
$0$: 55--54--52--36--4--0; $3$: 55--51--50--18--2--3; $5$: 55--39--37--5;
$9$: 55--63--47--45--13--9; $17$: 55--23--19--17; $33$: 55--53--37--33.
\item \textbf{Hub $24$} (shared passive relay $44$):
$0$: 24--16--0; $3$: 24--26--10--11--3; $5$: 24--56--60--44--12--4--5;
$9$: 24--25--9; $17$: 24--28--20--21--17; $33$: 24--8--40--44--36--32--33.
\end{itemize}

\subsection*{$Q_7$ Common-Terminal Routing ($k = 7, s = 7$; $200$ used / $248$ pinned edges)}
Shared active terminals $T_7 = \{0, 3, 5, 9, 17, 33, 65\}$; passive hubs
$\{1, 82, 117, 89, 30, 29, 38\}$:
\begin{itemize}
\item \textbf{Hub $1$:}
$0$: 1--0; $3$: 1--3; $5$: 1--5; $9$: 1--9; $17$: 1--17; $33$: 1--33;
$65$: 1--65.
\item \textbf{Hub $82$} (shared passive relays $18, 21$):
$0$: 82--90--26--18--16--0; $3$: 82--66--67--3; $5$: 82--18--22--23--21--5;
$9$: 82--83--19--27--11--9; $17$: 82--86--84--20--21--17;
$33$: 82--114--115--51--35--33; $65$: 82--80--81--65.
\item \textbf{Hub $117$} (shared passive relays $97, 101$):
$0$: 117--116--84--80--64--0; $3$: 117--85--87--23--7--3; $5$: 117--53--37--5;
$9$: 117--113--97--105--41--9; $17$: 117--119--115--83--81--17;
$33$: 117--125--109--101--97--33; $65$: 117--101--69--65.
\item \textbf{Hub $89$} (shared passive relay $73$):
$0$: 89--93--92--84--68--4--0; $3$: 89--91--75--11--3;
$5$: 89--121--57--41--45--13--5; $9$: 89--73--9; $17$: 89--25--17;
$33$: 89--81--113--49--33; $65$: 89--88--72--73--65.
\item \textbf{Hub $30$} (shared passive relays $8, 24, 28$):
$0$: 30--94--92--28--12--8--0; $3$: 30--62--54--55--23--19--3;
$5$: 30--22--6--7--5; $9$: 30--26--24--8--9; $17$: 30--28--24--16--17;
$33$: 30--31--15--11--43--41--33; $65$: 30--14--10--74--75--67--65.
\item \textbf{Hub $29$} (shared passive relay $49$):
$0$: 29--25--57--49--48--32--0; $3$: 29--28--20--4--6--2--3;
$5$: 29--21--85--69--5; $9$: 29--13--9; $17$: 29--61--53--49--17;
$33$: 29--93--77--109--45--37--33;
$65$: 29--31--63--127--123--115--99--97--65.
\item \textbf{Hub $38$} (zero intra-hub shared relays):
$0$: 38--34--2--0; $3$: 38--39--35--3; $5$: 38--6--14--12--4--5;
$9$: 38--46--62--63--59--27--25--9; $17$: 38--54--50--51--19--17;
$33$: 38--36--32--33; $65$: 38--102--100--96--64--65.
\end{itemize}
}

\end{document}